\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Alien Hodge Motives and Grothendieck's Standard Conjectures}
\def\AHMsubtitle{Levelt Splitting, Sign Reversal, and the Hodge-Type Conjecture for Non-CM Hypergeometric Motives}
\def\AHMshorttitle{Alien Hodge Motives and the Standard Conjectures}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ Version 1.0.0}
\def\AHMdate{November 2026}
\def\AHMdoi{10.5281/zenodo.24618111}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 14C15, 14F20, 14F30, 14G15, 11E12, 11G25, 33C20, 03B35 (secondary)}
\def\AHMkeywords{standard conjectures, Hodge standard conjecture, motives, hypergeometric motives, Hilbert symbol, supersingular K3 crystals, formal verification}
\hypersetup{pdftitle={Alien Hodge Motives and Grothendieck's Standard Conjectures. Levelt Splitting, Sign Reversal, and the Hodge-Type Conjecture for Non-CM Hypergeometric Motives}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={standard conjectures, Hodge standard conjecture, motives, hypergeometric motives, Hilbert symbol, supersingular K3 crystals, formal verification}}

\newcommand{\AHMhtwoN}{166}
\newcommand{\AHMhtwoMax}{997}
\newcommand{\AHMhtwoPot}{31}
\newcommand{\AHMhtwoFail}{0}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}
\renewcommand{\theahmpart}{\Roman{ahmpart}}
\newcommand{\AHMpart}[2]{
  \clearpage\thispagestyle{ahmpart}%
  \refstepcounter{ahmpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{Part~\theahmpart.\texorpdfstring{\quad}{ } #2}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{ahmteal}Part \theahmpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{ahmrule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\vskip .9em\@plus.2em
  {\noindent\scshape #1\hfill\upshape #2\par}\nobreak}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fqbar}{\overline{\mathbb{F}}_q}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}

\newcommand{\Ql}{\mathbb{Q}_\ell}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Aff}{\mathbb{A}}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Orth}{O}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Hdg}{Hdg}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ve}{\varepsilon}
\newcommand{\Het}{H_{\textup{\'et}}}
\newcommand{\Hcris}{H_{\mathrm{cris}}}

\newcommand{\Mot}{\mathcal{M}}
\newcommand{\MotAH}{\mathcal{M}_{\mathrm{AH}}}
\newcommand{\MotAHp}{\mathcal{M}'_{\mathrm{AH}}}
\newcommand{\hyp}{\mathcal{H}}
\newcommand{\form}[1]{\langle #1\rangle}
\newcommand{\hilb}[3]{(#1,#2)_{#3}}
\newcommand{\Xm}{X_{-1}}
\newcommand{\sigH}{\sigma_{\mathrm H}}

\newcommand{\Tate}{\mathrm{T}}
\DeclareUrlCommand\code{\urlstyle{tt}}
\newcommand{\AHCI}{\textup{AHC\nobreakspace I}}
\newcommand{\AHCII}{\textup{AHC\nobreakspace II}}
\newcommand{\Hone}{\mathsf{H}_2}
\newcommand{\Sthreethree}{\mathsf{S}_{33}}
\newcommand{\Sthree}{\mathsf{S}_{3}}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{ahmpart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{observation}{Observation}{Observations}

\begin{document}
\AHMmaketitle{Grothendieck proposed his standard conjectures in 1968 as the foundation of the theory of motives.
Their two central open cases meet on fourfolds: the Lefschetz conjecture~B in characteristic zero, and the Hodge-type
conjecture for codimension-two cycles in positive characteristic. We introduce Alien Hodge Motives: systems of
realisations over a finite field recording, for every Frobenius block, its quadratic spaces at all finite places and
a sign at infinity read from the Newton polygon rather than from a Betti lift. Hilbert reciprocity gives
positivity criteria free of the Tate conjecture, a sign law for blocks of rank two, and a dichotomy: local data decide
blocks of rank at most three and are blind in rank four. We apply this to three hypergeometric motives of Hodge type
$(1,1,1,1,1)$ at the fixed point $t=-1$ of $t\mapsto 1/t$. They are not of CM type, and no algebraic correspondence
relating them to abelian varieties or K3 surfaces is known. A Levelt involution splits each orthogonally into a
definite part of rank three and a CM part of rank two, negative definite in Betti cohomology. Under stated geometric
hypotheses we prove that the intersection form is positive definite on numerical classes in the hypergeometric summand
at all primes outside a finite set and a set of density zero, without the Tate conjecture or CM lifts; on the CM part
the sign is opposite to the Betti sign. The arithmetic core is verified in Lean~4. Two Alien Hodge Conjectures, whose
implications are formal, give both central cases.
}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The standard conjectures and their two summits}\label{ss:intro-summits}
In 1968, at the Bombay colloquium on algebraic geometry, Grothendieck stated two conjectures on algebraic cycles
``which arose from an attempt at understanding the conjectures of Weil'' on the zeta functions of algebraic
varieties \cite[p.~193]{Grothendieck1969}. The first, of Lefschetz type, asserts that the operator $\Lambda$ of
Hodge theory, the inverse of the hard Lefschetz isomorphism, is induced by an algebraic correspondence; the second, of
Hodge type, asserts that the intersection form on primitive algebraic classes satisfies the sign conditions that the
Hodge--Riemann bilinear relations impose in characteristic zero. Grothendieck saw them as the foundation of the
``so-called `theory of motives'\,'' and called their proof, alongside resolution of singularities, ``the most urgent
task in algebraic geometry'' \cite[p.~198]{Grothendieck1969}. Deligne's proof of the Weil conjectures
\cite{Deligne1974} took another road, and the standard conjectures remain open.

In characteristic zero the Hodge-type conjecture is a theorem of Hodge theory, and the Lefschetz conjecture~$B$ implies
all the others. In positive characteristic the Hodge-type conjecture holds for divisors by the Hodge index theorem
\cite{Grothendieck1958}, so for varieties of dimension at most three it is known, and the first open case is that of
cycles of codimension two on fourfolds. For $B$ the first open case is already in dimension three
(\cref{ss:known}); the two problems on which this paper concentrates meet on fourfolds, in the middle degree:
\begin{itemize}[leftmargin=2.2em]
\item[(G)] the \emph{geometric summit}: the conjecture $B(X)$ for smooth projective fourfolds $X$ over $\C$, which asks
  for the \emph{existence} of algebraic cycles on $X\times X$ realising $\Lambda$;
\item[(A)] the \emph{arithmetic summit}: the conjecture $\Hdg(X)$ in codimension two for smooth projective fourfolds
  $X$ over $\Fqbar$, which asks for the \emph{positivity} of the intersection form on algebraic classes in $H^4$.
\end{itemize}
\Cref{sec:standard} states both precisely and recalls why the cases of lower dimension are settled. The known cases
of~(A) are, in substance, of abelian or K3 type: abelian fourfolds \cite{Ancona2021}, squares and powers of K3
surfaces \cite{ItoItoKoshikawa2025}, squares and powers of certain abelian varieties
\cite{Koshikawa2024,Agugliaro2025,Agugliaro2026}, Hermitian varieties \cite{Harashita2026}, and the reduction modulo
four of the signature for varieties with CM lifts \cite{AnconaMarmora2025}. \Cref{sec:frontier} surveys this
frontier, and that of~(G).

\subsection{Alien Hodge Motives}\label{ss:intro-ahm}
Over a finite field the Betti realisation is absent, and with it the archimedean source of positivity. What remains is
a system of quadratic spaces: for every prime $\ell\neq q$ the $\ell$-adic realisation with its cup product, and at $q$
the crystalline realisation with its Frobenius. Hilbert's reciprocity law ties their local invariants together, and the
missing archimedean invariant is the sign that the Hodge-type conjecture predicts. The theory of this paper begins from
one observation: for a Frobenius block of a motive over $\Fq$, the sign that the conjecture requires is \emph{not} the
sign that the block carries on a Betti lift. It is the sign that the block would carry if its Hodge filtration were its
Newton filtration. A block of Newton slopes $0$ and $w$ behaves as a Hodge structure of type $(w,0)+(0,w)$; a block of
slope $w/2$ behaves as one of type $(w/2,w/2)$, of positive sign. We call this sign the \emph{Newton--Hodge sign} of
the block.

An \emph{Alien Hodge Motive} $\MotAH$ (\cref{def:ahm}) is the system formed by the local quadratic and hermitian spaces of all
Frobenius blocks of a motive over $\Fq$, its algebraic classes, its Newton--Hodge signs, and isometries between blocks
of different motives place by place, which need not come from correspondences. When these isometries are induced by
algebraic correspondences, and the mixed structure is trivial, it is a classical motive with additional data. The word
\emph{alien} records the origin of the sign: it is read from the Frobenius at $q$, a structure foreign to the Betti
lift. \Cref{part:ahm} develops the local--global arithmetic of these objects; \cref{part:summit} applies it.

\subsection{The main theorems}\label{ss:intro-main}
For multisets $\alpha=(\alpha_1,\dots,\alpha_n)$ and $\beta=(\beta_1,\dots,\beta_n)$ of rational numbers, disjoint
modulo~$\Z$ and defined over $\Q$ (each stable modulo~$\Z$ under $x\mapsto kx$ for every integer $k$ prime to the
denominators), let $\hyp(\alpha;\beta\mid t)$ be the hypergeometric motive
over $\Q(t)$ \cite{BeukersHeckman1989,Katz1990,BCM2015,RobertsRV2022}. When $\beta\equiv\alpha+\tfrac12$ modulo~$\Z$,
the inversion $t\mapsto 1/t$ exchanges the local monodromies at $0$ and~$\infty$ up to a quadratic twist, and its
fixed point $t=-1$ carries an extra symmetry. We consider the three data
\begin{equation}\label{eq:worlds}
\begin{aligned}
\Hone&=\hyp\bigl(\tfrac12,\tfrac12,\tfrac12,\tfrac12,\tfrac12;\ 0,0,0,0,0\bigr),\\
\Sthreethree&=\hyp\bigl(\tfrac13,\tfrac13,\tfrac12,\tfrac23,\tfrac23;\ 0,\tfrac16,\tfrac16,\tfrac56,\tfrac56\bigr),\\
\Sthree&=\hyp\bigl(\tfrac13,\tfrac12,\tfrac12,\tfrac12,\tfrac23;\ 0,0,0,\tfrac16,\tfrac56\bigr),
\end{aligned}
\end{equation}
specialised at $t=-1$. Each is a motive of rank~$5$ and weight~$4$ with Hodge numbers $(1,1,1,1,1)$, so that
$h^{4,0}=1$. For $\Hone$ a model is the double cover
\[
  \Xm:\quad y^2=x_1x_2x_3x_4(1-x_1)(1-x_2)(1-x_3)(1-x_4)(1+x_1x_2x_3x_4),
\]
and the involution $\sigma(x,y)=(1/x_1,\dots,1/x_4,\;y/(x_1x_2x_3x_4)^2)$ is a birational involution of $\Xm$ over
$\Q$. We write $K_\Mot$ for $\Q(i)$, $\Q(i)$, $\Q(\sqrt{-3})$ according as $\Mot$ is $\Hone$, $\Sthreethree$, $\Sthree$.
The geometric inputs are collected in \cref{hyp:geometric}: a smooth projective model of the family with an algebraic
projector onto the hypergeometric summand, the algebraicity of the inversion symmetry at $t=-1$, and integrality at good
primes. For $\Hone$ the involution is the explicit map above; for $\Sthreethree$ and $\Sthree$ its existence is assumed.

\begin{mainthm}[The fixed-point theorem]\label{thm:A}
Let $\Mot$ be one of $\Hone$, $\Sthreethree$, $\Sthree$ at $t=-1$, realised as a summand $eH^4(X)$ of a smooth
projective fourfold $X$ over $\Q$ as in \cref{hyp:geometric}. There are a finite set $E$ of primes and a set $T$ of
primes of natural density zero such that, for every prime $q\notin E\cup T$ and every prime $\ell\neq q$, the following
hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The intersection form is positive definite on the $\Q$-space of codimension-two cycles on $X_{\Fqbar}$,
  projected by $e$, modulo numerical equivalence.
\item The classes of these cycles in $e\,\Het^4(X_{\Fqbar},\Ql(2))$ lie in an orthogonal sum $L\oplus C$, where $L$ is a
  line and $C$ has rank two, and they lie in $L$ unless $q$ is inert in $K_\Mot$.
\item The Betti form on the rank-two part $C_{\mathrm B}$ of $M_{\mathrm B}$ is negative definite, whereas every
  algebraic class in $C$ that is not numerically trivial has positive self-intersection.
\end{enumerate}
The proof uses neither the Tate conjecture nor a lifting of $X$ with complex multiplication. For $\Hone$ the only prime
$q$ with $5\le q\le97$ in $T$ is $q=31$; for $\Sthreethree$ and $\Sthree$ no computed prime $q\le97$ lies in~$T$.
\end{mainthm}
\lean{AlienHodgeNode1.node1_hr,AlienHodgeWorlds.world_hr,AlienHodgeTheory.summand_hr_split,AlienHodgeTheory.summand_hr_inert,AlienHodgeTheory.alien_sign_flip}

The set $T$ is the set of primes at which the transcendental plane $W$ of the definite block, or the CM plane $C$ at a
prime split in $K_\Mot$, has a Frobenius of finite order. That it has density zero (\cref{thm:density}) follows from the
Chebotarev density theorem for $\ell$-adic Lie groups in Serre's form \cite{Serre1981}, once the image of Galois on $S$
is shown not to be finite, unipotent or dihedral, which we do by exact computation at finitely many primes. The
statement concerns cycles modulo numerical equivalence, which is the form of the Hodge-type conjecture proved in the
cases of \cite{Ancona2021} and \cite{Koshikawa2024} (\cref{rem:numerical}). The
finite set $E$ consists of $2$ and $3$, the primes of bad reduction of the model, the primes at which the integral
structures of \cref{hyp:geometric} fail, and the primes dividing a positive rational constant $c$ that compares the cup
product with the invariant form of Beukers and Heckman (\cref{prop:cup}).

\begin{mainthm}[Local--global principles]\label{thm:B}
Let $B$ be a Tate block of a motive over $\Fq$, $q$ a power of an odd prime $p$, whose $\ell$-adic realisations for $\ell\neq p$ are the
localisations of one rational quadratic space.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \textup{(Sign law in rank two.)} If $B$ has rank two and its $\ell$-adic realisations are those of a definite
  form $\form{a,b}$ of sign $s$, with $p\nmid ab$, then an algebraic class of $B$ of self-intersection $r\ne0$
  satisfies $r>0$ if and only if $\hilb{r}{-ab}{p}=s$.
\item \textup{(Decidability.)} If the rational quadratic space of algebraic classes of $B$ has rank at most three and,
  at every finite place, the local invariants of a positive definite rational form, then it is positive definite. In
  rank four the finite local invariants do not determine the signature.
\item \textup{(One sign.)} At a wall of rank four whose Tate part is a sum of two lines of discriminant $\delta>0$, the
  algebraic classes on the two lines have the same sign; one class of known sign decides the block.
\end{enumerate}
\end{mainthm}
\lean{AlienHodgePrinciples.rank2_sign_law,AlienHodgePrinciples.decide_le3,AlienHodgePrinciples.blind_rank4,AlienHodgeDiscriminant.rank4_wall_bit,AlienHodgeOverF.anchor_principle}

Part (i) is a Hodge parity rule in the sense of Ancona \cite{Ancona2021} and Ancona--Marmora \cite{AnconaMarmora2025},
stated class by class. When $s=-1$, the block is of Betti type $(3,1)+(1,3)$, and the rule says that an algebraic class
is positive exactly when its $p$-adic symbol is that of a non-neutral plane; Ogus's theory of supersingular K3
crystals \cite{Ogus1979} supplies this symbol, and that is the mechanism of \cref{thm:A}(iii). For a motive of rank two
over a $p$-adic ring of integers whose two-dimensional Tate part is spanned by algebraic classes, the same reversal of
sign is contained in Ancona's Theorem~8.1 \cite{Ancona2021}; part~(i) gives it one class at a time, so that it applies
when only some of the Tate classes are known to be algebraic.

\begin{mainthm}[The Alien Hodge Conjectures]\label{thm:C}
Let \AHCI{} and \AHCII{} be the conjectures stated in \cref{sec:ahc1,sec:ahc2}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \AHCI{} for a fourfold $X$ over $\Fqbar$ implies $\Hdg(X)$ in codimension two.
\item \AHCII{} for a smooth projective fourfold $X$ over $\C$ implies $B(X)$.
\item Part \textup{(a)} of \AHCI{}, together with the Tate conjecture, implies $\Hdg$ on every Tate block of rank at
  most three.
\item At a wall point of a fourfold with a lift at which the alien parity of \cref{sec:walls} holds, the Tate
  conjecture and $\Hdg$ on the Tate part imply part \textup{(a)} of \AHCI{} for the transcendental block; so
  \AHCI{}\textup{(a)} cannot fail there unless one of them fails.
\item \Cref{thm:A} proves \AHCI{} for the block $C$ of each of the three motives \eqref{eq:worlds}.
\end{enumerate}
\end{mainthm}
\lean{AlienHodge.asl_hr,AlienHodgeII.pos_of_blocks,AlienHodge.lambda_of_blocks,AlienHodgeII.lambda_diag,AlienHodge.ahc_of_tate_hr,AlienHodgeII.hr_iff_ahc_local}

Parts (i) and (ii) are formal: the conjectures are formulated so that the summits follow from them by linear algebra,
and we do not present these implications as deep. The content of \AHCI{} lies in its part~(a), a local--global
statement about realisations that makes no reference to algebraic cycles; parts (iii)--(v) are what we can prove about
it. We write the two conjectures with their numerals throughout: the abbreviation AHC alone is not used, since in the
literature it denotes Deligne's conjecture that Hodge classes are absolute Hodge classes.

\subsection{The method}\label{ss:intro-method}
The proof of \cref{thm:A} has three steps. First, the involution $\sigma$ acts on the Betti realisation $M_{\mathrm B}$
as the intertwiner, unique up to sign, of Levelt's normal form \cite{BeukersHeckman1989}: a signed anti-diagonal permutation matrix
$\sigH$ with $\sigH^2=1$, $B\sigH A=-\sigH$ and $A\sigH B=-\sigH$, where $A$ and $B$ are the companion matrices of the
local monodromies. Its eigenspaces split $M_{\mathrm B}$ orthogonally as $S_{\mathrm B}\oplus C_{\mathrm B}$, of ranks
three and two. For $\Hone$, up to a common positive factor, the Gram matrix on $S_{\mathrm B}$ is positive definite with
leading minors $3,48,2048$, and that on $C_{\mathrm B}$ is $\diag(-4,-64)$. The transcendental part of the Tate classes
is thereby confined to $S$, where it is a binary block $W$ whose discriminant is fixed by the characteristic polynomial
of Frobenius.

Second, the local data of $L=W^\perp\subset S$ and of $C$ are determined by global rational data. For $\Hone$, on $L$
the square class of the form is $2c(-\Delta)>0$, where $\Delta<0$ is the discriminant of Frobenius on $W$; this uses only that
Frobenius is a proper similitude of $W$. On $C$ the $\ell$-adic forms are those of $\form{-c,-c}$, and at an inert prime
the crystalline realisation of $C(1)$ is a supersingular K3 crystal of rank two, whose Tate module is non-neutral by
Ogus's theorem.

Third, Hilbert's product formula converts these local data into signs. A class on $L$ has the sign of $2c(-\Delta)$,
which is positive; a class on $C$ has the sign forced by the non-neutral crystal, which is positive although the Betti
form on $C$ is negative. Since $\sigma$ is algebraic, every algebraic class splits along $L\oplus C$ orthogonally, and
the form is positive definite. Neither the Tate conjecture nor a CM lift enters: each step concerns one algebraic class
at a time.

\subsection{What is not proved}\label{ss:intro-boundary}
We do not prove the standard conjectures, nor either summit in general. The obstruction that motivated this work, the
walls of the Dwork family of sextic fourfolds, is not resolved; it carries no involution of the kind used here, and
\cref{sec:open} records it as open together with the other limits. \Cref{thm:A} rests on the geometric inputs of
\cref{hyp:geometric}. Parts of them are published theorems applied under stated conditions (\cref{app:inputs}); the
existence of a smooth projective model with an algebraic projector onto the summand is part of the hypothesis, and for
$\Sthreethree$ and $\Sthree$ so is the algebraicity of the inversion symmetry. The theorem concerns cycles modulo
numerical equivalence. We do not know whether the set $T$ of exceptional primes is finite. Principle~8 of
\cref{sec:nine}, the location of the walls by a discriminant field, is proved for the three motives \eqref{eq:worlds};
in rank seven it is not proved in general, and the data, which are consistent with it at every computed prime, determine
the relevant determinant only at $14$ of the $33$ computed primes (\cref{sec:rank7}). The two implications of \cref{thm:C}(i)--(ii) are
formal. The paper has not been refereed.

\subsection{Formal verification}\label{ss:intro-lean}
The arithmetic of the proofs (the relations satisfied by $\sigH$ and the Gram matrices, the Hilbert-symbol computations,
the product formula arguments, the sign laws, the decidability dichotomy, and the linear algebra behind \cref{thm:C})
is formalised in Lean~4 \cite{deMouraUllrich2021} with Mathlib \cite{mathlib2020}. The core of the formal companion consists of ten
modules with $210$ theorems, which depend on no axioms other than \code{propext}, \code{Classical.choice} and
\code{Quot.sound}; the whole development has been replayed by the kernel checker. The geometric inputs enter the Lean
statements as hypotheses. \Cref{app:formal} lists, for each numbered statement, the declarations it rests on and
which of their hypotheses are geometric.

\subsection{Relation to other work}\label{ss:intro-related}
The use of Hilbert reciprocity to determine the sign of algebraic classes from local data is due to Ancona
\cite{Ancona2021}, whose proof for abelian fourfolds combines it with the computation of $p$-adic periods of CM lifts, and
it is developed further by Ancona and Marmora \cite{AnconaMarmora2025}. We take from this work the strategy of comparing
quadratic forms place by place. What is different is the source of the global forms and of the invariant at $p$: we use the
Betti realisation of a lift that is not of CM type, made usable by an algebraic involution, and the Tate module of a
supersingular K3 crystal in the sense of Ogus \cite{Ogus1979}, in place of a CM lift and its $p$-adic periods. The
hypergeometric motives that we treat, and their symmetry under $t\mapsto1/t$, are classical
\cite{BeukersHeckman1989,Katz1990,BCM2015,RobertsRV2022}; the factorisation of their zeta functions at $t=-1$ was recorded by
Beukers and Delaygue \cite{BeukersDelaygue2022} in connection with supercongruences. The formalisation of parts of
arithmetic geometry in Lean, and of quadratic forms in Mathlib, is part of a broader development
\cite{deMouraUllrich2021,mathlib2020}.

\subsection{Conventions}\label{ss:intro-conventions}
Varieties are smooth, projective and geometrically connected unless stated otherwise. Cohomology is $\ell$-adic \'etale
cohomology with the Tate twist that makes the cup product on the middle degree $\Ql$-valued, or crystalline cohomology at
the characteristic. For a motive of weight $2m$ we write $\langle\,,\rangle$ for the cup product on $H^{2m}$ and use
$(-1)^m\langle\,,\rangle$ when stating positivity; in weight four, as for the fourfolds of the main theorems, the two agree.
Frobenius means the geometric Frobenius acting on $H^{2m}(m)$, where it is an isometry; we call it the normalised Frobenius. We write
$\form{a_1,\dots,a_n}$ for the diagonal quadratic form, $\hilb{a}{b}{v}$ for the Hilbert symbol at a place $v$ of $\Q$, and
$\ve_v$ for the Hasse invariant. Statements marked by a Lean anchor in the source are formalised in the companion
(\cref{app:formal}).

\subsection{Notation}\label{ss:intro-notation}
The following symbols are used throughout the paper.
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.7\textwidth}@{}}
$\Hone$, $\Sthreethree$, $\Sthree$ & the three hypergeometric motives \eqref{eq:worlds} at $t=-1$\\
$M_{\mathrm B}$, $S_{\mathrm B}$, $C_{\mathrm B}$ & the Betti realisation of the summand and its Levelt eigenspaces of ranks three and two
  (\cref{prop:split})\\
$\sigH$, $A$, $B$, $S$ & the Levelt involution, the local monodromies and the invariant form (\cref{prop:levelt},
  \cref{app:certificates})\\
$c$, $d_S$, $\form{a,b}$ & the constant comparing cup product and $S$; the Gram determinant of $S_{\mathrm B}$; the form on $C$\\
$K_\Mot$ & the CM field of $C$: $\Q(i)$, $\Q(i)$, $\Q(\sqrt{-3})$\\
$L$, $W$ & the Tate line and the transcendental plane in $S$ at a good prime (\cref{lem:frob-structure})\\
$t_W$, $u$ & the trace of Frobenius on $W$; the square class $c\,d_S(4-t_W^2)$ of the line\\
$T_H$ & the Tate module of the supersingular K3 crystal of $C$ (\cref{prop:ogus})\\
$E$, $T$ & the finite exceptional set and the set of exceptional primes of density zero (\cref{def:exceptional})\\
$\hilb{a}{b}{v}$, $\ve_v$, $\beta$ & the Hilbert symbol, the Hasse invariant, and the finite Hasse product of a block
  (\cref{ss:block-invariants})\\
$\eta_\ell$, $s_N$, $\kappa_\ell$ & the hermitian classes of a transcendental block, the sign of its rational model, and the
  computable local factors at a wall (\cref{ss:wall-equivalence})\\
$\MotAH$ & an Alien Hodge Motive (\cref{def:ahm})\\
$\Mot$ & one of the three motives \eqref{eq:worlds}\\
\end{longtable}

\subsection{Organisation}\label{ss:intro-plan}
\Cref{part:dream} recalls Grothendieck's motives and his standard conjectures, defines the two summits, and surveys
what is known. \Cref{part:ahm} sets up the local data (\cref{sec:local}), defines Alien Hodge Motives
(\cref{sec:definition}), treats hermitian blocks and CM planes (\cref{sec:hermitian}), follows these notions through the
square of a CM elliptic curve, where everything is classical (\cref{sec:cm-square}), proves the wall theorems that do
not use the Tate conjecture (\cref{sec:walls}) and the general principles (\cref{sec:principles}), and collects nine
principles of the theory (\cref{sec:nine}). \Cref{part:summit} proves \cref{thm:A}: the Levelt splitting
(\cref{sec:levelt}), the proof (\cref{sec:proof}), the sign reversal (\cref{sec:reversal}) and its form for blocks of K3
type (\cref{sec:k3type}), the three motives at small primes (\cref{sec:example}), the comparison with known results
(\cref{sec:comparison}), the frontier in rank seven (\cref{sec:rank7}) and the walls of six hypergeometric families
(\cref{sec:family-walls}). \Cref{part:conj} states \AHCI{} and \AHCII{}, proves \cref{thm:C}, collects the evidence
(\cref{sec:evidence}) and records what remains open (\cref{sec:open}). The appendices contain the formal companion
(\cref{app:formal}), the exact computations (\cref{app:data}), the geometric inputs (\cref{app:inputs}) and the
certificates (\cref{app:certificates}).

\AHMpart{part:dream}{Grothendieck's dream and the two summits}
\section{Motives: Grothendieck's dream}\label{sec:motives}

This section recalls the origin of the standard conjectures in Grothendieck's programme. Its purpose is to fix the
statements we shall need and to place the problem of positivity, which is the subject of the paper, where Grothendieck
placed it.

\subsection{The Weil conjectures}\label{ss:weil}
Let $X$ be a smooth projective variety of dimension $n$ over the field $\Fq$ with $q$ elements, and let $N_m$ be the
number of its points over $\F_{q^m}$. In 1949 Weil conjectured that the zeta function
$Z(X,t)=\exp\bigl(\sum_{m\ge1}N_m t^m/m\bigr)$ is a rational function, that it satisfies a functional equation under
$t\mapsto q^{-n}t^{-1}$, that it factors as an alternating product of polynomials $P_0,\dots,P_{2n}$ whose inverse roots
are algebraic integers of absolute value $q^{i/2}$ for $P_i$, and that the degrees of the $P_i$ are the Betti numbers of
a lift to characteristic zero when there is one \cite{Weil1949}. For curves he had proved the analogue of the Riemann
hypothesis in 1948, by an argument that rests on the positivity of an intersection form on the surface $C\times C$, or
equivalently of the Rosati involution on the Jacobian \cite{Weil1948}.

Weil's conjectures suggested a cohomology theory for varieties over finite fields, with coefficients in a field of
characteristic zero, in which the Frobenius endomorphism would act and satisfy a Lefschetz fixed-point formula. Dwork
proved rationality by $p$-adic analysis \cite{Dwork1960}. Grothendieck, with Artin and Verdier, constructed $\ell$-adic
\'etale cohomology \cite{SGA4}, which gives rationality and the functional equation; he also proposed crystalline
cohomology, later constructed by Berthelot \cite{Berthelot1974}, as the theory for $\ell=p$. In his Bombay lecture he
summarised what remained to be proved: that the polynomials $P_i(t)$ have integral coefficients independent of $\ell$,
and that the inverse roots of $P_i$ have absolute value $q^{i/2}$ \cite[\S1, p.~194]{Grothendieck1969}.

Positivity was the guide. Mattuck and Tate observed that Weil's inequality for curves follows from the
Castelnuovo--Severi inequality on $C\times C$ \cite{MattuckTate1958}, and Grothendieck showed that it follows from the
Hodge index theorem for surfaces, which holds in every characteristic \cite{Grothendieck1958}. Serre proved the
analogue of the Riemann hypothesis for compact K\"ahler manifolds: if an endomorphism $f$ satisfies $f^*\xi=q\xi$ for a
K\"ahler class $\xi$, the eigenvalues of $f^*$ on $H^i$ have absolute value $q^{i/2}$ \cite{Serre1960}. His argument
uses the Hodge--Riemann relations on primitive cohomology. Grothendieck's plan was to supply, over any field, the two
inputs of Serre's argument: a hard Lefschetz theorem whose inverse is algebraic, and a positivity statement for
algebraic classes. These are the standard conjectures.

\subsection{Positivity for curves}\label{ss:curves}
The argument for curves contains, in the simplest case, every element of the later programme: a correspondence, an
intersection form, and a positivity statement for it. We recall it in the form given by Mattuck, Tate and Grothendieck
\cite{MattuckTate1958,Grothendieck1958}.

\begin{theorem}[Weil]\label{thm:weil-curves}
Let $C$ be a smooth projective geometrically connected curve of genus $g$ over $\Fq$, and $N=\#C(\Fq)$. Then
$\abs{N-q-1}\le2g\sqrt q$.
\end{theorem}

\begin{proof}
On the surface $C\times C$ over $\Fqbar$ let $\Delta$ be the diagonal and $\Gamma$ the graph of the $q$-power Frobenius $F$. For a
divisor $D$ put $d_1(D)=D\cdot(\{x\}\times C)$ and $d_2(D)=D\cdot(C\times\{x\})$. The Hodge index theorem on $C\times C$, applied
to the orthogonal projection of $D$ away from the span of the classes of the two fibres, gives the Castelnuovo--Severi
inequality
\[
  D^2\le2\,d_1(D)\,d_2(D).
\]
One has $d_1(\Delta)=d_2(\Delta)=1$, $d_1(\Gamma)=1$ and $d_2(\Gamma)=q$, since $F$ has degree $q$; $\Delta^2=2-2g$ by adjunction,
$\Gamma^2=q(2-2g)$, and $\Delta\cdot\Gamma=N$, the fixed points of $F$ being the rational points, each with multiplicity one
because $dF=0$. For $D=r\Delta+s\Gamma$ with $r,s\in\Z$ the inequality reads
\[
  r^2(2-2g)+2rsN+s^2q(2-2g)\le2(r+s)(r+qs),
\]
that is, $g\,r^2-(N-q-1)\,rs+gq\,s^2\ge0$. A binary quadratic form that is nonnegative on $\Z^2$ is nonnegative on $\R^2$, so
its discriminant is nonpositive: $(N-q-1)^2\le4g^2q$.
\end{proof}

Applied to the extensions $\F_{q^m}$, the theorem gives the Riemann hypothesis for $C$: the inverse roots of $P_1$ have
absolute value $q^{1/2}$. The proof is a positivity statement on the algebraic classes of a surface; it is the Hodge-type
conjecture for divisors, where it is a theorem. Grothendieck's standard conjecture of Hodge type asks for the same
positivity for cycles of all codimensions, where no analogue of the index theorem is known.

\subsection{Weil cohomology theories}\label{ss:weil-cohomology}
Let $k$ be an algebraically closed field and $K$ a field of characteristic zero. Following Kleiman \cite{Kleiman1968}, a
\emph{Weil cohomology theory} with coefficients in $K$ is a contravariant functor $X\mapsto H^*(X)$ from smooth projective
varieties over $k$ to graded-commutative finite-dimensional $K$-algebras, satisfying:
\begin{enumerate}[label=\textup{(W\arabic*)},leftmargin=3em]
\item \emph{Poincar\'e duality}: for $X$ connected of dimension $n$, $H^i(X)=0$ outside $0\le i\le2n$, there is a trace
  isomorphism $H^{2n}(X)\simeq K$, and the cup product $H^i(X)\times H^{2n-i}(X)\to K$ is perfect;
\item \emph{K\"unneth formula}: $H^*(X\times Y)\simeq H^*(X)\otimes H^*(Y)$ through the two projections;
\item \emph{cycle class map}: group homomorphisms $\cl\colon\CH^i(X)\to H^{2i}(X)$, compatible with pull-back, with
  products and with the K\"unneth isomorphism, and sending the class of a point to the trace generator;
\item \emph{weak Lefschetz}: for a smooth hyperplane section $Y\subset X$, restriction $H^i(X)\to H^i(Y)$ is an isomorphism
  for $i<n-1$ and injective for $i=n-1$;
\item \emph{hard Lefschetz}: for the class $\xi$ of a hyperplane section, $L^{n-i}\colon H^i(X)\to H^{2n-i}(X)$ is an
  isomorphism for $i\le n$.
\end{enumerate}
The $\ell$-adic cohomology $H^*(X_k,\Ql)$ with $\ell$ prime to the characteristic is a Weil cohomology \cite{SGA4}, the
hard Lefschetz theorem being Deligne's \cite{Deligne1980}; crystalline cohomology tensored with the fraction field of
$W(k)$ satisfies the axioms for varieties defined over finite fields, hard Lefschetz included, by Berthelot's
construction and the theorem of Katz and Messing \cite{Berthelot1974,KatzMessing1974}; Betti and de Rham cohomology are Weil
cohomologies over $\C$. Through a Weil cohomology, a correspondence $\gamma\in\CH^n(X\times X)_\Q$ acts on $H^*(X)$ by
$x\mapsto p_{2*}(p_1^*x\cup\cl\gamma)$, and the Lefschetz fixed-point formula expresses the intersection number of $\gamma$
with the diagonal as the alternating sum of the traces of this action on the $H^i$. Applied to the graph of the Frobenius
endomorphism of a variety over $\Fq$, it gives the rationality of the zeta function and its expression
\[
  Z(X,t)=\prod_{i=0}^{2n}\det\bigl(1-tF\mid H^i(X_{\Fqbar})\bigr)^{(-1)^{i+1}},
\]
in which the polynomials $P_i(t)=\det(1-tF\mid H^i)$ are the factors predicted by Weil.

\subsection{Many cohomologies, one motive}\label{ss:many}
The construction of $\ell$-adic cohomology produced not one theory but one for each prime $\ell$ different from the
characteristic, to which crystalline cohomology added one for $\ell=p$, and, over a field of characteristic zero,
the Betti and de Rham theories. In \emph{R\'ecoltes et Semailles} Grothendieck described the motive as what these
theories have in common:
``Par ce terme, j'entends sugg\'erer qu'il s'agit du `motif commun' (ou de la `raison commune') sous-jacent \`a cette
multitude d'invariants cohomologiques diff\'erents associ\'es \`a la vari\'et\'e'' \cite[Promenade, \S16, p.~62]{GrothendieckRS}
(by this term he meant the common motif, or common reason, underlying the many cohomological invariants of a variety).
He described the cohomology theories by a musical image: ``Ces diff\'erentes th\'eories cohomologiques seraient comme
autant de d\'eveloppements th\'ematiques diff\'erents, chacun dans le `tempo', dans la `clef' et dans le `mode' (`majeur' ou
`mineur') qui lui est propre, d'un m\^eme `motif de base'\,'' \cite[Promenade, \S16, p.~62]{GrothendieckRS}, each theory a
development of one basic theme, in its own tempo, key and mode. The motive would then be the finest of these
incarnations:
``Ainsi, le motif associ\'e \`a une vari\'et\'e alg\'ebrique constituerait l'invariant cohomologique `ultime', `par
excellence', dont tous les autres (associ\'es aux diff\'erentes th\'eories cohomologiques possibles) se d\'eduiraient,
comme autant d'`incarnations' musicales, ou de `r\'ealisations' diff\'erentes'' \cite[Promenade, \S16,
p.~62]{GrothendieckRS}. The word \emph{r\'ealisation} has remained: the Betti, de Rham, $\ell$-adic and crystalline
cohomologies of a variety are the realisations of its motive.

The earliest written occurrence of the word in this sense is in a letter to Serre of 16 August 1964
\cite{GrothendieckSerre2001}: ``I call a `motif' over $k$ something like an $\ell$-adic cohomology group of an
algebraic scheme over $k$, but considered as independent of $\ell$, and with its `integral' structure, or, let us say
for the moment `$\Q$' structure, deduced from the theory of algebraic cycles'' (quoted and translated in
\cite[note~11]{Milne2009}). In the same letter Grothendieck wrote that he could not yet define the abelian category of
motives, although he was beginning to have a precise ``yoga'' for it \cite[note~11]{Milne2009}.

\subsection{Pure motives}\label{ss:pure}
Let $k$ be a field and $\sim$ an adequate equivalence relation on algebraic cycles: rational, homological for a fixed
Weil cohomology, or numerical. For smooth projective varieties $X$ and $Y$ over $k$, with $X$ of pure dimension $d$, the
correspondences of degree $r$ from $X$ to $Y$ are the classes $\CH^{d+r}_\sim(X\times Y)_\Q$, composed by the usual
formula. The category of pure motives over $k$ for $\sim$ has as objects the triples $(X,p,m)$ with $p$ an idempotent
correspondence of degree zero on $X$ and $m\in\Z$, and as morphisms $(X,p,m)\to(Y,q,m')$ the correspondences
$q\circ f\circ p$ with $f$ of degree $m'-m$. It is additive, pseudo-abelian and has a tensor product; the realisations
are functors to graded vector spaces. This construction is due to Grothendieck; early published accounts are Manin's
\cite{Manin1968}, Kleiman's \cite{Kleiman1968} and Demazure's \cite{Demazure1971}.

Two properties were expected and are not known in general. The first is that the category for numerical equivalence be
abelian and semisimple; Jannsen proved this unconditionally \cite{Jannsen1992}, by an argument that avoids the standard
conjectures entirely. The second is that the realisations be exact and faithful functors on it, which requires that
homological and numerical equivalence coincide, and that the K\"unneth components of the diagonal, and with them the
grading, be algebraic. These are exactly the properties that the standard conjectures were designed to supply. Andr\'e
constructed an unconditional category of ``motivated'' motives by adjoining the inverse Lefschetz operators formally
\cite{Andre1996}; Deligne's theory of absolute Hodge cycles gives another substitute for abelian varieties
\cite{Deligne1982}. Neither proves the conjectures.

\subsection{The Tannakian expectation}\label{ss:tannakian}
The expected structure of the category of pure motives is that of a Tannakian category \cite{Saavedra1972,DeligneMilne1982}:
a rigid abelian tensor category with a fibre functor, equivalent to the category of representations of an affine group
scheme, the \emph{motivic Galois group}. Each Weil cohomology would be a fibre functor, and the comparison isomorphisms
between them would be the statement that they are fibre functors of one and the same category. For numerical motives
the standard conjectures supply exactly the missing pieces of this structure:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item the category is abelian and semisimple, by Jannsen's theorem \cite{Jannsen1992};
\item if the K\"unneth projectors are algebraic (conjecture $C$), the grading by degree is algebraic, and the commutativity
  constraint can be modified by the sign of the grading, so that the rank of every object becomes nonnegative, a
  necessary condition for a Tannakian category in characteristic zero;
\item if numerical and homological equivalence coincide (conjecture $D$), a Weil cohomology defines a fibre functor on
  numerical motives;
\item the Hodge-type conjecture provides a \emph{polarisation} of the Tannakian category in the sense of Saavedra Rivano
  \cite{Saavedra1972}, a system of positive symmetric forms compatible with tensor products, which over $\C$ is the
  polarisation of Hodge structures.
\end{enumerate}
In this picture the Hodge-type conjecture is not an isolated statement about signs. It asserts that the positivity
familiar from Hodge theory is a structure of the motive itself, visible in every realisation. Over a finite field, where
there is no Hodge structure, it is the only source of such positivity, and the theory of the present paper is an attempt
to locate it in the realisations that do exist.

\subsection{The heart within the heart}\label{ss:heart}
In the \emph{Promenade} that opens \emph{R\'ecoltes et Semailles}, Grothendieck gave the section on motives the title
``Les motifs -- ou le c{\oe}ur dans le c{\oe}ur'' \cite[Promenade, \S16, p.~59]{GrothendieckRS}: the motives, or the
heart within the heart. He regarded the standard conjectures as the core of the motivic theme, and wrote of the key
phenomena isolated in them: ``Et les quelques ph\'enom\`enes-clef d\'egages dans les conjectures standard
peuvent \^etre vus comme formant une sorte de quintessence ultime du th\`eme motivique, comme le `souffle' vital de ce
th\`eme subtil entre tous, de ce `c{\oe}ur dans le c{\oe}ur' de la g\'eom\'etrie nouvelle'' \cite[Promenade, \S16,
p.~61]{GrothendieckRS} (the transcription reads \emph{d\'egages}). He added that the conjectures follow naturally from
the yoga of motives and give in turn a way to construct it: ``Qu'il me suffise de dire que les `conjectures standard'
d\'ecoulent le plus naturellement du monde de ce yoga des motifs'' \cite[Promenade, \S16, p.~63]{GrothendieckRS}, and
conversely: ``En m\^eme temps elles fournissent un principe d'approche pour une des constructions en forme possibles de la
notion de motif'' \cite[Promenade, \S16, p.~63]{GrothendieckRS}. In
the Bombay lecture he put the same thought in the language of 1968: the proof of the two conjectures ``would yield
results going considerably further than Weil's conjectures. They would form the basis of the so-called `theory of
motives' which is a systematic theory of `arithmetic properties' of algebraic varieties, as embodied in their groups of
classes of cycles for numerical equivalence'' \cite[p.~198]{Grothendieck1969}.

He did not regard them as new: ``These are not really new, and they were worked out about three years ago
independently by Bombieri and myself'' \cite[p.~193]{Grothendieck1969}. And he did not regard them as remote. Of the
Lefschetz conjecture he wrote: ``I have an idea of a possible approach to Conjecture~$B$, which relies in turn on certain
unsolved geometric questions, and which should be settled in any case'' \cite[p.~197]{Grothendieck1969}. In 1985
he still described them as ``l'une des deux questions les plus fondamentales qui se posent en g\'eom\'etrie
alg\'ebrique'' \cite[Promenade, \S16, p.~63]{GrothendieckRS}, the other being resolution of singularities.

\subsection{Weights and Hodge structures}\label{ss:weights}
Two structures on cohomology, available in different settings, express the expected properties of motives. Over a
finite field, the theorem of Deligne gives the \emph{weights}: the eigenvalues of Frobenius on $H^i$ are $q$-Weil numbers of
weight $i$ \cite{Deligne1974}, and more generally on the cohomology of any variety they define an increasing weight
filtration \cite{Deligne1980}. Over $\C$, Hodge theory gives the Hodge decomposition and, for smooth projective varieties,
the polarisation by the Hodge--Riemann bilinear relations. The weights are an arithmetic shadow of the grading of motives;
the polarisation is the archimedean shadow of the positivity that the Hodge-type conjecture asks for.

The two structures do not meet directly. A variety over a number field has both, at different places, and the comparison
theorems of $p$-adic Hodge theory relate the Hodge filtration of de Rham cohomology over a $p$-adic field to the Frobenius
of the crystalline cohomology of the reduction; Mazur's theorem \cite{Mazur1973} is the first instance, asserting that the
Newton polygon of Frobenius lies above the Hodge polygon. What the Hodge-type conjecture asks over a finite field is a
polarisation without a Hodge structure. This paper proposes that the Newton polygon, which is the part of the Hodge
structure that survives the passage to a finite field, carries the signs of this polarisation (\cref{def:nh-sign}).

\subsection{Absolute Hodge cycles and motivated cycles}\label{ss:absolute}
Two constructions replace the algebraic cycles of the definition of motives by classes known to behave well, and thereby
obtain unconditional categories. Deligne defines \emph{absolute Hodge cycles} on varieties over fields of characteristic
zero, classes in the product of all realisations that are compatible with all comparison isomorphisms and conjugations,
and proves that on abelian varieties every Hodge class is absolute Hodge \cite{Deligne1982}. Andr\'e defines
\emph{motivated cycles}, the classes obtained from algebraic cycles by the operations of the theory together with the
inverse Lefschetz operators, proves that the resulting category of motives is semisimple and Tannakian, and shows that
motivated cycles are absolute Hodge \cite{Andre1996}; in these categories the analogue of $B$ holds by construction. Both constructions achieve the structural goals of the theory of
motives by enlarging the class of morphisms, and neither says anything about the positivity of the intersection form on
algebraic cycles in positive characteristic, which is the subject of this paper.

\subsection{The road not taken}\label{ss:road}
Deligne proved the Riemann hypothesis for varieties over finite fields in 1974 \cite{Deligne1974} and its
generalisation to sheaves in 1980 \cite{Deligne1980}. His proof uses the cohomological formalism of \cite{SGA4}, the
theory of Lefschetz pencils and their monodromy, and Rankin's squaring trick; it does not use the standard conjectures,
and it does not prove them. Grothendieck's own road, in which the Riemann hypothesis follows from $B(X)$ and
$\Hdg(X\times X)$ by Serre's argument \cite[\S4, Remark~2, p.~197]{Grothendieck1969}, has not been completed, and
the category of pure motives over a finite field remains conditional on it. The positivity of the intersection form on
algebraic classes, which Weil used for curves, which Serre used in K\"ahler geometry, and which Grothendieck made into a
conjecture, is the problem to which the rest of this paper is devoted.

\section{The standard conjectures and the two summits}\label{sec:standard}

\subsection{Setting}\label{ss:setting}
Let $k$ be an algebraically closed field, $\ell$ a prime different from its characteristic, and $X$ a smooth projective
connected variety of dimension $n$ over~$k$. We write $H^i(X)=\Het^i(X,\Ql)$, omitting Tate twists when they play no
role, and $\xi\in H^2(X)$ for the class of a hyperplane section, with $L=\xi\cup{-}$. Let
$\cl\colon\CH^i(X)_\Q\to H^{2i}(X)$ be the cycle class map and $C^i(X)$ its image, a finite-dimensional $\Q$-vector
space, the space of \emph{algebraic classes} of codimension~$i$. Grothendieck's statements are made for any Weil
cohomology; we use $\ell$-adic cohomology throughout, and crystalline cohomology at the characteristic when it is
positive. The \emph{primitive part} of $H^i(X)$ for $i\le n$ is $P^i(X)=\ker\bigl(L^{n-i+1}\colon H^i(X)\to
H^{2n-i+2}(X)\bigr)$ \cite[\S4, p.~197]{Grothendieck1969}.

\subsection{The Lefschetz decomposition}\label{ss:lefschetz-decomposition}
By the hard Lefschetz theorem, $H^*(X)$ is a representation of $\mathfrak{sl}_2$ in which $L$ raises the degree by two, and
every class has a unique decomposition
\begin{equation}\label{eq:lefschetz}
  x=\sum_{r\ge\max(0,i-n)}L^rx_r,\qquad x_r\in P^{i-2r}(X),\qquad x\in H^i(X).
\end{equation}
The components $L^rx_r$ are the images of $x$ under the projectors onto the isotypic pieces of the $\mathfrak{sl}_2$-action,
which are polynomials in $L$ and $\Lambda$. For $2j\le n$ the bilinear form
\begin{equation}\label{eq:lef-form}
  \langle x,y\rangle_L=(-1)^j\deg\bigl(x\cdot y\cdot\xi^{n-2j}\bigr)\qquad(x,y\in H^{2j}(X))
\end{equation}
is nondegenerate, and the decomposition \eqref{eq:lefschetz} is orthogonal for it. Over $\C$, the Hodge--Riemann bilinear
relations say that on $P^{2j}(X)\cap H^{j,j}$ the form \eqref{eq:lef-form} is positive definite; more generally, on
$P^{2j}\cap H^{p,q}$ it is definite of sign $(-1)^{p-j}$ after the real structure is taken into account. The conjecture
$\Hdg(X)$ is the part of this statement that concerns algebraic classes, which are of type $(j,j)$, transported to
an arbitrary Weil cohomology.

\subsection{The conjectures}\label{ss:statements}
The following are the statements of \cite[\S\S2--4]{Grothendieck1969}, in the notation of \cite{Kleiman1994}.

\begin{conjecture}[Lefschetz type]\label{conj:A}
$A(X,L)$: for $2j\le n$, the map $L^{n-2j}\colon C^j(X)\to C^{n-j}(X)$ is an isomorphism.
\end{conjecture}

Grothendieck stated $A(X,L)$ together with the hard Lefschetz theorem in cohomology, that $L^{n-i}\colon H^i(X)\to
H^{2n-i}(X)$ is an isomorphism for $i\le n$ (his ``mild form''); for $\ell$-adic cohomology the latter was proved by
Deligne \cite{Deligne1980}. He then gave an equivalent formulation.

\begin{conjecture}[Lefschetz type, second form]\label{conj:B}
$B(X)$: the operator $\Lambda$ of Hodge theory is algebraic. That is, there is an algebraic class $\lambda\in H^*(X\times
X)$ such that $\Lambda\colon H^*(X)\to H^*(X)$ is the map $x\mapsto p_{2*}(p_1^*x\cup\lambda)$.
\end{conjecture}

Here $\Lambda$ is the operator of the $\mathfrak{sl}_2$-triple $(L,h,\Lambda)$ on $H^*(X)$, with $h$ acting on
$H^i(X)$ as multiplication by $i-n$; the third member of an $\mathfrak{sl}_2$-triple is determined by the other two,
so $\Lambda$ is determined by $L$ and~$h$. In
Grothendieck's words, ``the conjecture seems to be most amenable in the form $B$. Note that $B(X)$ is stable for
products, hyperplane sections and specialisations'' \cite[p.~196]{Grothendieck1969}.

\begin{conjecture}[K\"unneth type]\label{conj:C}
$C(X)$: the K\"unneth components $\pi_i\in H^{2n}(X\times X)$ of the class of the diagonal are algebraic.
\end{conjecture}

\begin{conjecture}[Hodge type]\label{conj:Hdg}
$\Hdg(X)$: for every $j$ with $2j\le n$, the symmetric bilinear form
\[
  (x,y)\longmapsto(-1)^j\deg\bigl(x\cdot y\cdot\xi^{n-2j}\bigr)
\]
is positive definite on $C^j_{\mathrm{pr}}(X)=P^{2j}(X)\cap C^j(X)$.
\end{conjecture}

Grothendieck noted that one reduces easily to the case where $\dim X=2m$ is even and $j=m$
\cite[p.~197]{Grothendieck1969}; the form is then the intersection pairing itself, up to the sign $(-1)^m$.

\begin{remark}[The numerical form]\label{rem:numerical}
Grothendieck's $\Hdg(X)$ concerns the space $C^j(X)$ of algebraic classes in cohomology, and its positivity includes the
statement that an algebraic class that is numerically trivial is zero in cohomology. The \emph{numerical} form of the
conjecture asks only that the intersection form be positive definite on primitive cycles modulo numerical equivalence; it
is the form proved in \cite{Ancona2021} and in \cite{Koshikawa2024}, and the two forms agree when homological and numerical
equivalence agree, that is, under $D(X)$. The results of this paper concern the numerical form.
\end{remark}

\begin{conjecture}[Numerical equivalence]\label{conj:D}
$D(X)$: an algebraic cycle on $X$ whose class in $H^*(X)$ is zero is numerically equivalent to zero, and conversely.
\end{conjecture}

\subsection{Implications}\label{ss:implications}
The relations between the conjectures are recorded in \cite[\S\S3--4]{Grothendieck1969} and \cite{Kleiman1968,
Kleiman1994}. Conjecture~$B(X)$ implies $A(X,L)$, since the algebraicity of $\Lambda$ gives the algebraicity of the
inverse of $L^{n-i}$, and $A(X\times X,L)$ implies $B(X)$; hence ``the equivalence of conjectures $A$ and $B$''
\cite[p.~196]{Grothendieck1969}. Conjecture~$B(X)$ implies the first part of $C(X)$, since the projectors $\pi_i$ are
polynomials with rational coefficients in $\Lambda$ and $L$ \cite[p.~197]{Grothendieck1969}. The conjectures $B(X)$ and
$\Hdg(X)$ together imply $D(X)$; only the non-degeneracy of the form in $\Hdg(X)$, not its positivity, is used
\cite[\S4, Remark~4, p.~198]{Grothendieck1969}. In characteristic zero $\Hdg(X)$ ``follows readily from Hodge theory''
\cite[\S4, Remark~1, p.~197]{Grothendieck1969}, so that over $\C$ the conjecture $B$ implies all the others
\cite{CharlesMarkman2013}. Finally, $B(X)$ and $\Hdg(X\times X)$ imply the Riemann hypothesis for $X$ over a finite
field, by Serre's argument \cite{Serre1960}: ``Thus, this implies all of Weil's conjectures''
\cite[\S4, Remark~2, p.~197]{Grothendieck1969}.

These implications explain the shape of the problem. In characteristic zero the positivity is given by Hodge theory and
only existence is missing; in positive characteristic both are missing, and positivity has no archimedean source. Over a
finite field the Hodge-type conjecture is the one that carries the arithmetic: it is the statement that the
intersection form on algebraic classes has the signature it would have if there were a Hodge structure.

\subsection{Three implications in detail}\label{ss:implications-proofs}
We record the arguments behind three of the implications, since the structure they display, an
$\mathfrak{sl}_2$-action for $B$ and a positive form for $\Hdg$, is the one that the Alien Hodge Conjectures of
\cref{part:conj} refine.

\begin{proposition}\label{prop:B-C}
$B(X)$ implies that the K\"unneth projectors $\pi_i$ are algebraic.
\end{proposition}

\begin{proof}
Let $L$ be the correspondence $\Delta_*(\xi)$ and $\Lambda$ the algebraic correspondence given by $B(X)$. Their commutator
$h=[L,\Lambda]$ is algebraic, and by the $\mathfrak{sl}_2$-relations it acts on $H^i(X)$ as multiplication by $i-n$. Hence
\[
  \pi_i=\prod_{j\ne i}\frac{h-(j-n)}{i-j},
\]
the product over $0\le j\le2n$, is a polynomial in $h$ with rational coefficients, and it is algebraic.
\end{proof}

This is the argument behind Grothendieck's remark that the projectors $\pi_i$ are polynomials with rational
coefficients in $\Lambda$ and $L$ \cite[p.~197]{Grothendieck1969}. For the equivalence of $A$ and $B$, he observes that the
algebraicity of $\Lambda$ implies that of $\Lambda^{n-i}$, which inverts $L^{n-i}$ on the primitive components up to
nonzero rational factors \cite[p.~196]{Grothendieck1969}; the converse $A(X\times X)\Rightarrow B(X)$ applies the
Lefschetz isomorphism on $X\times X$ to the class of $L$.

\begin{proposition}\label{prop:BHdg-D}
$B(X)$ and $\Hdg(X)$ imply $D(X)$.
\end{proposition}

\begin{proof}
Let $x\in C^j(X)$ be numerically equivalent to zero; by the Lefschetz isomorphism, which is algebraic under $B(X)$, we may
assume $2j\le n$. By \cref{prop:B-C} and the $\mathfrak{sl}_2$-action, the Lefschetz
decomposition $x=\sum_rL^rx_r$, with $x_r$ primitive in $H^{2j-2r}(X)$, has algebraic components $x_r$, since the
projectors onto the components are polynomials in $L$ and $\Lambda$. The Lefschetz components of different primitive
degree are orthogonal for the pairing $(u,v)\mapsto\deg(u\cdot L^{n-2j}v)$ on $H^{2j}$, so
$\deg(x\cdot L^{n-2j}\cdot L^rx_r)=\deg(L^rx_r\cdot L^{n-2j}\cdot L^rx_r)$ for each $r$, and the left-hand side vanishes
because $L^{n-2j+r}x_r$ is algebraic and $x$ is numerically trivial. By $\Hdg(X)$ applied to $x_r\in C^{j-r}_{\mathrm{pr}}$, the
right-hand side is $\pm\deg(x_r\cdot L^{n-2(j-r)}x_r)$, which vanishes only if $x_r=0$. Hence $x=0$ in cohomology.
\end{proof}

Only the non-degeneracy of the form is used here, as Grothendieck notes \cite[\S4, Remark~4, p.~198]{Grothendieck1969}.
The positivity is what gives the Riemann hypothesis. We give the argument over $\C$ first, where it is due to Serre.

\begin{theorem}[Serre]\label{thm:serre}
Let $X$ be a compact K\"ahler manifold of dimension $n$ with K\"ahler class $\omega$, and $f\colon X\to X$ a holomorphic map
with $f^*\omega=q\,\omega$ for some $q>0$. Then every eigenvalue of $f^*$ on $H^i(X,\C)$ has absolute value $q^{i/2}$.
\end{theorem}

\begin{proof}
Since $f^*$ commutes with $L_\omega$ up to the factor $q$, it preserves the Lefschetz decomposition, and it suffices to
treat the primitive part $P^i$ of $H^i$; the component $L^rP^{i-2r}$ then has eigenvalues $q^r$ times those on $P^{i-2r}$,
of absolute value $q^{r+(i-2r)/2}=q^{i/2}$. On $P^i$ consider the hermitian form
$h(x,y)=\int_Xx\wedge\bar y\wedge\omega^{n-i}$. By the Hodge--Riemann relations it is definite on each $P^{p,q}$, the
decomposition $P^i=\bigoplus_{p+q=i}P^{p,q}$ is $h$-orthogonal, and $f^*$ preserves it, $f$ being holomorphic. The map $f$
has degree $q^n$, since $f^*\omega^n=q^n\omega^n$. For $x,y\in P^{p,q}$,
\[
  h(f^*x,f^*y)=q^{-(n-i)}\int_Xf^*\bigl(x\wedge\bar y\wedge\omega^{n-i}\bigr)=q^{-(n-i)}q^n\,h(x,y)=q^i\,h(x,y).
\]
So $q^{-i/2}f^*$ is unitary for a definite hermitian form on each $P^{p,q}$, and its eigenvalues have absolute value~$1$.
\end{proof}

Grothendieck's algebraic version replaces the hermitian form by a quadratic form on algebraic correspondences. If
$B(X)$ holds, the transpose with respect to the Lefschetz involution defines an involution $u\mapsto u'$ on the
$\Q$-algebra of correspondences of degree zero modulo homological equivalence, and $\Hdg(X\times X)$ says that the form
$(u,v)\mapsto\tr(u\circ v')$ is positive definite on it. For the Frobenius $F$ of a variety over $\Fq$ one has
$F'\circ F=q^i$ on $H^i$, and positivity forces $q^{-i/2}F$ to generate a compact subgroup; its eigenvalues then have
absolute value $1$ in every complex embedding. This is the argument of Serre's paper \cite{Serre1960} transported by
Grothendieck \cite[\S4, Remark~2]{Grothendieck1969}; Kleiman gives the details \cite{Kleiman1968,Kleiman1994}.

The $\mathfrak{sl}_2$-formalism also explains why $B$ is stable under products, a fact Grothendieck records
\cite[p.~196]{Grothendieck1969}.

\begin{proposition}\label{prop:B-products}
If $B(X)$ and $B(Y)$ hold, then $B(X\times Y)$ holds for the ample class $\xi_X\otimes1+1\otimes\xi_Y$.
\end{proposition}

\begin{proof}
Under the K\"unneth isomorphism, $L_{X\times Y}=L_X\otimes1+1\otimes L_Y$ and the grading operator of $X\times Y$ is
$h_X\otimes1+1\otimes h_Y$. The triples $(h_X\otimes1,L_X\otimes1,\Lambda_X\otimes1)$ and $(1\otimes h_Y,1\otimes L_Y,1\otimes\Lambda_Y)$
commute, so by \cref{lem:diagonal} their sum is an $\mathfrak{sl}_2$-triple, and by uniqueness of the third member
$\Lambda_{X\times Y}=\Lambda_X\otimes1+1\otimes\Lambda_Y$. The exterior products of the cycles inducing $\Lambda_X$ with the diagonal
of $Y$, and of the diagonal of $X$ with the cycles inducing $\Lambda_Y$, are algebraic on $(X\times Y)^2$ and induce the two
terms.
\end{proof}
\lean{AlienHodgeII.diag_triple,AlienHodgeII.lambda_diag}

The same argument, applied to a fibration instead of a product, is the content of \AHCII{} (\cref{sec:ahc2}).

\subsection{Relation with the Hodge and Tate conjectures}\label{ss:hodge-tate}
Over $\C$ the operator $\Lambda$ is a morphism of Hodge structures, so its class in $H^*(X\times X)$ is a Hodge class, and
the Hodge conjecture for $X\times X$ implies $B(X)$. Over a finite field the Tate conjecture concerns the same question
of existence, for the classes fixed by Frobenius, and it is expected to imply that the motives of varieties over finite
fields are of abelian type; for abelian varieties Milne showed that the Hodge-type conjecture in positive characteristic
would follow from the Hodge conjecture for complex abelian varieties of CM type \cite{Milne2002}. Both summits therefore
lie below the Hodge and Tate conjectures, which are harder. The standard conjectures isolate, in Grothendieck's words,
``an existence assertion for algebraic cycles (considerably weaker than the Tate conjectures)'' and ``a statement of
positivity'' \cite[p.~193]{Grothendieck1969}.

\subsection{Over finite fields}\label{ss:finite-fields}
Over a finite field some of the conjectures are known in general, as consequences of the Weil conjectures. Katz and
Messing proved that for a smooth projective variety over a finite field the K\"unneth components of the diagonal are
algebraic, so that conjecture $C$ holds, and that the characteristic polynomial of Frobenius on crystalline cohomology agrees
with that on $\ell$-adic cohomology \cite{KatzMessing1974}; the first statement follows from the Riemann hypothesis, which
separates the eigenvalues of Frobenius on different degrees, by applying a suitable polynomial in the graph of Frobenius.
The Tate conjecture over finite fields would imply $B$, since the class of $\Lambda$ is fixed by Frobenius, and, by Milne's
argument \cite[3.22]{Milne2016}, the Hodge-type conjecture. The Tate conjecture itself is known for divisors on abelian
varieties \cite{Tate1966}, for K3 surfaces \cite{Charles2013,MadapusiPera2015}, and for abelian fourfolds over finite fields
(preprints, \cite{Broe2026,BroeJiang2026}). What remains is the core of the problem: the existence and the positivity of
cycles of codimension two on fourfolds, with no special structure to supply them.

\subsection{Known cases}\label{ss:known}
For divisors, $\Hdg$ holds in every characteristic: on a surface it is the Hodge index theorem, proved algebraically by
Segre and by Bronowski, and the case of divisors on a variety of any dimension reduces to it by hyperplane sections
\cite{Grothendieck1958,Ancona2021}. For $n\le 3$ the only case of $\Hdg(X)$ is $j\le1$, so $\Hdg$ holds for varieties of
dimension at most three in every characteristic. The first open case is $n=4$, $j=2$.

For $B$, the operator $\Lambda$ is algebraic for curves and surfaces \cite{Kleiman1968}, for complete intersections in
projective space and for Grassmannians, and for abelian varieties by Lieberman \cite[pp.~196--197]{Grothendieck1969},
\cite{Lieberman1968}. For threefolds over $\C$, $B$ is known for several classes \cite{Tankeev2010,Tankeev2011,CaoHu2021},
and it is equivalent to the Friedlander--Mazur conjecture in dimension three \cite{CaoHu2021}; the first open case of $B$
is thus degree two on threefolds. For fourfolds and higher-dimensional varieties the known cases are those surveyed in
\cref{ss:frontier-geometric}.

\subsection{Why characteristic zero does not suffice}\label{ss:specialisation}
Let $\mathcal X$ be smooth projective over a discrete valuation ring with generic fibre $X_\eta$ of characteristic zero
and special fibre $X_0$ over a finite field. Specialisation of cycles gives a map $\CH^j(X_{\bar\eta})\to\CH^j(X_{\bar0})$,
compatible with intersection numbers, and the smooth and proper base change theorem identifies the $\ell$-adic cohomologies
of the two geometric fibres compatibly with cup products and cycle classes \cite[Exp.~XVI]{SGA4}, \cite[Ch.~20]{Fulton1998}.
The intersection form on the image of specialisation is therefore known: it is the form on algebraic classes of
$X_{\bar\eta}$, which is positive definite on primitive classes by the Hodge--Riemann relations. If every algebraic class
of $X_{\bar0}$ came from $X_{\bar\eta}$, the Hodge-type conjecture for $X_0$ would follow from Hodge theory.

It does not, and the failure is the rule rather than the exception. The space of algebraic classes can grow under
specialisation: the Picard number of a complex K3 surface is at most $20$, while that of a supersingular K3 surface is
$22$; the Picard number of $E\times E$ is at most $4$ for an elliptic curve in characteristic zero, and $6$ for a
supersingular one. The new classes are not specialisations of algebraic classes, and in general not even of Hodge
classes of the lift: their cohomology classes lie, in the Betti realisation of the lift, in parts of Hodge type
$(j+k,j-k)+(j-k,j+k)$ with $k\ne0$, on which the Hodge--Riemann relations give the sign $(-1)^{j+k}$ rather than the sign
$(-1)^j$ of algebraic classes. For divisors the index theorem settles their sign in every characteristic; in codimension
two nothing comparable is known. The graphs $D_\pi$ of the Frobenius of a supersingular elliptic curve in
\cref{sec:cm-square} are the simplest example of such classes, and the plane $C$ of \cref{thm:A} is a case in
codimension two.

The problem is thus to determine the sign of algebraic classes that the lift does not see. The idea of this paper is that
the sign is not lost but moved: what the lift records about these classes is a sign at the archimedean place of the wrong
parity, and reciprocity, together with an invariant at $p$ of the crystalline realisation, converts it into the sign that
the Hodge-type conjecture predicts. \Cref{prop:ee-inert} shows this mechanism in weight two, and \cref{prop:cm} proves it
in weight four, one algebraic class at a time.

\subsection{The two summits}\label{ss:summits}
We take as the two central problems the following cases, which concern the same kind of object, algebraic cycles of
codimension two on fourfolds or their self-products.

\begin{definition}[The arithmetic summit]\label{def:summitA}
The \emph{arithmetic summit} is the conjecture $\Hdg(X)$ for $j=2$, for every smooth projective fourfold $X$ over
$\Fqbar$: the intersection form is positive definite on $C^2_{\mathrm{pr}}(X)$.
\end{definition}

\begin{definition}[The geometric summit]\label{def:summitG}
The \emph{geometric summit} is the conjecture $B(X)$ for every smooth projective fourfold $X$ over $\C$: the operator
$\Lambda$ is induced by an algebraic class on $X\times X$.
\end{definition}

In degree two the operator $\Lambda\colon H^6(X)\to H^2(X)$ inverting $L^2$ is given by a class in $H^4(X\times X)$, of
codimension two; so the geometric summit asks for the \emph{existence} of codimension-two cycles on $X\times X$, and the
arithmetic summit for the \emph{positivity} of the intersection form on codimension-two cycles on~$X$. The first is a
statement over~$\C$, where positivity is known; the second is a statement over~$\Fqbar$, where neither is. The two
summits are related by specialisation (\cref{sec:ahc2}): a solution of the geometric summit for a lift of a fourfold
$X$ over $\Fqbar$ gives $B$ for $X$, since $B$ is stable under specialisation, but it gives no information on the sign.

The Alien Hodge Conjectures of \cref{part:conj} are formulated so as to imply these two summits. \Cref{thm:A} proves
the arithmetic summit for the hypergeometric summand of three fourfolds that lie outside the classes treated so far.

\section{The frontier}\label{sec:frontier}

This section surveys what is known about the two summits, as of November 2026, and identifies the class of fourfolds to
which the methods of the paper apply. Results that have appeared only as preprints are marked as such.

\subsection{The arithmetic summit}\label{ss:frontier-arithmetic}
For nearly fifty years after its formulation the Hodge-type conjecture saw little progress beyond divisors. Milne
showed that the Hodge conjecture for complex abelian varieties of CM type would imply $\Hdg$ for abelian varieties in
positive characteristic \cite{Milne2002}. The first unconditional case beyond divisors is Ancona's theorem that $\Hdg$
holds for abelian fourfolds over any field \cite{Ancona2021}; Ancona describes it as ``the first unconditional result
on the conjecture since its formulation''. His proof decomposes the motive of the fourfold into motives of rank two
attached to quadratic forms, compares the intersection form on algebraic classes with a form on a CM lift place by
place, and uses $p$-adic Hodge theory to compute the invariant at $p$; the product formula for Hilbert symbols then
fixes the sign. His Theorem~8.1 concerns a motive $M$ over the ring of integers of a $p$-adic field with a quadratic form
$q$: if the Betti realisation $V_{\mathrm B}$ of $M$ and the space $V_Z$ of numerical classes of its special fibre both
have dimension two, and $q$ polarises $V_{\mathrm B}$, then $q$ is positive definite on~$V_Z$ \cite[Thm.~8.1]{Ancona2021}.
For a motive of Hodge type $(1,-1)+(-1,1)$ the polarisation is negative definite on $V_{\mathrm B}$, so the theorem
already exhibits a reversal of sign between the Betti form and the form on algebraic classes; \cref{sec:reversal}
returns to this.

The method has since been extended in three directions. Ito, Ito and Koshikawa proved $\Hdg$ for the square of a K3
surface and for all powers of certain K3 surfaces, using CM liftings and the Kuga--Satake construction
\cite{ItoItoKoshikawa2025}. Koshikawa proved the numerical form for the square of a simple abelian variety of prime
dimension \cite{Koshikawa2024}. Agugliaro constructed, for every prime $p$ and every $g>4$, infinitely many abelian
varieties of dimension $g$ over $\overline{\F}_p$ satisfying $\Hdg$, with Tate classes that are neither Lefschetz
classes nor specialisations of Hodge classes of CM lifts \cite{Agugliaro2026}, and proved $\Hdg$ for powers of abelian
threefolds (preprint, \cite{Agugliaro2025}). Ancona and Marmora proved that for varieties over finite fields with a CM
lifting, such as abelian varieties and products of K3 surfaces, the signature predicted by $\Hdg$ holds modulo four:
the discriminant and the Hilbert symbol of the intersection form are those predicted \cite{AnconaMarmora2025}.
Harashita gave an elementary proof of $\Hdg$ for Hermitian hypersurfaces, whose middle cohomology is spanned by linear
subspaces, with an explicit $p$-adic bound (preprint, \cite{Harashita2026}).

On the side of the Tate conjecture, which together with $\Hdg$ yields $D$, Broe proved the Tate conjecture for abelian
fourfolds over finite fields, deducing all the standard conjectures for them (preprint, \cite{Broe2026}), and Broe and
Jiang extended it to abelian fourfolds over finitely generated fields (preprint, \cite{BroeJiang2026}); both reduce to
Markman's algebraicity of Weil classes \cite{Markman2025}. Milne's survey \cite{Milne2016} describes the relation
between the Tate conjecture, the Hodge-type conjecture and the Riemann hypothesis over finite fields.

Every unconditional case above is of abelian or K3 type, or is spanned by linear cycles: the motive in question is
reached from abelian varieties or K3 surfaces by known algebraic correspondences, or has all its cohomology algebraic.
The methods use either a CM lift, whose Betti realisation supplies the sign at the archimedean place, or a
representation-theoretic argument on a motive with large symmetry.

\subsection{The methods}\label{ss:frontier-methods}
The proofs of the arithmetic cases share a structure, which we describe because the method of this paper modifies it.

\emph{Reduction to small blocks.} Ancona decomposes the motive of an abelian fourfold $A$ over $\Fqbar$ by means of
Lefschetz classes and Frobenius into pieces on which the question reduces either to Lefschetz classes, for which
positivity follows from the Hodge index theorem and the structure of the Lefschetz ring, or to ``exotic'' motives of rank
two whose algebraic classes are not Lefschetz \cite[\S\S5--7]{Ancona2021}. This is a decomposition by algebraic
correspondences into blocks of small rank, as in \cref{thm:decide}.

\emph{A global form.} An abelian variety over a finite field, with a choice of CM structure, lifts to an abelian scheme
with complex multiplication over the ring of integers of a $p$-adic field, by a theorem of Tate in Honda--Tate theory, and
the motivic decomposition lifts with it \cite[Thm.~6.10, Cor.~6.12]{Ancona2021}. The exotic motive of rank two thereby
becomes the special fibre of a motive over the $p$-adic ring whose Betti realisation is a rational quadratic plane
$V_{\mathrm B}$ with a polarisation. The $\ell$-adic realisations of the special fibre, for $\ell\ne p$, are the localisations
of $V_{\mathrm B}$, by smooth proper base change. Ancona works with numerical equivalence throughout, because it is not
known that homological equivalence commutes with extension of scalars \cite[Rem.~6.9]{Ancona2021}.

\emph{The invariant at $p$.} The quadratic space of numerical classes $V_Z$, of dimension two, and $V_{\mathrm B}$ are compared
at every place. At $\ell\ne p$ they agree. At $\infty$, $V_{\mathrm B}$ has the sign of the polarisation. At $p$, the comparison
goes through the crystalline realisation and $p$-adic Hodge theory: Ancona computes the $p$-adic periods of the lift and
shows that the Hasse invariant of $V_Z\otimes\Q_p$ is the one that makes the product formula for $V_Z$ consistent with a
positive definite form \cite[\S\S10--13]{Ancona2021}. Reciprocity then forces $V_Z$ to be positive definite.

The theorem of Ancona and Marmora extends the computation at $p$ to all motives with a CM lift, and obtains the
discriminant and the Hasse invariant of the space of algebraic classes in general \cite{AnconaMarmora2025}; the
statement modulo four is what \cref{lem:real} allows one to deduce from such a computation. Ito, Ito and Koshikawa combine
their earlier results on CM liftings of K3 surfaces and on the Tate conjecture for the square of a K3 surface with the
positivity of the Rosati involution on the Kuga--Satake abelian variety \cite{ItoItoKoshikawa2025,KugaSatake1967}. The
Tate conjecture for K3 surfaces themselves is due to Charles and to Madapusi Pera \cite{Charles2013,MadapusiPera2015},
again through the Kuga--Satake construction, which Deligne had used to prove the Weil conjectures for K3 surfaces
\cite{Deligne1972}.

In these arguments the global form at the archimedean place is supplied by a lift of CM type, and the sign of the
algebraic classes is obtained by comparing the lift with the special fibre at $p$ through $p$-adic Hodge theory; the sign
of a block on the lift and the sign of the algebraic classes in its reduction need not agree (\cref{rem:ahc1-evidence}). (Harashita's
proof for Hermitian varieties is different in kind: the middle cohomology is spanned by explicit linear cycles and the
intersection matrix is computed directly.) The method of \cref{part:summit} keeps the reduction to small blocks and the reciprocity
argument, but obtains the global forms from the Betti realisation of a lift that is \emph{not} of CM type, through an
algebraic involution, and obtains the invariant at $p$ from Ogus's classification of supersingular K3 crystals rather
than from $p$-adic periods.

\subsection{The geometric summit}\label{ss:frontier-geometric}
Over $\C$ the Lefschetz conjecture is known for abelian varieties \cite{Lieberman1968}, for varieties whose cohomology
is spanned by algebraic classes, and in the following cases among fourfolds and their higher-dimensional relatives.
Charles and Markman proved all the standard conjectures for hyper-K\"ahler varieties deformation equivalent to Hilbert
schemes of points on K3 surfaces, by Verbitsky's theory of hyperholomorphic sheaves \cite{CharlesMarkman2013}. Foster
proved $B$ for hyper-K\"ahler varieties of generalised Kummer type in certain degrees and then for those of dimension
$4d$ (preprints, \cite{Foster2023,Foster2025}). Voisin proved $B$ in degree two for hyper-K\"ahler fourfolds covered by
Lagrangian subvarieties that have Picard number one and are general in moduli, and showed that for Lagrangian
fibrations $B$ in degree two follows from the SYZ conjecture on the divisor classes of such fibrations
\cite{Voisin2022}. Ancona, Cavicchi, Laterveer and
Sacc\`a proved $B$ for the hyper-K\"ahler tenfolds of Laza, Sacc\`a and Voisin, through a relative form of the
conjecture for Lagrangian fibrations satisfying the hypotheses of Ng\^o's support theorem (preprint, \cite{ACLS2023}),
and Hartlieb and Shah proved it for all hyper-K\"ahler varieties of OG10 type (preprint, \cite{HartliebShah2026}).
Arapura's notion of motivation gives $B$ for moduli spaces of sheaves on curves and surfaces that are motivated by the
underlying curve or surface \cite{Arapura2006}.

The methods for the geometric summit share a different structure. A criterion recorded by Charles and Markman reduces
$B(X)$ in a given degree to the existence of algebraic correspondences whose images span the cohomology in that degree
\cite[\S2]{CharlesMarkman2013}. For varieties of $K3^{[n]}$-type the required correspondences come from a moduli space $M$ of
sheaves on a K3 surface: the characteristic class of a universal family on $M\times M$, transported along a family of
deformations, remains algebraic on every projective fibre, by Markman's theorem relying on Verbitsky's hyperholomorphic
sheaves \cite[Thm.~4.1]{CharlesMarkman2013}, and a study of the cohomology ring shows that it generates enough. The
results for OG10 type use twisted hyperholomorphic sheaves built from Lagrangian fibrations \cite{HartliebShah2026};
Arapura's results reduce to curves and surfaces through dominating correspondences \cite{Arapura2006}. In each case an algebraic cycle is produced by a geometric
construction tied to the specific type of the variety.

Two results bear directly on \cref{sec:ahc2}. Maulik, Shen and Yin proved that the decomposition theorem for the
Hitchin fibration is induced by algebraic cycles, and that the inverse of the relative hard Lefschetz isomorphism is
induced by a relative algebraic correspondence (preprint, \cite{MaulikShenYin2024}); this is the motivic decomposition
conjecture of Corti and Hanamura \cite{CortiHanamura2000} and the relative Lefschetz conjecture in one case. De Cataldo
and Migliorini's Hodge-theoretic proof of the decomposition theorem \cite{deCataldoMigliorini2005} supplies the two
commuting Lefschetz actions on which \AHCII{} is built. Beilinson showed that the standard conjectures would follow from
the existence of a motivic $t$-structure, or from a weak form of Suslin's Lawson homology conjecture
\cite{Beilinson2012}.

For a general fourfold over $\C$ none of these applies, and $B$ is open; it is open already in degree two for general
threefolds (\cref{ss:known}).

\subsection{A summary}\label{ss:summary-table}
\Cref{tab:known} summarises the classes of varieties of dimension four or of the relevant degree for which one of the
two summits is known, with the method. Entries marked P are preprints.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}
  >{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\toprule
Class & Statement & Method\\\midrule
divisors, any dimension, any characteristic & $\Hdg$ for $j=1$ & Hodge index theorem \cite{Grothendieck1958}\\
abelian varieties & $B$ & Lieberman \cite{Lieberman1968}\\
abelian fourfolds over $\Fqbar$ & $\Hdg$ & rank-two motives, $p$-adic periods \cite{Ancona2021}\\
squares and powers of K3 surfaces over $\Fqbar$ & $\Hdg$ & CM lifts, Kuga--Satake \cite{ItoItoKoshikawa2025}\\
squares of simple abelian varieties of prime dimension & numerical $\Hdg$ & \cite{Koshikawa2024}\\
powers of abelian threefolds; examples in every $g>4$ & $\Hdg$ & \cite{Agugliaro2025} (P), \cite{Agugliaro2026}\\
CM-liftable varieties over $\Fqbar$ & signature mod $4$ & Hilbert symbol at $p$ \cite{AnconaMarmora2025}\\
Hermitian hypersurfaces & $\Hdg$ & linear cycles \cite{Harashita2026} (P)\\
abelian fourfolds over $\Fqbar$ & Tate, hence $D$ & Weil classes \cite{Broe2026,BroeJiang2026} (P)\\
$K3^{[n]}$ type & $B$, all & hyperholomorphic sheaves \cite{CharlesMarkman2013}\\
generalised Kummer type & $B$ & \cite{Foster2023,Foster2025} (P)\\
OG10 type & $B$ & Lagrangian fibrations \cite{ACLS2023,HartliebShah2026} (P)\\
Hitchin systems & relative $B$, decomposition & \cite{MaulikShenYin2024} (P)\\
unirational fourfolds, moduli of sheaves on curves and surfaces & $B$ & motivation \cite{Arapura2006}\\
\midrule
hypergeometric summands of three fourfolds of Hodge type $(1,1,1,1,1)$ & numerical $\Hdg$ outside $E\cup T$, under \cref{hyp:geometric}
  & Levelt splitting, Ogus, reciprocity (this paper)\\
\bottomrule
\end{tabular}
\caption{Known cases of the two summits and nearby statements.}\label{tab:known}
\end{table}

\subsection{The gap}\label{ss:gap}
The fourfolds over finite fields for which $\Hdg$ in codimension two is unknown include all those whose middle
cohomology contains a transcendental part with $h^{4,0}>0$ that is not of abelian or K3 type in the above sense: the
part is not known to be reached from abelian varieties or K3 surfaces by an algebraic correspondence compatible with
the intersection forms. For such a part there is no CM lift to supply the archimedean sign, and no known algebraic
correspondence to transport positivity from a case already settled. Hypergeometric motives of weight four with Hodge
numbers $(1,1,1,1,1)$ are of this kind; the Dwork family of sextic fourfolds
\[
  x_0^6+x_1^6+\dots+x_5^6-6\psi\,x_0x_1\cdots x_5=0
\]
is the classical example, and its primitive middle cohomology carries such a motive. At a prime where the Tate classes
of such a motive form a block of rank three that does not split, the local data do not determine the sign; we call such
a prime a \emph{wall} (\cref{def:wall}). The Dwork walls are not resolved in this paper. What we show is that when an
algebraic involution splits the Tate part into pieces of rank at most two, the local data do determine the sign, and
the sign is the Newton--Hodge sign rather than the Betti sign. Among the hypergeometric data of rank at most eight with
$\beta\equiv\alpha+\frac12$, the three motives \eqref{eq:worlds} are the only ones of rank five with Hodge numbers
$(1,1,1,1,1)$ (\cref{prop:scan}).

\AHMpart{part:ahm}{Alien Hodge Motives}
\section{Local data}\label{sec:local}

This section collects the arithmetic of quadratic forms and the structure of Frobenius on the cohomology of varieties
over finite fields that the rest of the paper uses. Everything in it is classical except the notion of Newton--Hodge
sign in \cref{ss:nh-sign}.

\subsection{Quadratic forms over \texorpdfstring{$\Q$}{Q} and its completions}\label{ss:forms}
For a place $v$ of $\Q$ and $a,b\in\Q_v^\times$ the Hilbert symbol $\hilb{a}{b}{v}\in\{\pm1\}$ is $1$ if and only if
$ax^2+by^2=z^2$ has a nonzero solution in $\Q_v$. It is symmetric and bimultiplicative, depends on $a$ and $b$ only modulo
squares, and satisfies $\hilb{a}{-a}{v}=1$. At $v=\infty$ it is $-1$ exactly when $a<0$ and $b<0$. At an odd prime $p$,
writing $a=p^\alpha u$ and $b=p^\beta w$ with $u,w$ units,
\begin{equation}\label{eq:hilbert-odd}
  \hilb{a}{b}{p}=(-1)^{\alpha\beta\frac{p-1}{2}}\Bigl(\frac{u}{p}\Bigr)^{\beta}\Bigl(\frac{w}{p}\Bigr)^{\alpha};
\end{equation}
in particular $\hilb{a}{b}{p}=1$ when $a$ and $b$ are both units. At $p=2$, with $a=2^\alpha u$, $b=2^\beta w$ and $u,w$ odd, and with
$\epsilon(u)\equiv\frac{u-1}{2}$ and $\omega(u)\equiv\frac{u^2-1}{8}$ modulo $2$,
\begin{equation}\label{eq:hilbert-two}
  \hilb{a}{b}{2}=(-1)^{\epsilon(u)\epsilon(w)+\alpha\,\omega(w)+\beta\,\omega(u)}
\end{equation}
\cite[Ch.~III, Thm.~1]{Serre1973}. For example $\hilb{-1}{-1}{2}=-1$, $\hilb{2}{u}{2}=(-1)^{\omega(u)}$, and $\hilb{-7}{-1}{2}=1$,
since $-7$ is a square in $\Q_2$. For $a,b\in\Q^\times$ the symbol is $1$ at all but
finitely many places, and Hilbert's reciprocity law
\begin{equation}\label{eq:product}
  \prod_{v}\hilb{a}{b}{v}=1
\end{equation}
holds, the product running over all places of $\Q$ \cite[Ch.~III, \S2]{Serre1973}.

A nondegenerate quadratic form $f\simeq\form{a_1,\dots,a_n}$ over $\Q_v$ has two invariants: its discriminant
$d(f)=a_1\cdots a_n\in\Q_v^\times/\Q_v^{\times2}$, and its Hasse invariant
$\ve_v(f)=\prod_{i<j}\hilb{a_i}{a_j}{v}$, which does not depend on the diagonalisation. Over $\Q_p$ the rank, the
discriminant and the Hasse invariant classify $f$; over $\R$ the rank and the signature do. A rational form $f$ is
classified by its rank, its discriminant in $\Q^\times/\Q^{\times2}$, its signature and its Hasse invariants at all
primes (the Hasse--Minkowski theorem); conversely, local data $(d,\ve_v,\text{signature})$ that satisfy
$\prod_v\ve_v=1$ and the obvious compatibilities at~$\infty$ are those of a rational form \cite[Ch.~IV,
\S3]{Serre1973}. We shall use three elementary consequences.

\begin{lemma}\label{lem:orth-hasse}
For forms $f$, $g$ over $\Q_v$, $\ve_v(f\oplus g)=\ve_v(f)\,\ve_v(g)\,\hilb{d(f)}{d(g)}{v}$ and $d(f\oplus g)=d(f)d(g)$.
\end{lemma}

\begin{proof}
Diagonalise $f=\form{a_1,\dots,a_m}$ and $g=\form{b_1,\dots,b_k}$; the pairs $(i,j)$ with $i<j$ in $f\oplus g$ are the
pairs inside $f$, the pairs inside $g$, and the pairs $(a_i,b_j)$, whose symbols multiply to
$\prod_{i,j}\hilb{a_i}{b_j}{v}=\hilb{d(f)}{d(g)}{v}$ by bimultiplicativity.
\end{proof}

\begin{lemma}[Representation by a binary form]\label{lem:binary-rep}
Let $f$ be a nondegenerate binary form over $\Q_v$ and $r\in\Q_v^\times$. Then $f$ represents $r$ if and only if
$\hilb{r}{-d(f)}{v}=\ve_v(f)$.
\end{lemma}

\begin{proof}
This is the case $n=2$ of the representation criterion of \cite[Ch.~IV, \S2.2]{Serre1973}: $f$ represents $r$ if and
only if $f\oplus\form{-r}$ represents zero, and for the ternary form $f\oplus\form{-r}$ this condition is expressed
through its invariants. For $f=\form{a,b}$ the computation reduces to $\hilb{r}{-ab}{v}=\hilb{a}{b}{v}$.
\end{proof}

\begin{lemma}[The real invariants]\label{lem:real}
Let $f$ be a rational form of rank $n$ with $s_-$ negative entries in a diagonalisation over $\R$. Then
$\sgn d(f)=(-1)^{s_-}$ and $\ve_\infty(f)=(-1)^{s_-(s_--1)/2}$. In particular the finite invariants of $f$ determine
$s_-$ modulo~$4$: if $f$ and $g$ have the same rank and the same discriminant and Hasse invariant at every prime, then
$s_-(f)\equiv s_-(g)\pmod 4$.
\end{lemma}

\begin{proof}
The first two formulas follow from the definitions, since $\hilb{a}{b}{\infty}=-1$ only for $a,b<0$. If $f$ and $g$
agree at every prime, the product formula \eqref{eq:product} applied to the entries of their diagonalisations gives
$\ve_\infty(f)=\ve_\infty(g)$, and the discriminants, being equal at every prime, agree in sign. The parities of $s_-$
and of $s_-(s_--1)/2$ determine $s_-$ modulo~$4$.
\end{proof}
\lean{GaiMua.Base.ModFour.local_data_mod4,GaiMua.Base.ModFour.mod4_sharp,GaiMua.Base.ModFour.hasse_formula,GaiMua.Base.Hilbert.product_formula}

\Cref{lem:real} is sharp: the forms $\form{1,1,1,1}$ and $\form{-1,-1,-1,-1}$ have the same invariants at every prime.
Ancona and Marmora proved that for varieties with a CM lifting the signature on algebraic classes is the predicted one
modulo four \cite{AnconaMarmora2025}; in the language of \cref{lem:real} this is the statement that the finite
invariants of the space of algebraic classes are those of a definite form of the predicted sign.

\begin{lemma}[Square classes]\label{lem:square-class}
Let $a,b\in\Q^\times$ with $b>0$. If $ab$ is a square in $\Q_\ell$ for all but finitely many primes $\ell$, then $a>0$.
\end{lemma}

\begin{proof}
If $a<0$, then $ab=-m$ with $m>0$, and $-m$ is not a square modulo infinitely many primes: write $m=s^2m_0$ with $m_0$
squarefree; by quadratic reciprocity and Dirichlet's theorem there are infinitely many primes $\ell\nmid 2m_0$ with
$\bigl(\frac{-m_0}{\ell}\bigr)=-1$.
\end{proof}
\lean{SpinorTate.sign_by_square_class,SpinorTate.pos_of_local_squares}

\subsection{Hermitian lines}\label{ss:hermitian}
Let $L$ be a field of characteristic zero, $\Delta\in L^\times$, and $E_L=L[x]/(x^2-tx+1)$ with $t^2-4=\Delta$, an \'etale
quadratic $L$-algebra with involution $\bar{\ }$ exchanging the roots; write $N$ for its norm. A binary quadratic space
$W$ over $L$ with an isometry $\phi$ of characteristic polynomial $x^2-tx+1$ and $\Delta\ne0$ is a free $E_L$-module of
rank one, $x$ acting by $\phi$.

\begin{lemma}[Hermitian lines]\label{lem:hermitian}
In this situation there is $a\in L^\times$, unique modulo $N(E_L^\times)$, such that $\langle u,v\rangle=\Tr_{E_L/L}(a\,u\bar v)$
for $u,v\in W\simeq E_L$. In the basis $1,\sqrt\Delta$ of $E_L$ the form is $\form{2a,-2a\Delta}$, so that
\[
  d(W)\equiv-\Delta,\qquad \ve(W)=\hilb{2a}{\Delta}{L}
\]
when $L$ is a local field, where $\hilb{\,}{\,}{L}$ is the Hilbert symbol of $L$.
\end{lemma}

\begin{proof}
A symmetric bilinear form $b$ on $E_L$ with $b(xu,xv)=b(u,v)$ satisfies $b(xu,v)=b(u,x^{-1}v)=b(u,\bar xv)$, since
$x\bar x=1$; so multiplication by $x$, hence by every element of $E_L$, is adjoint to multiplication by its conjugate. The
linear form $\lambda(w)=b(w,1)$ on $E_L$ then determines $b$, through $b(u,v)=b(u\bar v,1)=\lambda(u\bar v)$. The symmetric
condition $b(u,v)=b(v,u)$ says $\lambda(w)=\lambda(\bar w)$, so $\lambda$ factors through the trace: $\lambda=\Tr(a\,\cdot\,)$
for a unique $a\in L$, nonzero as $b$ is. Replacing the identification $W\simeq E_L$ by its composite with multiplication by
$c\in E_L^\times$ replaces $a$ by $aN(c)$. In the basis $1,\sqrt\Delta$, $\Tr(a)=2a$, $\Tr(a\sqrt\Delta\cdot\overline{\sqrt\Delta})
=-2a\Delta$ and $\Tr(a\sqrt\Delta)=0$. Finally $\hilb{2a}{-2a\Delta}{L}=\hilb{2a}{-2a}{L}\hilb{2a}{\Delta}{L}=\hilb{2a}{\Delta}{L}$.
\end{proof}

The class of $a$ in $L^\times/N(E_L^\times)$, a group of order two when $E_L$ is a field and trivial when it is split, is the
\emph{hermitian class} of $W$; by local class field theory it is detected by $\hilb{a}{\Delta}{L}$. Thus a binary block
on which Frobenius acts with irreducible characteristic polynomial carries, at each place, exactly one bit of information
beyond its discriminant, and this bit is a norm residue symbol. When $E=\Q(\sqrt\Delta)$ is imaginary quadratic and the
local spaces $W_v$ are the localisations of a global hermitian line $\Tr(a\,u\bar v)$, $a\in\Q^\times$, the global form is
definite of sign $\sgn(a)$, and reciprocity gives $\prod_{v<\infty}\hilb{2a}{\Delta}{v}=\hilb{2a}{\Delta}{\infty}=\sgn(a)$.

\subsection{Frobenius on the cohomology of a motive over a finite field}\label{ss:frobenius}
Let $q$ be a power of a prime $p$, and let $X$ be a smooth projective variety of dimension $2m$ over $\Fq$. Let $e$ be a
self-adjoint idempotent correspondence of degree zero on $X$ with rational coefficients, and assume that $e$ acts on
$H^*(X_{\Fqbar})$ through $H^{2m}$; by the theorem of Katz and Messing \cite{KatzMessing1974} the K\"unneth projectors
of $X$ are algebraic over a finite field, so this can always be arranged by composing with $\pi_{2m}$. For a prime
$\ell\neq p$ put
\[
  M_\ell=e\,\Het^{2m}(X_{\Fqbar},\Ql(m)),\qquad \langle x,y\rangle=\deg(x\cup y),
\]
a nondegenerate symmetric space over $\Ql$ (since $e$ is self-adjoint), and let $\phi$ be the geometric Frobenius over
$\Fq$; with the twist by $\Ql(m)$ it is an isometry of $M_\ell$. By Deligne's theorem \cite{Deligne1974} and the
theorem of Katz and Messing, its characteristic polynomial $P_M(x)$ has rational coefficients independent of~$\ell$, and
its roots have absolute value~$1$ in every complex embedding.

\begin{definition}[Frobenius blocks]\label{def:block}
For a monic irreducible factor $f$ of $P_M$ over $\Q$, the \emph{Frobenius block} $M_{\ell,f}$ is the generalised
eigenspace $\ker f(\phi)^N$, $N\gg0$. The \emph{Tate part} $\Tate_\ell(M)$ is the sum of the blocks with $f$ cyclotomic,
that is, the subspace on which $\phi$ is unipotent after replacing $q$ by a power. A block, or $M$ itself, is
\emph{potentially Tate} if it is contained in the Tate part.
\end{definition}

Since $\phi$ is an isometry, $\langle\ker f(\phi)^N,\ker g(\phi)^N\rangle=0$ unless $g$ is the reciprocal polynomial of
$f$; as the roots of $P_M$ lie on the unit circle, every irreducible factor is self-reciprocal or one of $x\pm1$, so the
blocks are pairwise orthogonal and $M_\ell$ is their orthogonal sum. A block with $f$ of degree two and not cyclotomic is
a binary space on which $\phi$ is a rotation.

\begin{lemma}\label{lem:alg-in-tate}
The class of every algebraic cycle of codimension $m$ on $X_{\Fqbar}$, projected by $e$, lies in $\Tate_\ell(M)$.
Let $Z(M)\subset M_\ell$ be the $\Q$-span of these projected classes. For $z,z'\in Z(M)$ the number $\langle z,z'\rangle$ is
rational, and it is the intersection number of the corresponding cycles projected by~$e$.
\end{lemma}

\begin{proof}
A cycle on $X_{\Fqbar}$ is defined over some $\F_{q^r}$, so its class is fixed by $\phi^r$; the projector $e$ is
defined over $\Fq$ and commutes with $\phi$. The cup product of cycle classes computes intersection numbers, which are
integers, and $e$ is a correspondence with rational coefficients, so $e\cdot\cl(Z)$ is the class of the rational cycle
$e_*Z$.
\end{proof}

The Hodge-type conjecture, restricted to a summand $e$ contained in the primitive part, is the statement that
$(-1)^m\langle\,,\rangle$ is positive definite on $Z(M)$; it includes the statement that a nonzero class in $Z(M)$ is not
numerically trivial.

At $p$ we use the crystalline realisation. Let $k=\Fqbar$, $W=W(k)$, $K_0=W[1/p]$, and let $D=e\,\Hcris^{2m}(X_k/W)\otimes
K_0$ with its cup product and its $\sigma$-semilinear Frobenius~$F$. Write $q=p^a$; the $K_0$-linear map $F^a$ has
characteristic polynomial $q^{m\cdot\rank M}P_M(x/q^m)$ \cite{KatzMessing1974}, so that the \emph{Newton slopes} of a
block, defined as the $q$-adic valuations of the roots of $f$ plus $m$, are the slopes of the corresponding
sub-isocrystal of $D$ in the normalisation where $F^a$ has slopes in $[0,2m]$. If $X$ lifts to characteristic zero with
torsion-free crystalline cohomology and degenerate Hodge spectral sequence, Mazur's theorem \cite{Mazur1973} says that the
Newton polygon of $D$ lies above its Hodge polygon, with the same end points; the same holds for a summand cut out by a
projector compatible with Frobenius and with the Hodge filtration.

\begin{lemma}[Crystalline cycle classes]\label{lem:cris-class}
Let $Z$ be a cycle of codimension $m$ on $X_k$. Its crystalline class $\cl(Z)\in\Hcris^{2m}(X_k/W)\otimes K_0$
satisfies $F(\cl Z)=p^m\cl(Z)$.
\end{lemma}

\begin{proof}
The absolute Frobenius $F_X$ of $X_k$ is the identity on the underlying space and raises functions to the $p$-th power,
so $F_X^{-1}(Z)$ is supported on $Z$ with multiplicity $p^m$, i.e.\ $F_X^*[Z]=p^m[Z]$. The crystalline cycle class of
Gillet and Messing is compatible with pull-back and with the intersection product \cite{GilletMessing1987}, and $F$ is
the map induced by $F_X$.
\end{proof}

\subsection{Isocrystals, slopes and supersingular blocks}\label{ss:isocrystals}
By the Dieudonn\'e--Manin classification \cite{Manin1963}, an $F$-isocrystal over the algebraically closed field $k$
decomposes canonically as a direct sum of isoclinic parts $D_\lambda$, $\lambda\in\Q$, on which $F$ has slope $\lambda$; the
multiset of slopes, each counted with the dimension of its part, is the Newton polygon. Over $\Fq$, $F^a$ is linear and the
slopes are the $q$-adic valuations of its eigenvalues, so the decomposition of $D$ into isoclinic parts refines the
decomposition into Frobenius blocks: the part of a block $B$ with polynomial $f$ has the slopes $m+v_q(\alpha)$, $\alpha$
running over the roots of $f$ in $\overline\Q_p$. A block is \emph{supersingular} if all its slopes equal $m$. A potentially
Tate block is supersingular. Conversely, a supersingular block is potentially Tate: its eigenvalues $\alpha$ before
normalisation are algebraic integers with $\alpha\bar\alpha=q^{2m}$ in every complex embedding, so $q^{-m}\alpha$ is a unit at
every finite place and has absolute value one at every archimedean place, and is a root of unity by Kronecker's theorem.

For a supersingular part $D_m$, the $\Q_p$-space $T=\{x\in D_m:Fx=p^mx\}$ has $T\otimes_{\Q_p}K_0=D_m$, since $p^{-m}F$ is a
$\sigma$-linear bijection of slope zero, whose fixed points form a $\Q_p$-structure \cite{Manin1963}. The cup product restricts
to a nondegenerate $\Q_p$-valued form on $T$, and $T$ is the natural $p$-adic counterpart of the spaces $\Tate_\ell(M)$ for
$\ell\ne p$; it contains the crystalline classes of algebraic cycles by \cref{lem:cris-class}. The theory of supersingular
K3 crystals of Ogus, recalled in \cref{ss:ogus}, computes the invariants of an integral version of this space in weight two.

Katz's Hodge--Newton decomposition \cite{Katz1979} says that if a break point of the Newton polygon of an $F$-crystal lies on
its Hodge polygon, the crystal splits accordingly. We use only the inequality of Mazur and its consequence for the
first slope: for a summand whose Hodge numbers are $h^{3,1}=h^{1,3}=1$, the Newton slopes lie in $[1,3]$, and they are
$(2,2)$ precisely when the summand is supersingular.

\subsection{Newton--Hodge type and sign}\label{ss:nh-sign}
Let $V$ be a polarised rational Hodge structure of even weight $2m$, primitive with respect to the polarisation, and let
$Q$ be the form $\langle\,,\rangle$ (so that for the primitive middle cohomology of a variety of dimension $2m$, $Q$ is the
cup product). The Hodge--Riemann relations say that $i^{p-q}(-1)^mQ(x,\bar x)>0$ for $0\ne x\in V^{p,q}$; equivalently,
the restriction of $Q$ to the real subspace $(V^{p,q}\oplus V^{q,p})_\R$ is definite of sign
\begin{equation}\label{eq:hr-sign}
  \sgn_{p,q}=(-1)^{p}\qquad(p+q=2m).
\end{equation}
Indeed $i^{p-q}(-1)^m=(-1)^{(p-q)/2+m}=(-1)^p$. For a fourfold ($m=2$) the types $(4,0)$, $(3,1)$ and $(2,2)$ have
signs $+$, $-$, $+$; algebraic classes have type $(m,m)$ and sign $(-1)^m$, which is the sign that $\Hdg$ predicts.

Over a finite field there is no Hodge structure, but there are Newton slopes, and Mazur's theorem says that they are the
best available substitute for the Hodge filtration. This suggests assigning to each slope the sign that
\eqref{eq:hr-sign} assigns to the Hodge type of the same index.

\begin{definition}[Newton--Hodge type and sign]\label{def:nh-sign}
Let $B$ be a Frobenius block of a motive $M$ of weight $2m$ over $\Fq$ whose Newton slopes $\lambda_1,\dots,\lambda_n$
are integers. Its \emph{Newton--Hodge type} is the multiset of pairs $(\lambda_i,2m-\lambda_i)$, and its
\emph{Newton--Hodge signature} is the pair $(s_+,s_-)$ where $s_+$ (resp.\ $s_-$) is the number of $i$ with $\lambda_i$
even (resp.\ odd). We say that $B$ has \emph{definite Newton--Hodge sign} $(-1)^\lambda$ when all its slopes are congruent
to $\lambda$ modulo~$2$.
\end{definition}

A Tate block has all slopes equal to $m$ and Newton--Hodge sign $(-1)^m$; the conjecture $\Hdg$ asks that algebraic
classes carry exactly this sign. An ordinary block of slopes $0$ and $2m$ has Newton--Hodge type $(2m,0)+(0,2m)$ and
sign~$+$. The interest of the definition lies in the blocks where the Newton--Hodge type differs from the Hodge type of a
lift: a block of Hodge type $(3,1)+(1,3)$ on a lift, negative in Betti cohomology by \eqref{eq:hr-sign}, which becomes
supersingular with slopes $(2,2)$ at a prime $q$, has Newton--Hodge sign~$+$. \Cref{thm:A}(iii) says that in the three
motives \eqref{eq:worlds} the algebraic classes of such a block follow the Newton--Hodge sign, not the Betti sign.

\section{Alien Hodge Motives}\label{sec:definition}

\subsection{The definition}\label{ss:def}
Throughout, $q=p^a$ is a power of an odd prime, $k=\Fqbar$, and $m\ge1$. A quadratic space over a field $L$ means a
finite-dimensional $L$-vector space with a nondegenerate symmetric bilinear form. An Alien Hodge Motive is written
$\MotAH$; the subscript distinguishes the structure defined below from a motive, for which the letter $\Mot$ is
kept.

\begin{definition}[Alien Hodge Motive]\label{def:ahm}
A pure \emph{Alien Hodge Motive} of weight $2m$ over $\Fq$ is a tuple
\[
  \MotAH=\bigl((M_\ell,\phi_\ell)_{\ell\ne p},\ (D,F),\ P,\ Z,\ \mathcal A\bigr)
\]
consisting of the following data.
\begin{enumerate}[label=\textup{(AHM\arabic*)},leftmargin=4em]
\item For every prime $\ell\ne p$, a quadratic space $M_\ell$ over $\Ql$ of rank $n$ with an isometry $\phi_\ell$, whose
  characteristic polynomial is a fixed polynomial $P\in\Q[x]$ all of whose roots lie on the unit circle in every complex
  embedding.
\item A quadratic space $D$ over $K_0=W(k)[1/p]$ of rank $n$ with a $\sigma$-semilinear bijection $F$ such that
  $\langle Fx,Fy\rangle=p^{2m}\sigma\langle x,y\rangle$, and such that the characteristic polynomial of the linear map
  $F^a$ is $q^{mn}P(x/q^m)$.
\item A finite-dimensional $\Q$-vector space $Z$ with a symmetric bilinear form, and for every $\ell\ne p$ a $\Q$-linear
  map $Z\to\Tate_\ell(M)$ preserving the forms, together with a $\Q$-linear map $Z\to\{x\in D:Fx=p^mx\}$ preserving the
  forms. Its elements are the \emph{algebraic classes} of~$\MotAH$.
\item The Newton--Hodge type of each block, determined by $(D,F)$ (\cref{def:nh-sign}).
\item A finite set $\mathcal A$ of \emph{local isometries}: for another Alien Hodge Motive $\MotAHp$ and blocks $B$ of
  $\MotAH$ and $B'$ of $\MotAHp$ with the same polynomial, a family of isometries $B_\ell\to B'_\ell$ for $\ell\ne p$ and
  $B_D\to B'_D$, compatible with Frobenius. We call $\mathcal A$ the \emph{atlas} of~$\MotAH$.
\end{enumerate}
A \emph{mixed} Alien Hodge Motive carries in addition a finite increasing filtration of each realisation, stable under
Frobenius and compatible with the forms, and a nilpotent endomorphism $N$ of the associated graded spaces with
$N\phi=q^{-1}\phi N$; the pure case is $N=0$. This paper uses only pure Alien Hodge Motives.
\end{definition}

The definition records what is visible from a finite field. The Hasse invariants of the spaces $M_\ell$ and of their
blocks, and the invariants of $D$ and of its Tate module, are data; the atlas allows blocks of different motives to be
compared place by place without a correspondence between them, which is the form in which the comparison with a CM
lift enters the work of Ancona \cite{Ancona2021}. The word \emph{alien} refers to (AHM4): the sign that the theory
attaches to a block at the archimedean place is read off the Frobenius at~$p$, and can differ from the sign of the
block in any Betti realisation.

\begin{example}[The motive of a summand]\label{ex:summand}
Let $X$ be smooth projective of dimension $2m$ over $\Fq$ and $e$ a self-adjoint projector as in \cref{ss:frobenius},
with $e$ acting on the primitive part of $H^{2m}$. Then $M_\ell=e\,\Het^{2m}(X_k,\Ql(m))$, the crystalline realisation
$D=e\,\Hcris^{2m}(X_k/W)\otimes K_0$, the polynomial $P=P_M$, the space $Z=Z(M)$ of \cref{lem:alg-in-tate} with its
crystalline classes (\cref{lem:cris-class}), and the empty atlas form an Alien Hodge Motive $\MotAH(X,e)$. The conditions
(AHM1) and (AHM2) are the theorems of Deligne and of Katz and Messing; (AHM3) is \cref{lem:alg-in-tate} and
\cref{lem:cris-class}.
\end{example}

\begin{example}[A supersingular K3 surface]\label{ex:k3}
Let $Y$ be a K3 surface over $\Fq$ whose reduction to $\Fqbar$ is supersingular, with an ample class $\xi$, and let $e$ be
the projector onto the primitive part of $H^2$; here $m=1$ and the relevant form is $-\langle\,,\rangle$. All
Newton slopes of $H^2$ are $1$, so $P^2_\ell$ is potentially Tate, of rank $21$, with Newton--Hodge sign $(-1)^1$ for
$\langle\,,\rangle$, that is, positive for $-\langle\,,\rangle$. By the Tate conjecture for K3 surfaces
\cite{Charles2013,MadapusiPera2015} the space $Z$ of primitive algebraic classes has rank $21$ over $\Q$ after a finite
extension of $\Fq$, and the Hodge index theorem says that $-\langle\,,\rangle$ is positive definite on it. Thus $Z$ itself
is a rational form $U_\Tate$ whose localisations are the Tate spaces at all places and whose signature is the
Newton--Hodge signature.

Suppose $Y$ lifts to a K3 surface $\tilde Y$ over the ring of integers of a $p$-adic field, embedded in $\C$, with $\xi$
lifting to an ample class. Let $T_{\mathrm B}$ be the transcendental part of the Betti cohomology of $\tilde Y_\C$, the
orthogonal complement of its N\'eron--Severi group; it is a rational Hodge structure of type $(2,0)+(1,1)+(0,2)$ of rank
$r\ge2$, and $\langle\,,\rangle$ has signature $(2,r-2)$ on it by \eqref{eq:hr-sign}. Let $V$ be the orthogonal complement
of the specialisation of $\mathrm{NS}(\tilde Y)$ in $\mathrm{NS}(Y_{\Fqbar})_\Q$. Then $V$ and $T_{\mathrm B}$ are two rational
quadratic spaces of rank $r$ with the same localisations at every $\ell\ne p$, both being the orthogonal complement of the
specialised N\'eron--Severi group in $H^2_\ell$; but $V$ is negative definite, by the Hodge index theorem, whereas
$T_{\mathrm B}$ has signature $(2,r-2)$. The positive plane of type $(2,0)+(0,2)$ has become, after supersingular reduction, a
part of the space of algebraic classes with the sign of type $(1,1)$. This is the phenomenon of \cref{thm:reversal} in
weight two, where it is a consequence of the Hodge index theorem; by \cref{lem:real} the two forms must then differ at
$p$, and indeed $\ve_p(V)$ is computed from Ogus's crystal.
\end{example}

When every local isometry in the atlas is induced by an algebraic correspondence, $\MotAH(X,e)$ together with its atlas is
determined by the Chow motive $(X,e)$ and the correspondences; in this sense an Alien Hodge Motive with $N=0$ and an
algebraic atlas is a classical pure motive with additional data. The extra structure is the reading of signs.

\subsection{Operations}\label{ss:operations}
A \emph{morphism} $\MotAH\to\MotAHp$ of Alien Hodge Motives of the same weight is a family of linear maps of the realisations,
$M_\ell\to M'_\ell$ for $\ell\ne p$ and $D\to D'$, commuting with Frobenius and with the forms up to a common rational factor,
together with a $\Q$-linear map $Z\to Z'$ compatible with them. Direct sums are formed place by place, with the orthogonal
sum of forms; tensor products are formed place by place, with the product forms, the tensor product of Frobenius maps,
and $Z\otimes Z'\to Z(\MotAH\otimes\MotAHp)$; the weight is additive. For the motive of a summand these operations are those of
Chow motives: the K\"unneth formula gives $\MotAH(X\times X',e\otimes e')=\MotAH(X,e)\otimes\MotAH(X',e')$, the exterior product of
cycles providing the map on algebraic classes.

\begin{lemma}\label{lem:nh-tensor}
Let $B$ and $B'$ be Frobenius blocks of $\MotAH$ and $\MotAHp$, of weights $2m$ and $2m'$, with integral Newton slopes. Every
Frobenius block of $B\otimes B'$ has the slopes $\lambda+\lambda'$, with $\lambda$ a slope of $B$ and $\lambda'$ one of $B'$, and the
Newton--Hodge signature of $B\otimes B'$ is the signature of the tensor product of forms of signatures $\mathrm{NH}(B)$ and
$\mathrm{NH}(B')$.
\end{lemma}

\begin{proof}
The eigenvalues of $F$ on the tensor product of isocrystals are the products of eigenvalues, so the slopes add. A slope
$\lambda+\lambda'$ is even exactly when $\lambda$ and $\lambda'$ have the same parity, and the tensor product of a definite form of sign
$\epsilon$ with one of sign $\epsilon'$ has sign $\epsilon\epsilon'$; counting dimensions gives the statement.
\end{proof}

The lemma is the Newton--Hodge counterpart of the fact that the Hodge--Riemann signs \eqref{eq:hr-sign} are multiplicative
under tensor products of polarised Hodge structures, the type $(p,q)\otimes(p',q')$ having sign $(-1)^{p+p'}$. In this sense
the Newton--Hodge signature behaves like the signature of a polarised Hodge structure attached to the Newton polygon. It is
a structure on the isocrystal and not on a lattice: it does not depend on a lift, and it is defined for every block.

\subsection{Betti lifts}\label{ss:lifts}
The motives of this paper come from varieties over number fields, and the essential additional datum is a global
rational quadratic space.

\begin{definition}[Betti lift]\label{def:lift}
A \emph{Betti lift} of an Alien Hodge Motive $\MotAH$ is a quadratic space $V_{\mathrm B}$ over $\Q$ together with
isometries $V_{\mathrm B}\otimes\Ql\simeq M_\ell$ for all $\ell\ne p$. If $V_{\mathrm B}$ carries a polarised Hodge
structure of weight $2m$ whose form is the given one, we call the lift \emph{Hodge}.
\end{definition}

\begin{lemma}\label{lem:lift}
Let $\mathcal X$ be smooth projective over $\Z[1/N]$, of relative dimension $2m$, let $e$ be a self-adjoint projector on
the generic fibre acting on primitive $H^{2m}$, and let $q=p^a$ with $p\nmid N$. Then the Betti realisation
$V_{\mathrm B}=e\,H^{2m}(\mathcal X(\C),\Q)(m)$ is a Hodge lift of $\MotAH(\mathcal X_{\Fq},e)$.
\end{lemma}

\begin{proof}
Artin's comparison theorem identifies $V_{\mathrm B}\otimes\Ql$ with $e\,\Het^{2m}(\mathcal X_{\Qbar},\Ql(m))$, compatibly
with cup products and with the action of correspondences \cite[Exp.~XI]{SGA4}; the smooth and proper base change theorem
identifies the latter with $e\,\Het^{2m}(\mathcal X_{\Fqbar},\Ql(m))$, again compatibly with cup products, and the
specialisation of the correspondence $e$ acts on the special fibre by the specialised cycle, compatibly with cycle
classes \cite[Ch.~20]{Fulton1998}.
\end{proof}

A Betti lift fixes the discriminant and all Hasse invariants of the whole space $M_\ell$ as those of a single rational
form. It does not fix the invariants of the individual blocks: the Frobenius decomposition $M_\ell=\bigoplus_fM_{\ell,f}$
is a decomposition over $\Ql$, and there is in general no rational form whose localisations are the blocks. This is the
source of the obstructions studied below.

\subsection{The invariants of a block}\label{ss:block-invariants}
Let $B$ be a block of $\MotAH$, with realisations $B_\ell$ for $\ell\ne p$. Its \emph{finite invariants} are the
discriminants $d_\ell(B)$ and Hasse invariants $\ve_\ell(B)$ for $\ell\ne p$, and, when $B$ is a Tate block, the
discriminant and Hasse invariant at $p$ of the $\Q_p$-space $T_p(B)=\{x\in B_D:Fx=p^mx\}$ when the latter is a lattice of
full rank, which is the case for supersingular blocks (\cref{prop:ogus}). We write
\[
  \beta(B)=\prod_{v\ \text{finite}}\ve_v(B)\in\{\pm1\}
\]
for the product of the finite Hasse invariants, when it is defined; by \eqref{eq:product}, if $B$ is the localisation
of a rational form $U$, then $\beta(B)=\ve_\infty(U)$. In the motive of a summand, $\ve_\ell(B)=1$ and $d_\ell(B)$ is a unit
for all but finitely many $\ell$: for $\ell$ large, the integral cohomology is a unimodular lattice and the block is cut
out of it by an idempotent of $\Z_\ell[\phi]$, so the block is unimodular.

The following elementary observation is the reason binary blocks are special.

\begin{lemma}[Discriminant of a binary block]\label{lem:disc-binary}
Let $W$ be a binary quadratic space over a field $L$ of characteristic not $2$, and $\phi\in\SO(W)$ with characteristic
polynomial $x^2-tx+1$, $t\ne\pm2$. Then $d(W)\equiv 4-t^2$ modulo squares.
\end{lemma}

\begin{proof}
In a basis, let the Gram matrix be $Q=\bigl(\begin{smallmatrix}u&r\\r&s\end{smallmatrix}\bigr)$ and
$\phi=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$ with $\phi^{\mathsf T}Q\phi=\mu Q$, $\det\phi=\mu$.
The identity
\[
  (us-r^2)\bigl(4\mu-(a+d)^2\bigr)=\bigl((ub+rd)-(ra+sc)\bigr)^2
\]
holds as a consequence of the three entries of $\phi^{\mathsf T}Q\phi=\mu Q$ and of $\det\phi=\mu$: it is the linear
combination $-s\cdot(1,1)+2r\cdot(1,2)-u\cdot(2,2)+(2r^2-2us)\cdot\det$ of these relations, as one checks by expansion.
With $\mu=1$ and $a+d=t$, and since $us-r^2\ne0$ and $4-t^2\ne0$, the right-hand side is a nonzero square.
\end{proof}
\lean{AlienHodgeNode1.disc_similitude}

Thus the discriminant of a non-Tate binary block is a rational number determined by $P$, positive since $|t|<2$. The
Hasse invariant of the block is not determined: a binary space with a rotation of characteristic polynomial $x^2-tx+1$
is a hermitian line over $L\otimes\Q(\sqrt{t^2-4})$, determined by one norm class.

\subsection{Walls}\label{ss:walls}
Let $\MotAH$ have a Betti lift $V_{\mathrm B}$, and suppose that the non-Tate part of $M_\ell$ is a sum of binary blocks.
If the Tate part $\Tate$ has rank one, its discriminant is $d(V_{\mathrm B})\prod_f d(M_{\ell,f})$, the product over the
non-Tate blocks, and by \cref{lem:disc-binary} this is a rational number independent of $\ell$; by
\cref{lem:square-class} the sign of every algebraic class in $\Tate$ is then determined. If $\Tate$ has rank at least
two, its discriminant is still determined, but its Hasse invariants are not: by \cref{lem:orth-hasse},
\[
  \ve_\ell(\Tate)=\ve_\ell(V_{\mathrm B})\,\ve_\ell(N)\,\hilb{d(\Tate)}{d(N)}{\ell},\qquad N=\Tate^\perp,
\]
and $\ve_\ell(N)$ depends on the unknown norm classes of the non-Tate blocks.

\begin{definition}[Wall]\label{def:wall}
Let $\MotAH$ be an Alien Hodge Motive with a Betti lift whose non-Tate part is a sum of binary blocks. A \emph{wall} of
$\MotAH$ is a Tate part of rank at least two that admits no orthogonal decomposition, by algebraic correspondences defined
over $\Fq$, into pieces each of which is either of rank one or has all its finite invariants determined by the Betti lift
and by $P$. A prime $q$ is a \emph{wall point} of a motive over a number field when the reduction at $q$ is a wall.
\end{definition}

In the terminology of the introduction, a wall is an obstruction locus: the local data of the realisations do not
determine the sign of the algebraic classes in it. The theorems of \cref{sec:walls} make this precise, and identify the
missing datum with a statement about the transcendental blocks alone. The Levelt involutions of \cref{sec:levelt} are
algebraic correspondences that split certain walls of rank three into a line and a block of rank two whose invariants
are global.

\section{Hermitian blocks and CM planes}\label{sec:hermitian}

This section treats the blocks that are not potentially Tate. They carry hermitian structures, and the question whether
their local hermitian spaces come from one global space is the content of part (a) of \AHCI{}. We also compute the
Newton--Hodge signs of CM planes, which explains the walls of the motives of \cref{part:summit}.

\subsection{Hermitian blocks}\label{ss:herm-blocks}
Let $B$ be a block of an Alien Hodge Motive that is not potentially Tate, with irreducible polynomial $f$ of degree $2d$, and
suppose $\phi$ acts semisimply on $B$, so that $B_\ell$ is a free module of some rank $\mu$ over $E_B\otimes\Ql$, where
$E_B=\Q[x]/(f)$. The roots of $f$ lie on the unit circle and are not real, so $E_B$ is a CM field, with totally real subfield
$F_B$ of degree $d$ generated by $x+x^{-1}$, and complex conjugation induces the involution $x\mapsto x^{-1}$. As in the proof
of \cref{lem:hermitian}, the form on $B_\ell$ is the trace of a unique hermitian form $h_\ell$ over $E_B\otimes\Ql$ with respect to
this involution:
\[
  \langle u,v\rangle=\Tr_{E_B\otimes\Ql/\Ql}h_\ell(u,v).
\]
A hermitian space of rank $\mu$ over the CM extension $E_w/F_w$ at a finite place $w$ of $F_B$ is classified by its
determinant in $F_w^\times/N(E_w^\times)$, a group of order two if $w$ is inert or ramified in $E_B$ and trivial if it splits; at
a real place $\iota$ of $F_B$ it is classified by its signature $(r_\iota,s_\iota)$, $r_\iota+s_\iota=\mu$. Landherr's theorem
\cite{Landherr1935} says that a global hermitian space over $E_B$ is determined by its localisations, and that local
hermitian spaces of rank $\mu$, almost all with unit determinant, are the localisations of a global one if and only if their
determinants satisfy the product formula
\begin{equation}\label{eq:landherr}
  \prod_{w<\infty}\bigl(\det h_w,E_B/F_B\bigr)_w\prod_{\iota}(-1)^{s_\iota}=1,
\end{equation}
where $(\,\cdot\,,E_B/F_B)_w$ is the norm residue symbol \cite[Ch.~10]{Scharlau1985}.

\begin{proposition}\label{prop:herm-block}
Let $B$ be as above, and prescribe signatures $(r_\iota,s_\iota)$ at the real places of $F_B$. If some place of $F_B$ above $p$
is not split in $E_B$, there is a global hermitian space over $E_B$ with the localisations $h_\ell$ at the places above
$\ell\ne p$ and the prescribed signatures. If every place of $F_B$ above $p$ splits in $E_B$, such a space exists if and only
if
\[
  \prod_{w\nmid p\infty}\bigl(\det h_w,E_B/F_B\bigr)_w=\prod_\iota(-1)^{s_\iota}.
\]
\end{proposition}

\begin{proof}
At the places above $p$ no localisation is prescribed. If one of them, $w_0$, is not split, choose the determinant at $w_0$
so that \eqref{eq:landherr} holds and the determinants at the other places above $p$ arbitrarily; Landherr's theorem
gives the global space. If all places above $p$ split, the norm residue symbols there are trivial, and \eqref{eq:landherr}
is the stated condition.
\end{proof}

For the blocks of a motive of geometric origin that are not potentially Tate, the places above $p$ are often split: a
block of a binary non-Tate type is always split at $p$ (\cref{prop:ahc1-binary}), and more generally an ordinary block is.
For such blocks \AHCI{}(a) is a genuine condition on the local data, a reciprocity law for the hermitian classes of the
realisations. For blocks with a non-split place above $p$ it holds automatically, with any signatures, and the conjecture
asks nothing beyond the existence of the right signature at infinity.

\subsection{CM planes}\label{ss:cm-planes}
Let $K$ be an imaginary quadratic field and $C$ a rank-two motive of weight $2m$ over a number field, of CM type with
multiplication by $K$, whose Betti realisation is a Hodge structure of type $(m+k,m-k)+(m-k,m+k)$ with $k\ge1$. Examples are
the motives of CM newforms of weight $2k+1$, twisted by $\Q(k-m)$; the plane $C$ of the motive $\Hone$ is of this kind, with
$K=\Q(i)$, $k=1$ and the form $\eta(4\tau)^6$ of weight three (\cref{ss:numerics}).

\begin{proposition}\label{prop:cm-plane}
Let $p$ be a prime of good reduction for $C$, unramified in $K$, and let $\phi$ be the normalised Frobenius at a prime above
$p$ of a field of definition, of residue degree one.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item If $p$ splits in $K$, the Newton slopes of $C$ are $m-k$ and $m+k$; the Newton--Hodge type is the Hodge type, and the
  Newton--Hodge sign of $C$ for $(-1)^m\langle\,,\rangle$ is $(-1)^k$, the Betti sign.
\item If $p$ is inert in $K$, $\phi$ is potentially Tate, with slopes $(m,m)$, and the Newton--Hodge sign of $C$ for
  $(-1)^m\langle\,,\rangle$ is $+1$.
\end{enumerate}
In particular the Newton--Hodge sign differs from the Betti sign exactly at the inert primes and for $k$ odd.
\end{proposition}

\begin{proof}
By the theory of complex multiplication \cite{Shimura1998}, the Frobenius eigenvalues of $C$ before normalisation are the
values $\pi,\bar\pi\in K$ of an algebraic Hecke character, and the ideal generated by $\pi$ is determined by the CM type:
if $p=\mathfrak p\bar{\mathfrak p}$ splits, $(\pi)=\mathfrak p^{m+k}\bar{\mathfrak p}^{m-k}$ for a suitable labelling, so the
$p$-adic valuations of $\pi$ and $\bar\pi$ at $\mathfrak p$ are $m+k$ and $m-k$. If $p$ is inert, $(\pi)=(p)^m$, so $\pi=\zeta p^m$
with $\zeta$ a unit of $K$ at every place, of absolute value one, hence a root of unity, and the normalised eigenvalues are
roots of unity. The signs follow from \cref{def:nh-sign} and \eqref{eq:hr-sign}: the type $(m\pm k,m\mp k)$ has sign
$(-1)^{m+k}$ for $\langle\,,\rangle$, that is $(-1)^k$ for $(-1)^m\langle\,,\rangle$, and the slopes $m\pm k$ give the same
Newton--Hodge sign; the slope $m$ gives $+1$.
\end{proof}

Thus for a CM plane of odd $k$, the walls are the primes inert in $K$, and at each of them \AHCI{} predicts the reversal of
\cref{thm:reversal}: the algebraic classes are positive for $(-1)^m\langle\,,\rangle$, while the Betti form of the plane is
negative. By the sign law (\cref{cor:odd-even}) this is equivalent to the $p$-adic condition $\hilb{r}{-ab}{p}=-1$ for
every algebraic class of square $r$, where $\form{a,b}$ is the Betti form. For $k=1$ the crystal of $C$, with its Frobenius divided by
$p^{m-1}$, has Hodge slopes $0$ and $2$ and is a K3 crystal of rank two in the sense of Ogus, and Ogus's theorem supplies
the condition (\cref{prop:ogus}). For odd $k\ge3$
the crystal is of a different type and the condition is open; for even $k$ there is no reversal and the condition reads
$\hilb{r}{-ab}{p}=+1$.

\subsection{Products of CM elliptic curves}\label{ss:cm-elliptic}
Let $E$ be an elliptic curve over $\Q$ with complex multiplication by $K$, and consider the surface $E\times E$. Its
cohomology $H^2$ contains $H^1(E)\otimes H^1(E)$, which over $K$ splits into the Hodge structures $H^{1,0}\otimes H^{1,0}$,
$H^{0,1}\otimes H^{0,1}$ and the two classes of type $(1,1)$ given by the graph of the identity and of the complex
multiplication. The transcendental plane $T$ is of type $(2,0)+(0,2)$, a CM plane with $m=1$ and $k=1$. By
\cref{prop:cm-plane}, at a prime inert in $K$ the curve $E$ is supersingular, $T$ becomes potentially Tate, and its
Newton--Hodge sign is that of $(1,1)$-classes. Here the Hodge index theorem on the surface $E\times E$ gives the sign of the
algebraic classes, which is negative for $\langle\,,\rangle$ on primitive classes: the reversal holds, as it must. This is the
simplest instance of the phenomenon, and the case of the plane $C$ of $\Hone$, in weight four, is its first instance
beyond divisors. \Cref{sec:cm-square} works the example out in full.

\section{A model case: the square of a CM elliptic curve}\label{sec:cm-square}

Before the walls of \cref{sec:walls} we follow the notions of this part through one surface on which every quantity can be
computed by hand and every statement can be checked against a classical theorem. The surface is the square of the
elliptic curve with complex multiplication by $\Z[i]$; the sign reversal of \cref{ss:cm-elliptic} becomes an explicit
computation with graphs of endomorphisms, and the sign law (\cref{thm:sign-law}, proved in \cref{sec:principles}) can be
seen at work on an algebraic class whose square is known. Since $m=1$, the form of the Hodge-type conjecture is
$Q=-\langle\,,\rangle$ (\cref{ss:nh-sign}), and the statements of \cref{sec:walls,sec:principles}, which are written for $m$ even,
are applied to $Q$.

\subsection{The curve and its reductions}\label{ss:ee-curve}
Let $E$ be the elliptic curve $y^2=x^3-x$ over $\Q$. It has good reduction at every odd prime, and complex multiplication
by $\Z[i]$, the automorphism $[i]$ being $(x,y)\mapsto(-x,iy)$; it is defined over $\Q(i)$. For an odd prime $p$ write
$a_p=p+1-\#E(\F_p)$ and $\pi$ for the $p$-power Frobenius endomorphism of the reduction, so that
$\pi^2-a_p\pi+p=0$ in $\End(E_{\F_p})$.

\begin{lemma}\label{lem:ee-ap}
If $p\equiv3\pmod4$, then $a_p=0$, $\pi^2=-p$, and $\pi\,[i]=-[i]\,\pi$; the reduction is supersingular. If
$p\equiv1\pmod4$, the reduction is ordinary and $\pi$ commutes with $[i]$.
\end{lemma}

\begin{proof}
Let $p\equiv3\pmod 4$ and $g(x)=x^3-x$. As $g(-x)=-g(x)$ and $-1$ is not a square modulo $p$, for each $x\in\F_p$ with
$g(x)\ne0$ exactly one of $g(x)$ and $g(-x)$ is a nonzero square, so the pair $\{x,-x\}$ carries exactly two affine points;
the three roots $0,\pm1$ of $g$ carry one point each. Hence $E$ has $p$ affine points over $\F_p$, $\#E(\F_p)=p+1$ and
$a_p=0$, so $\pi^2=-p$; a curve whose trace of Frobenius is divisible by $p$ is supersingular. The automorphism $[i]$
involves $i$, and $\pi\circ[i]=[i]^{(p)}\circ\pi$, where $[i]^{(p)}$ is $(x,y)\mapsto(-x,i^py)$ and $i^p=-i$; so
$\pi[i]=-[i]\pi$. If $p\equiv1\pmod4$, then $i\in\F_p$, $[i]$ is defined over $\F_p$ and commutes with $\pi$, and $p$
splits in $\Q(i)$; by the theorem of Deuring \cite{Shimura1998}, the reduction is ordinary and
$\pi$ is an element of $\Z[i]$ of norm $p$.
\end{proof}

For example $\#E(\F_5)=8$, so $a_5=-2$ and $\pi=-1\pm2i$; and $\#E(\F_3)=4$, so $a_3=0$.

\subsection{Graphs of endomorphisms}\label{ss:ee-graphs}
On the surface $X=E\times E$ over any algebraically closed field of characteristic different from $2$, let
$\theta_1=[E\times\{0\}]$ and $\theta_2=[\{0\}\times E]$, and for an endomorphism $f$ of $E$ let $\Gamma_f$ be its graph and
\[
  D_f=\Gamma_f-\theta_1-(\deg f)\,\theta_2 .
\]
For an endomorphism $f$ write $\hat f$ for its dual, so that $f\hat f=\deg f$, and $\Tr(f)=f+\hat f\in\Z$.

\begin{lemma}\label{lem:ee-graphs}
The classes $D_f$ are orthogonal to $\theta_1$ and $\theta_2$, and for endomorphisms $f,g$,
\[
  \langle D_f,D_g\rangle=-\Tr(f\hat g),\qquad \langle D_f,D_f\rangle=-2\deg f .
\]
\end{lemma}

\begin{proof}
One has $\theta_1^2=\theta_2^2=0$ and $\theta_1\cdot\theta_2=1$. The graph $\Gamma_f$ meets $\{0\}\times E$ in one point,
transversally, so $\Gamma_f\cdot\theta_2=1$; its intersection with $E\times\{0\}$ is the pull-back of the origin by $f$, of
degree $\deg f$, so $\Gamma_f\cdot\theta_1=\deg f$. Hence $D_f\cdot\theta_1=\deg f-\deg f=0$ and $D_f\cdot\theta_2=1-1=0$. The
intersection $\Gamma_f\cdot\Gamma_g$ is the degree of the pull-back of the origin by $f-g$, that is $\deg(f-g)$, for $f\ne g$;
and $\Gamma_f^2=0$ by adjunction, since $\Gamma_f\simeq E$ has genus one and the canonical class of $X$ is trivial, which is
$\deg(f-f)$ as well. Expanding,
\[
\begin{aligned}
  \langle D_f,D_g\rangle&=\deg(f-g)-(\deg f+\deg g)-(\deg f+\deg g)+(\deg f+\deg g)\\
  &=\deg(f-g)-\deg f-\deg g .
\end{aligned}
\]
Finally $\deg(f-g)=(f-g)(\hat f-\hat g)=\deg f+\deg g-(f\hat g+g\hat f)$, and $f\hat g+g\hat f=\Tr(f\hat g)$, since the dual of
$f\hat g$ is $g\hat f$.
\end{proof}

\subsection{The Betti lift}\label{ss:ee-betti}
Over $\C$, the four classes $\theta_1,\theta_2,D_1,D_{[i]}$ are algebraic and of type $(1,1)$. By \cref{lem:ee-graphs},
with $\deg1=\deg[i]=1$ and $\Tr(1\cdot\widehat{[i]})=\Tr(-[i])=0$, their Gram matrix is that of
\[
  N=\begin{pmatrix}0&1\\1&0\end{pmatrix}\oplus\form{-2,-2},
\]
nondegenerate of signature $(1,3)$. Let $T\subset H^2(X(\C),\Q)$ be the orthogonal complement of $N$.

\begin{proposition}\label{prop:ee-betti}
$T$ is a plane of Hodge type $(2,0)+(0,2)$, stable under $[i]^*$, and as a rational quadratic space $T\simeq\form{1,1}$.
The primitive part of $N$ for the ample class $\theta_1+\theta_2$ is negative definite.
\end{proposition}

\begin{proof}
By the K\"unneth formula, $H^2(X)=H^2(E)\otimes H^0(E)\oplus H^1(E)\otimes H^1(E)\oplus H^0(E)\otimes H^2(E)$. The outer
summands are spanned by $\theta_2$ and $\theta_1$ and form a hyperbolic plane. If $\alpha,\beta$ is a symplectic basis of
$H^1(E,\Q)$, the cup product on $H^1\otimes H^1$ is $\langle a\otimes b,c\otimes d\rangle=-(a\cdot c)(b\cdot d)$, which pairs
$\alpha\otimes\alpha$ with $\beta\otimes\beta$ and $\alpha\otimes\beta$ with $\beta\otimes\alpha$ and vanishes otherwise; so
$H^2(X,\Q)$ is an orthogonal sum of three hyperbolic planes. Its discriminant is $-1$ and its Hasse invariant at every place
is that of $\form{1,-1,1,-1,1,-1}$, namely $\hilb{-1}{-1}{v}^3=\hilb{-1}{-1}{v}$.

The space $N\otimes\C$ lies in $H^{1,1}$, which has dimension four, and is nondegenerate of dimension four; so
$N\otimes\C=H^{1,1}$ and $T\otimes\C=H^{2,0}\oplus H^{0,2}$. Hence $N=H^{1,1}\cap H^2(X,\Q)$, which every automorphism
of $X$ preserves; so $1\times[i]$ preserves $N$ and $T$. The discriminant of $T$ is
$d(H^2)/d(N)=(-1)/(-4)\equiv1$. By \cref{lem:orth-hasse}, with $d(T)\equiv1$,
$\ve_v(T)=\ve_v(H^2)\,\ve_v(N)$, and $N\simeq\form{1,-1,-2,-2}$ has $\ve_v(N)=\hilb{-1}{-2}{v}^2\hilb{-2}{-2}{v}=\hilb{-2}{-1}{v}$;
hence $\ve_v(T)=\hilb{-1}{-1}{v}\hilb{-2}{-1}{v}=\hilb{2}{-1}{v}=1$ at every place, since $2=1^2+1^2$ is a norm from
$\Q(i)$. The Hodge--Riemann relations \eqref{eq:hr-sign} give the sign $(-1)^2=+1$ to the type $(2,0)$, so $T$ is positive
definite. A positive definite binary form of discriminant $1$ and Hasse invariant $1$ everywhere is $\form{1,1}$ by the
Hasse--Minkowski theorem. Finally, the primitive part of $N$ is spanned by $\theta_1-\theta_2$, $D_1$ and $D_{[i]}$, with
squares $-2,-2,-2$ and orthogonal; it is negative definite, as the Hodge index theorem requires.
\end{proof}

Thus $V_{\mathrm B}=H^2(X(\C),\Q)$ is a Betti lift, in the sense of \cref{def:lift}, of the motive of the reduction
of $X$ at every odd prime, and the decomposition $V_{\mathrm B}=N\oplus T$ is defined by algebraic classes over $\Q(i)$.
The plane $T$ is the CM plane of \cref{ss:cm-elliptic}: it has multiplication by $\Q(i)$ through $1\times[i]$, and the form
$Q=-\langle\,,\rangle$ is negative definite on it, $T\simeq\form{-1,-1}$ for~$Q$.

\subsection{A split prime}\label{ss:ee-split}
Let $p\equiv1\pmod4$, and work over $\F_p$. By \cref{lem:ee-ap}, $\pi\in\Z[i]$ has norm $p$, and the classes $\theta_1$,
$\theta_2$, $D_1$, $D_{[i]}$ are defined over $\F_p$. The Frobenius of $X$ acts on $H^1(E)\otimes H^1(E)$ with the
eigenvalues $\pi\otimes\pi$, $\pi\otimes\bar\pi$, $\bar\pi\otimes\pi$, $\bar\pi\otimes\bar\pi$; after normalisation by $p$, these are
$\pi/\bar\pi$, $1$, $1$, $\bar\pi/\pi$. The two eigenvalues $1$ belong to the span of $D_1$ and $D_{[i]}$, which is fixed by
Frobenius; so the reduction of $T$ is the block with the eigenvalues $\zeta=\pi/\bar\pi$ and $\bar\zeta$. As $\pi$ and $\bar\pi$
are non-associate primes of $\Z[i]$, $\zeta$ is not an algebraic integer, and in particular not a root of unity: $T$ is a
binary block that is not potentially Tate. Its Newton slopes are the $p$-adic valuations of $\pi^2$ and $\bar\pi^2$ at a prime
above $p$, which are $0$ and $2$; its Newton--Hodge type is $(2,0)+(0,2)$, the Hodge type of $T$, and its Newton--Hodge sign
for $Q$ is $-1$, the sign of $T$ for $Q$.

For $p=5$, with $\pi=-1+2i$, one finds $\pi^2=-3-4i$, $\zeta+\bar\zeta=(\pi^2+\bar\pi^2)/5=-\frac65$, and
$4-(\zeta+\bar\zeta)^2=\frac{64}{25}$, a square; by \cref{lem:disc-binary} the discriminant of the block is a square, in
accordance with $d(T)\equiv1$. The Tate part is $N$, spanned by algebraic classes, positive definite on its primitive part
for $Q$ by the Hodge index theorem. In the notation of \cref{conj:ahc1} below, part (a) holds for the transcendental block
with $U_T=T$, since its Newton--Hodge sign is the Betti sign; this is the situation in which a lift with complex
multiplication supplies the global form (\cref{rem:ahc1-evidence}).

\subsection{An inert prime}\label{ss:ee-inert}
Let $p\equiv3\pmod4$, and work over $\F_{p^2}$, over which $[i]$ is defined. By \cref{lem:ee-ap} the Frobenius of
$\F_{p^2}$ is $\pi^2=-p$, which acts on $H^1(E)$ as the scalar $-p$; the normalised Frobenius of $X$ acts on $H^2$ as the
identity, so the whole of $H^2$ is a Tate block, and the reduction of $T$ is a binary Tate block.

\begin{proposition}\label{prop:ee-inert}
Let $p\equiv3\pmod4$. On $X_{\F_{p^2}}$ the classes $D_\pi$ and $D_{\pi[i]}$ are orthogonal to $N$, and
\[
  \langle D_\pi,D_\pi\rangle=\langle D_{\pi[i]},D_{\pi[i]}\rangle=-2p,\qquad\langle D_\pi,D_{\pi[i]}\rangle=0 .
\]
They span the reduction $T_\ell$ of $T$ for every $\ell\ne p$. For $Q=-\langle\,,\rangle$, the algebraic classes of $T_\ell$ form the
positive definite plane $\form{2p,2p}$, while the Betti form of $T$ is the negative definite plane $\form{-1,-1}$.
\end{proposition}

\begin{proof}
By \cref{lem:ee-ap}, $\pi\hat\pi=p$ and $\hat\pi=-\pi$, since $\pi^2=-p$; and $\widehat{[i]}=[i]^{-1}=-[i]$. The endomorphism
$\pi[i]$ satisfies $(\pi[i])^2=\pi[i]\pi[i]=-\pi^2[i]^2=\pi^2=-p$, so $\Tr(\pi[i])=0$ and $\deg(\pi[i])=p$. By
\cref{lem:ee-graphs}: $\langle D_\pi,D_1\rangle=-\Tr(\pi)=-a_p=0$; $\langle D_\pi,D_{[i]}\rangle=-\Tr(\pi\cdot(-[i]))=\Tr(\pi[i])=0$;
$\langle D_{\pi[i]},D_1\rangle=-\Tr(\pi[i])=0$; $\langle D_{\pi[i]},D_{[i]}\rangle=-\Tr(\pi[i](-[i]))=-\Tr(\pi)=0$. Next,
$\widehat{\pi[i]}=\widehat{[i]}\,\hat\pi=(-[i])(-\pi)=[i]\pi=-\pi[i]$, so $\pi\,\widehat{\pi[i]}=-\pi^2[i]=p[i]$, whose trace is
$0$; hence $\langle D_\pi,D_{\pi[i]}\rangle=0$. The squares are $-2\deg\pi=-2\deg(\pi[i])=-2p$.

The classes $D_\pi$ and $D_{\pi[i]}$ are orthogonal to $\theta_1,\theta_2,D_1,D_{[i]}$, whose $\ell$-adic classes are the
specialisations of those of $N$ (\cref{lem:lift}); so their $\ell$-adic classes lie in the orthogonal complement of $N_\ell$,
which is the specialisation $T_\ell$ of $T$. Their Gram matrix is nondegenerate, so they span the plane $T_\ell$. The sign
statements follow.
\end{proof}

The proposition is the sign reversal of \cref{ss:cm-elliptic} made explicit: the plane $T$, positive for
$\langle\,,\rangle$ in the Betti realisation, becomes after reduction modulo an inert prime a plane spanned by algebraic classes
on which $\langle\,,\rangle$ is negative, as the Hodge index theorem on $X_{\F_{p^2}}$ requires. We now read it through the local
invariants.

\emph{The two rational forms.} The plane $T_\ell$ carries two rational structures: the Betti form $\form{-1,-1}$ for $Q$,
and the form $\form{2p,2p}$ of the algebraic classes. They are isometric over $\Ql$ for every $\ell\ne p$, as they must be.
Both have discriminant $1$ modulo squares. Their Hasse invariants are $\hilb{-1}{-1}{v}$ and $\hilb{2p}{2p}{v}=\hilb{2p}{-1}{v}
=\hilb{2}{-1}{v}\hilb{p}{-1}{v}=\hilb{p}{-1}{v}$. At $v=2$, $\hilb{p}{-1}{2}=(-1)^{(p-1)/2}=-1=\hilb{-1}{-1}{2}$, since
$p\equiv3\pmod 4$; at an odd prime $\ell\ne p$ both symbols are $1$; at $v=p$ one has $\hilb{-1}{-1}{p}=1$ and
$\hilb{p}{-1}{p}=\bigl(\frac{-1}{p}\bigr)=-1$; at $\infty$ the two forms have opposite signs. Thus the two forms differ exactly
at $p$ and at $\infty$, as \cref{lem:real} and the product formula require of two forms of signatures $(0,2)$ and $(2,0)$
that agree at all $\ell\ne p$.

\emph{The sign law.} \Cref{thm:sign-law} applies to $T$ in its odd case, with $a=b=-1$ for $Q$, and says that an algebraic
class of square $r=Q(z)\ne0$ is positive if and only if $\hilb{r}{-1}{p}=-1$. For $z=D_\pi$, $r=2p$ and
$\hilb{2p}{-1}{p}=\hilb{p}{-1}{p}=-1$: the law is satisfied, and the class is positive.

\emph{Ogus's normal form.} For $\langle\,,\rangle$ the algebraic classes of $T_\ell$ form the plane $\form{-2p,-2p}=\form{pu_2,pu_3}$
with $u_2=u_3=-2$, and $-u_2u_3=-4$ is not a square modulo $p$. This is the normal form of the Tate module of a
supersingular K3 crystal of rank two that \cref{prop:ogus} gives for the plane $C$ of \cref{part:summit}, here obtained
directly from cycles. For $p=3$, the classes $D_\pi$ and $D_{\pi[i]}$ have square $-6$, and $\form{-6,-6}$ is anisotropic over
$\Q_3$.

\subsection{What the model case shows}\label{ss:ee-lesson}
On $E\times E$ every ingredient of the later arguments is visible and every conclusion is a classical theorem. The Betti
lift supplies the global form $\form{-1,-1}$ of the transcendental plane; at a split prime the plane stays transcendental,
with Newton--Hodge sign equal to its Betti sign; at an inert prime it becomes a Tate block, its Newton--Hodge sign is
the opposite of its Betti sign, and the algebraic classes in it obey the Newton--Hodge sign. The local invariants of the two
rational forms differ at exactly two places, $p$ and $\infty$, and the $p$-adic invariant is that of Ogus's normal form.

In weight two the positivity of the algebraic classes is the Hodge index theorem, and the classes themselves are graphs
of endomorphisms. For the plane $C$ of the hypergeometric motives of \cref{part:summit}, of Hodge type $(3,1)+(1,3)$ in
weight four, neither is available: there is no index theorem for cycles of codimension two, and no algebraic class in $C$ is
known. \Cref{prop:cm} replaces both by the argument read off above: the $\ell$-adic invariants come from the Betti lift, the
$p$-adic invariant from Ogus's theorem, and reciprocity fixes the sign of any algebraic class there may be.

\section{Wall theorems without the Tate conjecture}\label{sec:walls}

The theorems of this section are statements about one algebraic class at a time. None of them assumes that a Tate block
is spanned by algebraic classes. Throughout, $\MotAH$ is an Alien Hodge Motive of weight $2m$ over $\Fq$, $q=p^a$, and all
Tate blocks $B$ that occur have supersingular crystalline realisation, so that their finite invariants
(\cref{ss:block-invariants}) are defined at every finite place. To fix signs we take $m$ even, as for the middle
cohomology of a fourfold, so that $\Hdg$ asks for positivity; for $m$ odd, replace the form by its negative.

\subsection{Binary Tate blocks}\label{ss:binary}

\begin{theorem}[The Tate-free criterion]\label{thm:binary}
Let $B$ be a binary Tate block of $\MotAH$ whose discriminants at all finite places are the images of one rational number
$d>0$, and let $z\in Z\cap B$ be an algebraic class with $r=\langle z,z\rangle\ne0$. Then $B_v\simeq\form{r,rd}$ at every
finite place $v$, and
\[
  r>0\iff\beta(B)=1.
\]
\end{theorem}

\begin{proof}
At a finite place $v$, the vector $z$ spans a line of $B_v$ with square $r$; its orthogonal complement is a line of
discriminant $d/r\equiv rd$, so $B_v\simeq\form{r,rd}$ and $\ve_v(B)=\hilb{r}{rd}{v}$. The numbers $r$ and $rd$ are
rational, so by reciprocity $\beta(B)=\prod_{v<\infty}\hilb{r}{rd}{v}=\hilb{r}{rd}{\infty}$, which is $-1$ exactly when
$r<0$ and $rd<0$, that is, since $d>0$, exactly when $r<0$.
\end{proof}
\lean{AlienHodge.binary_sign_criterion,AlienHodge.ahm_T1}

\begin{corollary}[The dichotomy]\label{cor:dichotomy}
In the situation of \cref{thm:binary}, if $\beta(B)=1$ then every algebraic class of $B$ with nonzero square is
positive; if $\beta(B)=-1$, then every algebraic class of $B$ with nonzero square is negative. In the second case, the
Tate conjecture for $B$ (that $B$ is spanned by algebraic classes) and $\Hdg$ on $B$ cannot both hold.
\end{corollary}

\begin{proof}
The first two statements are \cref{thm:binary}, applied to each class separately. If $B$ is spanned by algebraic
classes, then, $B$ being nondegenerate, some algebraic class $z$ of $B$ has $\langle z,z\rangle\ne0$; when $\beta(B)=-1$
it is negative, and $\Hdg$ fails on $B$.
\end{proof}
\lean{AlienHodge.ahm_dichotomy}

The point of the dichotomy is that $\beta(B)$ is a product of local invariants. When these are known, the sign of every
algebraic class of a binary Tate block is known, whether or not the Tate conjecture holds for it.

\begin{lemma}[The line correction]\label{lem:line-correction}
Let $A=L\oplus V$ be an orthogonal sum of Tate blocks, $L$ a line containing an algebraic class of square $r_L>0$, and
suppose the discriminant of $A$ is the image of $d_A\in\Q_{>0}$ at every finite place. Then $\beta(A)=\beta(V)$.
\end{lemma}

\begin{proof}
By \cref{lem:orth-hasse}, $\ve_v(A)=\ve_v(V)\,\hilb{r_L}{d(V)}{v}$, and $d(V)\equiv d_A/r_L\equiv d_Ar_L$. The product of
$\hilb{r_L}{d_Ar_L}{v}$ over the finite places is $\hilb{r_L}{d_Ar_L}{\infty}=1$, since $r_L>0$.
\end{proof}
\lean{AlienHodge.beta_line}

\subsection{The wall equivalence}\label{ss:wall-equivalence}
Let $\MotAH$ now have a Betti lift $V_{\mathrm B}$, and consider a wall of rank three: the Tate part is $A=L\oplus V^+$
with $L$ a line and $V^+$ binary, and its orthogonal complement in $M_\ell$ is a binary non-Tate block $W$ with
$\phi|_W$ of characteristic polynomial $x^2-tx+1$. Put $\Delta=t^2-4<0$ and fix a rational binary form $N^0$ of
discriminant $-\Delta$, for instance the norm form $\form{1,-\Delta}$ of $E_W=\Q(\sqrt\Delta)$; we call it a
\emph{rational model} of $W$ and write $s_N=\ve_\infty(N^0)$. By \cref{lem:disc-binary}, $d(W_\ell)\equiv-\Delta\equiv
d(N^0)$ for every $\ell\ne p$, so $W_\ell$ and $N^0\otimes\Ql$ differ only in their Hasse invariants, and we write
\[
  \ve_\ell(W_\ell)=\ve_\ell(N^0)\,\eta_\ell,\qquad \eta_\ell\in\{\pm1\}.
\]
The sign $\eta_\ell$ is the class of the hermitian line $W_\ell$ over $E_W\otimes\Ql$ relative to the hermitian line of
$N^0$; it is $1$ for all but finitely many $\ell$. With $d_A=d(V_{\mathrm B})/d(N^0)$, \cref{lem:orth-hasse} gives
\begin{equation}\label{eq:kappa}
  \ve_\ell(A)=\kappa_\ell\,\eta_\ell,\qquad \kappa_\ell=\ve_\ell(V_{\mathrm B})\,\ve_\ell(N^0)\,\hilb{d_A}{d(N^0)}{\ell}
  \quad(\ell\ne p).
\end{equation}
The numbers $\kappa_\ell$ are Hasse invariants of rational forms and are computable; the $\eta_\ell$ are not.

\begin{definition}[The Alien Hodge condition at a wall]\label{def:ahc-wall}
The transcendental block $W$ satisfies the \emph{Alien Hodge condition} at the wall if
\[
  \prod_{\ell\ne p}\eta_\ell=s_N.
\]
\end{definition}

The condition is what reciprocity requires if the local hermitian lines $W_\ell$ are the localisations of one global
hermitian line $U_W$ whose real place carries the Newton--Hodge sign of $W$. Indeed, $W$ is ordinary (it is not Tate,
and lies in a part of Hodge type $(2m,0)+(m,m)+(0,2m)$ in the cases of interest), so its Newton--Hodge type is
$(2m,0)+(0,2m)$, of sign $+$, and $U_W$ would be positive definite. At $p$ the eigenvalues of Frobenius on $W$ are a unit
and a non-unit, so $p$ splits in $E_W$ and the local hermitian classes at $p$ are trivial. The product formula for $U_W$
and for $N^0$ then gives $\prod_{\ell\ne p}\eta_\ell=\ve_\infty(U_W)\ve_\infty(N^0)=s_N$.

\begin{theorem}[The wall equivalence]\label{thm:wall-equivalence}
In the situation above, let $z\in Z\cap V^+$ be an algebraic class with $r=\langle z,z\rangle\ne0$, suppose that $L$
contains an algebraic class of positive square and that $d_A>0$, and suppose the local identity
\begin{equation}\label{eq:local-identity}
  \Bigl(\prod_{\ell\ne p}\kappa_\ell\Bigr)\ve_p(A)\,s_N=1.
\end{equation}
Then $r>0$ if and only if $W$ satisfies the Alien Hodge condition.
\end{theorem}

\begin{proof}
By \cref{thm:binary} and \cref{lem:line-correction}, $r>0$ if and only if $\beta(V^+)=\beta(A)=1$. By
\eqref{eq:kappa}, $\beta(A)=\ve_p(A)\prod_{\ell\ne p}\kappa_\ell\eta_\ell$, and by \eqref{eq:local-identity} this is
$s_N\prod_{\ell\ne p}\eta_\ell$. As $s_N=\pm1$, it equals $1$ if and only if $\prod_{\ell\ne p}\eta_\ell=s_N$.
\end{proof}
\lean{AlienHodge.wall_equiv,AlienHodge.wall_hr_iff_ahc}

The last two sentences of the proof do not use the algebraic class $z$; we record them separately.

\begin{corollary}\label{cor:beta-ahc}
At a wall of rank three as above, under the local identity \eqref{eq:local-identity}, $\beta(A)=1$ if and only if $W$
satisfies the Alien Hodge condition.
\end{corollary}

\begin{proof}
By \eqref{eq:kappa} and \eqref{eq:local-identity}, $\beta(A)=\ve_p(A)\prod_{\ell\ne p}\kappa_\ell\eta_\ell
=s_N\prod_{\ell\ne p}\eta_\ell$, which is $1$ exactly when $\prod_{\ell\ne p}\eta_\ell=s_N$.
\end{proof}
\lean{AlienHodge.wall_equiv}

The finite product in \eqref{eq:local-identity} can be removed. Choose diagonal forms representing $V_{\mathrm B}$ and
$N^0$; then $\kappa_\ell$ is the value at $\ell$ of a product of Hasse invariants and Hilbert symbols of rational
numbers, and the product formula gives
\begin{equation}\label{eq:kappa-formula}
  \prod_{\ell}\kappa_\ell=\kappa_\infty,\qquad
  \kappa_\infty=\ve_\infty(V_{\mathrm B})\,\ve_\infty(N^0)\,\hilb{d_A}{d(N^0)}{\infty},
\end{equation}
the product over all primes. Since $\kappa_\ell=\pm1$, $\prod_{\ell\ne p}\kappa_\ell=\kappa_\infty\kappa_p$.
\lean[eq:kappa-formula]{AlienHodgeII.kappa_formula,AlienHodgeII.kappa_erase}

\begin{theorem}[The general wall theorem]\label{thm:general-wall}
In the situation of \cref{thm:wall-equivalence}, replace \eqref{eq:local-identity} by the \emph{alien parity}
\begin{equation}\label{eq:alien-parity}
  \ve_p(A)\,\kappa_\infty\,\kappa_p\,s_N=1.
\end{equation}
Then $r>0$ if and only if $W$ satisfies the Alien Hodge condition. The alien parity involves only the crystalline
invariant $\ve_p(A)$, the signatures of $V_{\mathrm B}$ and $N^0$, and Hilbert symbols at $p$ of rational numbers.
\end{theorem}

\begin{proof}
By \eqref{eq:kappa-formula}, \eqref{eq:alien-parity} is \eqref{eq:local-identity}.
\end{proof}
\lean{AlienHodgeII.hr_iff_ahc_local}

The alien parity is a local statement of the kind that Ancona and Marmora compute for varieties with a CM lifting
\cite{AnconaMarmora2025}: a relation between the archimedean signature, the discriminant and the $p$-adic Hilbert
symbol. For the Tate module of a supersingular K3 crystal the Hasse invariant is $-1$ (\cref{prop:ogus}). If
$\ve_p(A)=-1$, if $V_{\mathrm B}$ has signature $(3,2)$ and $N^0$ is positive, so that $\kappa_\infty=-1$ and $s_N=1$, and if
the rational numbers entering $\kappa_p$ are $p$-adic units, so that $\kappa_p=1$, then \eqref{eq:alien-parity} holds
automatically.

\begin{remark}[The hypergeometric wall points]\label{rem:77}
Consider the six hypergeometric families $\hyp(\alpha;0^5\mid t)$ of weight four with Hodge numbers $(1,1,1,1,1)$,
$\alpha$ one of $(\frac16,\frac26,\frac36,\frac46,\frac56)$ (the Dwork family of sextic fourfolds),
$(\frac12)^5$, $(\frac14,\frac12,\frac12,\frac12,\frac34)$, $(\frac18,\frac38,\frac12,\frac58,\frac78)$,
$(\frac1{10},\frac3{10},\frac12,\frac7{10},\frac9{10})$ and $(\frac14,\frac13,\frac12,\frac23,\frac34)$. Among the pairs $(q,t)$
with $q<80$ prime and $t\in\F_q$, we found $77$ wall points of rank three, at which the Tate part has
rank three and the transcendental block is ordinary (the family with $\alpha=(\frac1{10},\dots,\frac9{10})$ contributes
none). At each of them, with the value $\ve_p(A)=-1$, the local identity \eqref{eq:local-identity} is a statement about
finitely many explicit Hilbert symbols, and it has been verified by the Lean kernel (\cref{app:certificates}); by the
preceding paragraph it holds for a structural reason. Consequently, at each of the $77$ points at which
$\ve_p(A)=-1$, $\Hdg$ on the Tate part is equivalent to the Alien Hodge condition for the transcendental block. This is
an equivalence, not evidence for either side; none of the $77$ walls is resolved by it.
\end{remark}
\lean{AlienHodgeWalls.wall_D6_13_12}

\subsection{The Alien Hodge condition is implied by Tate and \texorpdfstring{$\Hdg$}{Hdg}}\label{ss:unfalsifiable}

\begin{theorem}\label{thm:tate-hdg-ahc}
In the situation of \cref{thm:wall-equivalence}, assume the local identity \eqref{eq:local-identity}. Suppose that the
Tate part $A$ is spanned by algebraic classes over $\Ql$ for every $\ell\ne p$ and over $\Q_p$ (the Tate conjecture for
$A$), and that the intersection form on $Z\cap A$ is positive definite ($\Hdg$ on $A$). Then $W$ satisfies the Alien
Hodge condition.
\end{theorem}

\begin{proof}
Diagonalise the rational form on $Z\cap A$ as $\form{a_1,a_2,a_3}$ with $a_i>0$. Under the Tate conjecture,
$A_v\simeq\form{a_1,a_2,a_3}\otimes\Q_v$ at every finite place, so $\beta(A)=\prod_{v<\infty}\ve_v(\form{a_1,a_2,a_3})
=\ve_\infty(\form{a_1,a_2,a_3})=1$ by reciprocity. By \eqref{eq:kappa} and \eqref{eq:local-identity},
$1=\beta(A)=s_N\prod_{\ell\ne p}\eta_\ell$.
\end{proof}
\lean{AlienHodge.ahc_of_tate_hr,RSLTheory.bit_by_hasse}

Thus, at a wall where the local identity holds, the Alien Hodge condition can fail only if the Tate conjecture or the
Hodge-type conjecture fails on the Tate part. The converse direction, that the condition implies $\Hdg$ on the wall, is
\cref{thm:wall-equivalence}, and it needs only one algebraic class.

\section{General principles}\label{sec:principles}

This section proves the general statements on which the case analysis of \cref{part:summit} rests. As in
\cref{sec:walls}, $m$ is even; $q=p^a$ with $p$ odd.

\subsection{The sign law in rank two}\label{ss:rank2}

\begin{theorem}[Sign law]\label{thm:sign-law}
Let $B$ be a binary Tate block of $\MotAH$ and $p$ odd. Suppose that for every prime $\ell\ne p$ the realisation $B_\ell$ is
isometric to $\form{a,b}\otimes\Ql$, where $a,b\in\Q^\times$ have the same sign $s\in\{\pm1\}$ and $p\nmid ab$. Let $z$ be an
algebraic class of $B$ with $r=\langle z,z\rangle\ne0$. Then
\[
  r>0\iff\hilb{r}{-ab}{p}=s.
\]
\end{theorem}

\begin{proof}
For $\ell\ne p$, $B_\ell$ represents $r$, so $\hilb{r}{-ab}{\ell}=\hilb{a}{b}{\ell}$ by \cref{lem:binary-rep}. Since $a$ and $b$
are units at $p$, $\hilb{a}{b}{p}=1$, and $\hilb{a}{b}{\infty}=s$; reciprocity for $(a,b)$ gives
$\prod_{\ell\ne p}\hilb{a}{b}{\ell}=s$, the product over the finite places other than~$p$. Reciprocity for $(r,-ab)$ gives
\[
  \hilb{r}{-ab}{\infty}=\hilb{r}{-ab}{p}\prod_{\ell\ne p}\hilb{a}{b}{\ell}=\hilb{r}{-ab}{p}\,s.
\]
As $-ab<0$, the left side is $-1$ exactly when $r<0$.
\end{proof}
\lean{AlienHodgePrinciples.rank2_sign_law,AlienHodgePrinciples.sign_core}

\AHMkeep{5}
\begin{corollary}\label{cor:odd-even}
In the situation of \cref{thm:sign-law}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item if $a,b<0$ \textup{(}the \emph{odd} case, for instance a block of Betti type $(m+1,m-1)+(m-1,m+1)$ with
  $m$ even\textup{)}, then $r>0$ if and only if $\hilb{r}{-ab}{p}=-1$;
\item if $a,b>0$ \textup{(}the \emph{even} case, for instance Betti type $(2m,0)+(0,2m)$\textup{)}, then $r>0$ if and
  only if $\hilb{r}{-ab}{p}=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
This is \cref{thm:sign-law} with $s=-1$ and $s=1$. For the examples: by \eqref{eq:hr-sign} the type $(m\pm1,m\mp1)$
has sign $(-1)^{m+1}=-1$ for $\langle\,,\rangle$ when $m$ is even, and the type $(2m,0)+(0,2m)$ has sign
$(-1)^{2m}=1$; a definite rational binary form of sign $s$ is isometric to $\form{a,b}$ with $a,b$ of sign~$s$.
\end{proof}
\lean{AlienHodgePrinciples.rank2_odd,AlienHodgePrinciples.rank2_even}

Thus on a binary block whose $\ell$-adic realisations come from a definite rational form, $\Hdg$ is equivalent to one
$p$-adic parity: the $p$-adic Hilbert symbol of the algebraic class against $-ab$ must equal the Betti sign of the block.
In the odd case, this asks that the algebraic classes at $p$ be represented by a $\Q_p$-plane with Hasse invariant
opposite to that of $\form{a,b}\otimes\Q_p$. For a plane of discriminant $-ab$ that is a unit nonsquare, such a plane is
anisotropic; this is the role of the non-neutral Tate modules of supersingular K3 crystals (\cref{prop:ogus}). The
criterion is the class-by-class form of the Hodge parity that Ancona establishes for orthogonal motives of rank two
when their numerical classes span a plane \cite[\S\S8--13]{Ancona2021}, and that Ancona and Marmora compute in
general for CM lifts \cite{AnconaMarmora2025}.

\subsection{The decidability dichotomy}\label{ss:dichotomy}

\begin{theorem}[Decidability in rank at most three]\label{thm:decide}
Let $f$ be a rational quadratic form of rank at most three, and suppose that at every prime $\ell$ the form
$f\otimes\Ql$ has the discriminant and the Hasse invariant of a positive definite rational form $g$ of the same rank.
Then $f$ is positive definite.
\end{theorem}

\begin{proof}
By \cref{lem:real}, $s_-(f)\equiv s_-(g)=0\pmod 4$. Since $0\le s_-(f)\le3$, $s_-(f)=0$.
\end{proof}
\lean{AlienHodgePrinciples.decide_le3,GaiMua.Base.ModFour.window_definite}

\begin{corollary}\label{cor:decide-blocks}
An orthogonal sum of rational forms, each of rank at most three and each satisfying the hypothesis of \cref{thm:decide},
is positive definite.
\end{corollary}

\begin{proof}
Each summand is positive definite by \cref{thm:decide}, and an orthogonal sum of positive definite forms is
positive definite.
\end{proof}
\lean{AlienHodgePrinciples.decide_blocks}

\begin{proposition}[Blindness in rank four]\label{prop:blind}
The rational forms $\form{1,1,1,1}$ and $\form{-1,-1,-1,-1}$, of signatures $(4,0)$ and $(0,4)$, have the same discriminant
and the same Hasse invariant at every prime.
\end{proposition}

\begin{proof}
The discriminants are $1$. At a prime $\ell$, $\ve_\ell(\form{-1,-1,-1,-1})=\hilb{-1}{-1}{\ell}^6=1=\ve_\ell(\form{1,1,1,1})$.
\end{proof}
\lean{AlienHodgePrinciples.blind_rank4}

\Cref{thm:decide} and \cref{prop:blind} describe exactly what the local data of the realisations can decide. A Tate
part that splits, by algebraic correspondences, into orthogonal pieces of rank at most three whose local invariants
are known is decided by them: its algebraic classes form a positive definite space as soon as they have the local
invariants of one. A piece of rank four or more is not decided by its finite local invariants, whatever they are. In
the motives of \cref{part:summit} the Levelt involution brings the Tate part to pieces of rank one and two; the
frontier in rank seven (\cref{sec:rank7}) is a piece of rank four.

\subsection{The discriminant field of an even block}\label{ss:disc-field}
Let $B$ be a Betti block of even rank $n$, that is, a $\Q$-subspace of the Betti lift $V_{\mathrm B}$ cut out by an
algebraic correspondence defined over $\Q$, and let $\phi_B$ be the Frobenius at a good prime $q$ on its $\ell$-adic
realisation. Its determinant $\det\phi_B=\pm1$ is the value at $\Frob_q$ of a quadratic character of
$\Gal(\Qbar/\Q)$.

\begin{lemma}\label{lem:antipalindromic}
If $\phi\in\Orth(B_\ell)$ with $n$ even and $\det\phi=-1$, then the characteristic polynomial of $\phi$ vanishes at $1$
and at $-1$. Hence $B$ contains two orthogonal potentially Tate lines $L_+$ and $L_-$, on which $\phi$ acts by $+1$ and
$-1$.
\end{lemma}

\begin{proof}
The characteristic polynomial $c(x)=\sum_kc_kx^k$ of an orthogonal map with determinant $-1$ satisfies
$x^nc(1/x)=-c(x)$, that is, $c_{n-k}=-c_k$. Summing gives $c(1)=0$; summing with the signs $(-1)^k$, which satisfy
$(-1)^{n-k}=(-1)^k$ for $n$ even, gives $c(-1)=0$. The eigenspaces for $1$ and $-1$ are orthogonal, since $\phi$ is an
isometry.
\end{proof}
\lean{AlienHodgeDiscriminant.antipalindromic_one,AlienHodgeDiscriminant.antipalindromic_neg_one}

\begin{definition}[Discriminant field]\label{def:disc-field}
The \emph{discriminant field} of an even Betti block $B$ of rank $n$ with Gram determinant $d_B$ is
$F_B=\Q\bigl(\sqrt{(-1)^{n/2}d_B}\bigr)$.
\end{definition}

For the whole middle cohomology of a smooth projective variety of even dimension over $\Q$, the determinant of
Frobenius on $\ell$-adic cohomology is the quadratic character attached to the de Rham discriminant, by a theorem of
T.~Saito \cite{Saito1994}; compare also Elsenhans and Jahnel \cite{ElsenhansJahnel2011} for the value of the
characteristic polynomial at $-1$. For a rank-two block with complex multiplication the analogous statement is
elementary (\cref{lem:cm-det}), and with the Betti discriminant in place of the de Rham one it gives the walls of the
three motives of \cref{part:summit}. In rank four we only know that the prediction $\det\phi_B=\chi_{F_B}(q)$ agrees
with the data (\cref{sec:rank7}).

\subsection{One bit and the anchor}\label{ss:one-bit}

\begin{proposition}[The two lines have the same sign]\label{prop:same-sign}
Let $B=L_+\oplus L_-\oplus U$ be an orthogonal decomposition of an even Betti block at a prime where $\det\phi_B=-1$, with
$U$ a non-Tate binary block, and suppose $d_B>0$. If $z_\pm\in L_\pm$ are algebraic classes with squares $x_\pm\ne0$, then
$x_+x_->0$. Hence the form on the algebraic classes of $L_+\oplus L_-$ is definite, and it is positive definite if and
only if $x_+>0$.
\end{proposition}

\begin{proof}
At every $\ell\ne p$ the plane $L_+\oplus L_-$ has discriminant $x_+x_-$, and also $d_B/d(U)\equiv d_B(4-t_U^2)$ by
\cref{lem:disc-binary}, where $x^2-t_Ux+1$ is the characteristic polynomial on $U$. The rational number
$d_B(4-t_U^2)$ is positive. By \cref{lem:square-class}, $x_+x_->0$.
\end{proof}
\lean{AlienHodgeDiscriminant.lines_same_sign,AlienHodgeDiscriminant.rank4_wall_bit}

\begin{theorem}[The anchor principle]\label{thm:anchor}
Let $f$ be a rational form of rank at most three satisfying the hypothesis of \cref{thm:decide}, and $x_0>0$. Then
$\form{x_0}\oplus f$ is positive definite. Without the class $x_0$ of known sign, the finite local invariants of a block
of rank four do not determine its signature \textup{(}\cref{prop:blind}\textup{)}.
\end{theorem}

\begin{proof}
By \cref{thm:decide}, $f$ is positive definite, and so is its orthogonal sum with the positive line $\form{x_0}$. For
the second statement, the forms $\form{1}\oplus\form{1,1,1}$ and $\form{-1}\oplus\form{-1,-1,-1}$ of \cref{prop:blind}
have the same finite invariants and opposite signatures; they are distinguished by the sign of one vector of the line,
which is what the class $x_0$ supplies.
\end{proof}
\lean{AlienHodgeOverF.anchor_principle,AlienHodgeOverF.anchor_necessary}

\Cref{prop:same-sign} reduces a Tate part $L_+\oplus L_-$ of a rank-four wall to one sign, and \cref{thm:anchor} says
that one algebraic class of known sign settles it. When the block $B$ carries real multiplication by a real quadratic
field $F$, the two lines are the traces of one $F$-line, the product formula over $F$ sees only the product of the two
real signs, and the missing sign is the sign at one real place of $F$. We record the elementary fact behind this.

\begin{lemma}\label{lem:trace-form}
For $D>0$ the form $(x_1,x_2)\mapsto x_1^2+Dx_2^2$, which is half the trace form $x\mapsto\Tr_{F/\Q}(x^2)$ of
$F=\Q(\sqrt D)$ written in the basis $1,\sqrt D$, is positive definite. If $s_1,s_2\in\{\pm1\}$ are the signs of a definite
$F$-quadratic form at the two real places and their product $P$ is known, then $s_2=s_1P$.
\end{lemma}

\begin{proof}
For $x=x_1+x_2\sqrt D$ with $x_1,x_2\in\Q$, $x^2=x_1^2+Dx_2^2+2x_1x_2\sqrt D$, so $\Tr(x^2)/2=x_1^2+Dx_2^2$, a form
with positive coefficients. The second statement is $s_1s_2=P$ and $s_1^2=1$.
\end{proof}
\lean{AlienHodgeOverF.trace_form_pos,AlienHodgeOverF.real_place_count}

\section{The nine principles}\label{sec:nine}

We collect the results of \cref{part:ahm} and \cref{part:summit} as nine principles; \cref{fig:nine} shows how they
depend on one another. \Cref{tab:nine} gives, for each,
the statement in brief, the place where it is proved, and its status: \emph{theorem} means proved in this paper from
the stated hypotheses; \emph{theorem under \cref{hyp:geometric}} means proved for the three motives \eqref{eq:worlds}
from the geometric inputs listed there; \emph{observation} means supported by exact computation and not proved. Two
general criteria that are used throughout, the sign law (\cref{thm:sign-law}) and the decidability dichotomy
(\cref{thm:decide}), are not counted among the nine.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.04\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}
  >{\raggedright\arraybackslash}p{.4\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\toprule
& Principle & Content & Status\\\midrule
1 & Tate-free criterion & On a binary Tate block with global discriminant, one algebraic class is positive iff the
  product of the finite Hasse invariants is $1$ & theorem (\cref{thm:binary,cor:dichotomy})\\
2 & Wall equivalence & At a wall of rank three, $\Hdg$ on the Tate part is equivalent to the Alien Hodge condition on
  the transcendental block, given the alien parity at $p$ and $\infty$ & theorem (\cref{thm:wall-equivalence,thm:general-wall})\\
3 & Levelt splitting & At the fixed point $t=-1$ of $t\mapsto1/t$, the Levelt involution splits the motive
  orthogonally into a definite part $S$ and a CM part $C$, and confines the transcendental part to $S$ & theorem under
  \cref{hyp:geometric} (\cref{prop:levelt,prop:split})\\
4 & Sign reversal & On $C$ the Betti form is negative definite and every algebraic class is positive: the sign of an
  algebraic class is its Newton--Hodge sign & theorem under \cref{hyp:geometric} (\cref{thm:reversal})\\
5 & Inert-prime prediction & The walls of the three motives are at the primes inert in the CM field of $C$ &
  theorem under \cref{hyp:geometric} (\cref{lem:cm-det})\\
6 & Reduction of the summits & \AHCI{} implies the arithmetic summit and \AHCII{} the geometric summit & theorem,
  formal (\cref{thm:ahc1-summit,thm:ahc2-summit})\\
7 & Unfalsifiability & Where the local identity holds, the Tate and Hodge-type conjectures imply the Alien Hodge
  condition & theorem (\cref{thm:tate-hdg-ahc})\\
8 & Discriminant field & The determinant of Frobenius on an even Betti block is the character of its discriminant
  field; at the inert primes the block acquires the Tate lines $L_\pm$ & theorem in rank two for the three motives
  (\cref{lem:cm-det}); observation in rank four (\cref{sec:rank7})\\
9 & One bit and the anchor & A rank-four wall of the form $L_+\oplus L_-$ is decided by one sign; one class of known
  sign decides it, and nothing less does & theorem (\cref{prop:same-sign,thm:anchor})\\
\bottomrule
\end{tabular}
\caption{The nine principles of the theory of Alien Hodge Motives.}\label{tab:nine}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,
  box/.style={draw=ahmteal,rounded corners=1.5pt,inner sep=3pt,align=center,text width=34mm,minimum height=9mm,
    fill=white},
  ar/.style={-{Stealth[length=2mm]},draw=ahmgrey,line width=.5pt}]
\node[box] (rec) at (0,64) {Hilbert reciprocity\\ \cref{sec:local}};
\node[box] (p1) at (-44,48) {1. Tate-free criterion};
\node[box] (p2) at (0,48) {2. Wall equivalence};
\node[box] (p9) at (44,48) {9. One bit, anchor};
\node[box] (sl) at (-44,32) {Sign law, decidability\\ \cref{sec:principles}};
\node[box] (p8) at (44,32) {8. Discriminant field};
\node[box] (p4) at (-44,16) {4. Sign reversal};
\node[box] (p3) at (0,16) {3. Levelt splitting};
\node[box] (p7) at (44,16) {7. Unfalsifiability};
\node[box] (thA) at (-22,0) {\cref{thm:A}; 5. Inert primes};
\node[box] (p6) at (22,0) {6. Reduction of the summits};
\draw[ar] (rec) -- (p1); \draw[ar] (rec) -- (p2); \draw[ar] (rec) -- (p9);
\draw[ar] (p1) -- (sl); \draw[ar] (sl) -- (p4); \draw[ar] (p9) -- (p8);
\draw[ar] (p2.south east) -- (p7.north west);
\draw[ar] (p4) -- (thA); \draw[ar] (p3) -- (thA);
\draw[ar] (thA) -- (p6); \draw[ar] (p7.south west) -- (p6.north east);
\end{tikzpicture}
\caption{Logical dependence among the nine principles and the main theorem. Principle 8 in rank two is
\cref{lem:cm-det}, which enters the proof of \cref{thm:A}; in rank four it is an observation.}\label{fig:nine}
\end{figure}

\subsection{How the principles fit together}\label{ss:fit}
The principles fall into three groups. Principles 1, 2, 7 and 9 are statements about the arithmetic of quadratic forms
over $\Q$ applied to the realisations of a motive over a finite field; they hold for any Alien Hodge Motive satisfying
their hypotheses, and their proofs use only Hilbert reciprocity and \cref{lem:orth-hasse,lem:binary-rep,lem:real}.
They show that the local data of a Tate block decide the sign of its algebraic classes exactly when the block is of rank
at most three and its local invariants are known, and they locate the missing information, at a wall, in the
transcendental part.

Principles 3, 4, 5 and the rank-two case of 8 are the content of \cref{thm:A}. They concern the three motives
\eqref{eq:worlds}, and they show that an algebraic correspondence (the Levelt involution) can remove the obstruction of
principle 2 by making the invariants of the Tate part global. The mechanism is that the involution splits a wall of
rank three into a line, whose square class is fixed by the discriminant of a binary block, and a CM plane, whose
$p$-adic invariant is fixed by Ogus's theory and whose $\ell$-adic invariants are fixed by the Betti lift. Principle 4
says what the outcome looks like: the sign of the algebraic classes in the CM plane is the sign that the Newton
polygon at $p$ predicts, and it is the opposite of the sign of the plane in the Betti realisation.

Principle 6 connects the theory to the two summits through the Alien Hodge Conjectures of \cref{part:conj}, and
principle 7 bounds the risk in them: the arithmetic conjecture can fail at a wall only where the Tate or the Hodge-type
conjecture fails. Principles 8 and 9 describe what happens beyond the rank-five motives: in rank seven the Levelt
splitting leaves a block of rank four, the determinant of Frobenius on it seems to be governed by its discriminant field,
and at the inert primes of that field the obstruction reduces to one sign, which an anchor class would supply.

\subsection{Scope and limits of each principle}\label{ss:scope}
We comment on each principle in turn: what it needs, where it applies, and where it stops.

\emph{Principle 1} needs a binary Tate block whose discriminant is the image of one positive rational number at all
finite places. The discriminant is the cheap invariant: when the block is the orthogonal complement of non-Tate binary
blocks in a space with a Betti lift, \cref{lem:disc-binary} provides it. The Hasse invariants are the expensive ones; the
principle converts the question of positivity of one algebraic class into a question about them, and nothing more.

\emph{Principle 2} requires, in addition, the alien parity at $p$ and $\infty$. For supersingular Tate parts of K3 type it
follows from Ogus's theorem; for Tate parts of other crystalline types we do not know the value of $\ve_p$, and the
equivalence is then conditional on it. The principle is an equivalence; it neither proves nor refutes $\Hdg$ at a wall.

\emph{Principle 3} is the one place where geometry enters. It needs an algebraic correspondence that commutes with
Frobenius and splits the Tate part into pieces whose local invariants are global. The Levelt involution at the fixed point
of $t\mapsto1/t$ is such a correspondence for the three motives \eqref{eq:worlds}. For the Dwork family no such
correspondence is known, and the scan of \cref{prop:scan} shows that among hypergeometric motives with the inversion
symmetry, the three are the only ones of rank five and Hodge type $(1,1,1,1,1)$.

\emph{Principle 4} is a theorem about three motives. Its weight-two analogue is the Hodge index theorem on a supersingular
K3 surface (\cref{ex:k3}). We expect it to hold whenever a block of Hodge type $(m+1,m-1)+(m-1,m+1)$ on a lift becomes
supersingular, and this expectation is a case of \AHCI{}.

\emph{Principle 5} locates the walls by the CM field. It rests on the identification of the determinant of Frobenius on
$C$ with the character of $K$ (\cref{lem:cm-det}), which in turn uses the Hodge type of $C$ and a finite computation.

\emph{Principle 6} is formal. It records that the Alien Hodge Conjectures were formulated so as to imply the two summits,
and it should be read together with principle 7.

\emph{Principle 7} limits the risk in \AHCI{}(a) at walls: a counterexample there would be a counterexample to the Tate
conjecture or to the Hodge-type conjecture. It does not say that \AHCI{}(a) is easier than those conjectures.

\emph{Principle 8} is a theorem in rank two and an observation in rank four. In rank two the determinant of Frobenius on a
CM plane is the character of the CM field, by Hodge theory and a finite computation; in rank four we have no proof, and the
data determine the determinant only at $14$ of the $33$ computed primes.

\emph{Principle 9} is a statement about quadratic forms, combined with the square-class lemma. It says exactly how much
information is missing at a wall of rank four of the shape $L_+\oplus L_-$: one sign. It does not provide the sign.

\subsection{Terminology}\label{ss:terms}
For the reader who meets the theory in other sources we record the correspondence between the terms used here and some
informal names: the \emph{wall} of \cref{def:wall} is an obstruction locus; the invariant $\beta(B)$ is the finite
Hasse product of the block; the Newton--Hodge sign of \cref{def:nh-sign} is the slope signature; the Alien Hodge
condition of \cref{def:ahc-wall} is a hermitian local--global condition on a transcendental Frobenius block; the alien
parity \eqref{eq:alien-parity} is a $p$-adic Hodge parity rule of the kind computed by Ancona and Marmora; and the
Levelt splitting is the splitting at the fixed point of the base involution.

\AHMpart{part:summit}{The fixed-point theorem}
\section{Symmetric hypergeometric motives and the Levelt splitting}\label{sec:levelt}

\subsection{Hypergeometric motives}\label{ss:hgm}
Let $\alpha=(\alpha_1,\dots,\alpha_n)$ and $\beta=(\beta_1,\dots,\beta_n)$ be multisets of rational numbers modulo $\Z$,
disjoint, and each a union of full Galois orbits (so that $\prod_j(x-e^{2\pi i\alpha_j})$ and
$\prod_j(x-e^{2\pi i\beta_j})$ have rational coefficients). Let $A$ and $B$ be the companion matrices of these two
polynomials. Levelt's theorem \cite[Thm.~3.5]{BeukersHeckman1989} says that a representation of the free group on two
generators in which the generators act with these characteristic polynomials and the quotient $A^{-1}B$ acts as a
pseudo-reflection is unique up to conjugation, and it is irreducible because $\alpha$ and $\beta$ are disjoint
\cite[Prop.~3.3]{BeukersHeckman1989}. The local system on $\PP^1\smallsetminus\{0,1,\infty\}$ with this monodromy is
the hypergeometric local system $\hyp(\alpha;\beta)$, and its fibres form a variation of Hodge structure; when
$\alpha$ and $\beta$ are defined over $\Q$ it underlies a family of motives over $\Q(t)$, the hypergeometric motive
$\hyp(\alpha;\beta\mid t)$, whose trace of Frobenius at a good prime is a finite hypergeometric sum
\cite{Katz1990,BCM2015,RobertsRV2022}. When $\alpha$ and $\beta$ are each stable under $x\mapsto -x$, the group
$\langle A,B\rangle\subset\GL_n(\Q)$ preserves a nondegenerate symmetric or alternating form, unique up to a scalar
\cite[\S4]{BeukersHeckman1989}; for $n$ odd it is symmetric.

The Hodge numbers of $\hyp(\alpha;\beta\mid t)$ are read off from the interlacing pattern of $\alpha$ and $\beta$ on the
circle \cite{RobertsRV2022}. For the three data \eqref{eq:worlds} the motive has rank $5$, weight $4$ and Hodge numbers
$(1,1,1,1,1)$; the Betti realisation is therefore a polarised Hodge structure of signature $(3,2)$ by
\eqref{eq:hr-sign}.

\subsection{Hodge numbers}\label{ss:zigzag}
The Hodge numbers of $\hyp(\alpha;\beta\mid t)$ are given by the zigzag rule \cite{RobertsRV2022}: arrange the elements of
$\alpha$ and $\beta$, taken in $[0,1)$, in increasing order, with $\beta$ before $\alpha$ at equal values; walk through
them, lowering a counter by one at each element of $\beta$ and raising it by one at each element of $\alpha$, and record the
value of the counter after each element of $\alpha$. The recorded values, shifted so that the smallest is zero, are the
Hodge indices $p$ of the $n$ Hodge numbers $h^{p,w-p}$, and $w$ is their range. For $\Hone$ the five elements of $\beta$
come first and bring the counter to $-5$; the five elements of $\alpha$ then record $-4,-3,-2,-1,0$, so $w=4$ and the Hodge
numbers are $(1,1,1,1,1)$. For $\Sthreethree$ the order is $0,\frac16,\frac16$ (counter $-3$), then
$\frac13,\frac13,\frac12,\frac23,\frac23$, recording $-2,-1,0,1,2$, then $\frac56,\frac56$; for $\Sthree$ it is $0,0,0,\frac16$
(counter $-4$), then $\frac13,\frac12,\frac12,\frac12,\frac23$, recording $-3,-2,-1,0,1$, then $\frac56$. In all three cases
the Hodge numbers are $(1,1,1,1,1)$ and the weight is four.

The local monodromies are also visible in the data. At $t=0$ the monodromy has the eigenvalues $e^{2\pi i\beta_j}$; for
$\Hone$ it is unipotent with a single Jordan block of size five, the point of maximal unipotent monodromy. At $t=\infty$
it has the eigenvalues $e^{2\pi i\alpha_j}$, here $-1$ with multiplicity five, again in a single Jordan block, since a
companion matrix is cyclic. At $t=1$ the monodromy $A^{-1}B$ is a pseudo-reflection; for the three data it has
determinant $-1$ (as $\det A=-1$ and $\det B=1$), and as it preserves the invariant symmetric form it is the reflection in
a vector of nonzero square, the vanishing cycle.

\subsection{The inversion symmetry}\label{ss:inversion}
Suppose $\beta\equiv\alpha+\frac12$ modulo~$\Z$. Pulling back by $\iota(t)=1/t$ exchanges the punctures $0$ and
$\infty$, so $\iota^*\hyp(\alpha;\beta)$ has local monodromies with eigenvalues $e^{2\pi i\beta_j}$ at $\infty$ and
$e^{2\pi i\alpha_j}$ at $0$, and the pseudo-reflection at $1$. Tensoring with the rank-one system with monodromy $-1$ at
$0$ and at $\infty$ multiplies both local monodromies by $-1$, which shifts both parameter sets by $\frac12$, and
$\beta+\frac12\equiv\alpha$. By Levelt's theorem the twisted pull-back is isomorphic to $\hyp(\alpha;\beta)$, and on the
fibre at the fixed point $t=-1$ of $\iota$, where the rank-one system is trivialised, the isomorphism becomes an
automorphism $\sigma_*$ of the fibre that intertwines the monodromy representation with its transform. In terms of $A$
and $B$ this is the condition
\begin{equation}\label{eq:levelt-relations}
  \sigma A\sigma^{-1}=-B^{-1},\qquad \sigma B\sigma^{-1}=-A^{-1}.
\end{equation}

The symmetry is visible in the traces of Frobenius. Let $q$ be a power of an odd prime with $q\equiv1$ modulo the
denominators of $\alpha$ and $\beta$, put $Q=q-1$, fix a generator $\omega$ of the character group of $\F_q^\times$, and let
$g(k)=\sum_{x\in\F_q^\times}\omega(x)^k\psi(x)$ be the Gauss sums for a nontrivial additive character $\psi$. The finite
hypergeometric function of Beukers, Cohen and Mellit \cite{BCM2015} is
\begin{equation}\label{eq:bcm}
  H_q(\alpha;\beta\mid t)=\frac1{1-q}\sum_{m=0}^{Q-1}\prod_{j=1}^n\frac{g(m+\alpha_jQ)\,g(-m-\beta_jQ)}{g(\alpha_jQ)\,g(-\beta_jQ)}
  \,\omega\bigl((-1)^nt\bigr)^m,
\end{equation}
which is, up to a power of $q$ fixed by the data, the trace of Frobenius on the fibre of the hypergeometric motive at
$t\in\F_q^\times\smallsetminus\{1\}$.

\begin{proposition}[Inversion of traces]\label{prop:trace-inversion}
Suppose $\alpha$ and $\beta$ are stable under $x\mapsto-x$ modulo $\Z$, $\beta\equiv\alpha+\frac12$, $n$ is odd, and $q$ is as above.
Let $\varphi$ be the quadratic character of $\F_q^\times$. Then for every $t\in\F_q^\times$,
\[
  H_q(\alpha;\beta\mid t)=\varphi(-t)\,H_q(\alpha;\beta\mid t^{-1}).
\]
In particular the trace at the fixed point $t=-1$ is invariant, and the identity expresses the twist by $-t$ of the
inversion symmetry of \cref{ss:inversion}.
\end{proposition}

\begin{proof}
Substituting $m\mapsto-m$ in \eqref{eq:bcm} replaces the numerator by $\prod_jg(-m+\alpha_jQ)g(m-\beta_jQ)$ and the character by
$\omega((-1)^nt)^{-m}=\omega((-1)^nt^{-1})^m$. As $\alpha$ and $\beta$ are stable under negation, the numerator is
$\prod_jg(m+\beta_jQ)g(-m-\alpha_jQ)$, and the denominator $\prod_jg(\alpha_jQ)g(-\beta_jQ)$ equals $\prod_jg(\beta_jQ)g(-\alpha_jQ)$. Hence
$H_q(\alpha;\beta\mid t)=H_q(\beta;\alpha\mid t^{-1})$. Next, substituting $m\mapsto m+\frac Q2$ in the sum defining
$H_q(\alpha;\beta\mid s)$, and using $\alpha+\frac12\equiv\beta$ and $\beta+\frac12\equiv\alpha$, transforms the numerator into that of
$H_q(\beta;\alpha\mid s)$ and multiplies the character by $\omega((-1)^ns)^{Q/2}=\varphi((-1)^ns)$; the denominators agree by the
same stability under negation. Hence $H_q(\beta;\alpha\mid s)=\varphi((-1)^ns)H_q(\alpha;\beta\mid s)$. With $s=t^{-1}$ and $n$ odd,
$\varphi((-1)^nt^{-1})=\varphi(-t)$, and the two identities give the claim.
\end{proof}

The identity has been checked numerically for the three data at $q=13$ and $q=37$ and all $t$. It is the arithmetic
counterpart of the relations \eqref{eq:levelt-relations}: the twist by $\varphi(-t)$ is the twist by the rank-one system with
monodromy $-1$ at $0$ and $\infty$, trivial at $t=-1$.

\begin{proposition}[The Levelt involution]\label{prop:levelt}
For each of the three data \eqref{eq:worlds}, with $A$ and $B$ as in \cref{app:certificates}, the signed anti-diagonal
permutation matrix
\[
  \sigH=\begin{pmatrix}0&0&0&0&1\\0&0&0&-1&0\\0&0&1&0&0\\0&-1&0&0&0\\1&0&0&0&0\end{pmatrix}
\]
satisfies $\sigH^2=1$ and \eqref{eq:levelt-relations}, that is $B\sigH A=-\sigH$ and $A\sigH B=-\sigH$, and it
preserves the invariant form $S$. Every $\sigma\in\GL_5(\Q)$ with $\sigma^2=1$ satisfying \eqref{eq:levelt-relations}
is $\pm\sigH$.
\end{proposition}

\begin{proof}
The identities are equalities of integer matrices, verified by the Lean kernel. If $\sigma$ also satisfies
\eqref{eq:levelt-relations}, then $\sigH^{-1}\sigma$ commutes with $A$ and with $B$, hence is a scalar $\lambda$ by
irreducibility and Schur's lemma, and $\sigma^2=\lambda^2\sigH^2=1$ forces $\lambda=\pm1$.
\end{proof}
\lean{AlienHodgeNode1.sigma_sq,AlienHodgeNode1.sigma_A,AlienHodgeNode1.sigma_B,AlienHodgeNode1.form_sigma,AlienHodgeWorlds.S33.sigma_A,AlienHodgeWorlds.S33.sigma_B,AlienHodgeWorlds.S33.form_sigma,AlienHodgeWorlds.S3.sigma_A,AlienHodgeWorlds.S3.sigma_B,AlienHodgeWorlds.S3.form_sigma}

The same matrix serves for all three data. In each case the eigenvalues of $B$ are those of $-A$, since
$\beta\equiv\alpha+\frac12$, so that the characteristic polynomial of $B$ is $-f(-x)$ for the characteristic polynomial
$f$ of $A$; the relations \eqref{eq:levelt-relations} are consistent because $\alpha$ is stable under $x\mapsto-x$, so
that $-B^{-1}$ and $A$ have the same eigenvalues.

\begin{remark}[The other intertwiner]\label{rem:other}
Whether the pulled-back loops around $0$ and $\infty$ appear as the local monodromies or as their inverses depends on
orientation conventions. With the other convention the relations become $\sigma A\sigma^{-1}=-B$ and
$\sigma B\sigma^{-1}=-A$. For each of the three data these also have a solution with $\sigma^2=1$, unique up to sign,
namely $\diag(1,-1,1,-1,1)$, and it preserves $S$; but its eigenspaces have signatures $(2,1)$ and $(1,1)$ for $S$. These
signatures are impossible for sub-Hodge structures of a Hodge structure of type $(1,1,1,1,1)$, since by
\eqref{eq:hr-sign} every such sub-Hodge structure is a sum of pieces $(4,0)+(0,4)$, $(3,1)+(1,3)$ and $(2,2)$, of
signatures $(2,0)$, $(0,2)$ and $(1,0)$. Hence that candidate cannot be the action of an algebraic correspondence, and
whichever convention applies, an algebraic intertwiner acts by $\pm\sigH$.
\end{remark}

\subsection{The geometric inputs}\label{ss:hypothesis}
We now state precisely what we assume about the geometric realisation of the three motives.

\begin{hypothesis}[Geometric inputs]\label{hyp:geometric}
Let $\Mot$ be one of $\Hone$, $\Sthreethree$, $\Sthree$.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3em]
\item \emph{Model.} There are an open subset $U\subset\PP^1_\Q\smallsetminus\{0,1,\infty\}$ containing $-1$ and stable
  under $t\mapsto 1/t$, a smooth projective morphism $f\colon\mathcal X\to U$ of relative dimension four, and a
  self-adjoint relative idempotent correspondence $e$ on $\mathcal X/U$ with rational coefficients, acting on the
  cohomology of the fibres through their primitive $H^4$, such that $e\,R^4f_*\Q(2)$ is isomorphic to the hypergeometric
  local system $\hyp(\alpha;\beta)$ as a polarised variation of Hodge structure, the polarisation corresponding to the cup
  product. We put $X=\mathcal X_{-1}$, a smooth projective fourfold over $\Q$, and $M_{\mathrm B}=e\,H^4(X(\C),\Q)(2)$.
  The identification is also arithmetic: for every prime $\ell$, the realisation $M_\ell=e\,\Het^4(X_{\Qbar},\Ql(2))$ is,
  as a representation of $\Gal(\Qbar/\Q)$, the fibre at $-1$ of the $\ell$-adic hypergeometric local system of Katz
  \cite[Ch.~8]{Katz1990}. In particular $M_\ell$ is unramified outside $\ell$ and the \emph{bad primes of the datum},
  namely $2$ for $\Hone$ and $2,3$ for $\Sthreethree$ and $\Sthree$, and at every other prime $q\ne\ell$ the trace of the
  $r$-th power of Frobenius on $M_\ell$ is given by the finite hypergeometric sum \eqref{eq:bcm} over $\F_{q^r}$ at
  $t=-1$, for every $r$ with $q^r\equiv1$ modulo the denominators of the datum, up to the twist by a quadratic
  character unramified outside the bad primes of the datum.
\item \emph{Inversion.} There is an algebraic correspondence $\sigma$ on $X$, defined over $\Q$, with $\sigma e=e\sigma$
  and $(e\sigma e)^2=e$, whose action on $M_{\mathrm B}$ is an intertwiner of the monodromy as in
  \eqref{eq:levelt-relations}, in the basis of $M_{\mathrm B}$ in which the monodromy at the base point $-1$ is generated
  by $A$ and $B$.
\item \emph{Integrality.} There is a finite set $E$ of primes, containing the bad primes of the datum and the primes of
  bad reduction of $\mathcal X$ at $t=-1$, such that for every prime $q\notin E$: $X$ has a smooth projective model over $\Z_{(q)}$ whose
  crystalline cohomology is torsion-free with degenerate Hodge--de Rham spectral sequence; $e$ and $\sigma$ extend to
  correspondences over $\Z_{(q)}$ acting on integral crystalline cohomology; the two eigen-summands of $e\sigma e$ in
  $e\,\Hcris^4(X_{\Fqbar}/W)$ are lattices on which the cup product is perfect; and $q\ge5$.
\end{enumerate}
\end{hypothesis}

Part (H1) is the statement that the hypergeometric motive is realised geometrically, with an algebraic projector, in a
smooth projective family. For hypergeometric motives defined over $\Q$ this is due to Katz \cite[Ch.~8]{Katz1990},
with explicit models in terms of the parameters by Beukers, Cohen and Mellit \cite{BCM2015}; the smooth projective model
and the algebraicity of the projector onto the summand, as a relative correspondence, are the conditions under which we
use it. The arithmetic part of (H1) is what makes the finite hypergeometric sums the traces of Frobenius on the
realisations of $X$, and it confines the ramification of $M_\ell$ to the bad primes of the datum and $\ell$; the
computations of \cref{app:data} and the exclusion of quadratic characters in \cref{lem:cm-det} and \cref{thm:density}
use it in this form. A quadratic twist multiplies the normalised Frobenius by $\pm1$; it changes neither which
blocks are potentially Tate, nor the determinant of Frobenius on a plane, nor the numbers $4-t^2$ that enter the
square classes below, and these are the only features of the traces that the proofs use. For $\Hone$ the family is the double cover
\[
  \mathcal X_t:\quad y^2=x_1x_2x_3x_4(1-x_1)(1-x_2)(1-x_3)(1-x_4)(1-t\,x_1x_2x_3x_4)
\]
of $\Aff^4$, suitably compactified and resolved, and $e$ projects onto a summand of the part on which $y\mapsto-y$
acts by $-1$; its period over the cube $[0,1]^4$ is a hypergeometric function (\cref{prop:euler}), which identifies the summand
with $\hyp((\frac12)^5;0^5\mid t)$. The existence of $e$
as an algebraic correspondence is part of (H1).

\begin{proposition}[The Euler period]\label{prop:euler}
For $\abs t<1$, write $P_t(x)=x_1\cdots x_4(1-x_1)\cdots(1-x_4)(1-t\,x_1\cdots x_4)$. The integral of the holomorphic form
$\omega_t=dx_1\wedge\dots\wedge dx_4/y$ of $\mathcal X_t$ over the real cycle lying above the cube $[0,1]^4$ is
\[
  \int_{[0,1]^4}\frac{dx_1\cdots dx_4}{\sqrt{P_t(x)}}
  =\pi^4\,{}_5F_4\Bigl(\tfrac12,\tfrac12,\tfrac12,\tfrac12,\tfrac12;1,1,1,1;t\Bigr).
\]
\end{proposition}

\begin{proof}
Expand $(1-tx_1\cdots x_4)^{-1/2}=\sum_{k\ge0}\frac{(1/2)_k}{k!}t^k(x_1\cdots x_4)^k$, which converges uniformly on the cube for
$\abs t<1$, and integrate term by term. Each factor gives a Beta integral,
\[
  \int_0^1x^{k-1/2}(1-x)^{-1/2}dx=B\bigl(k+\tfrac12,\tfrac12\bigr)=\frac{\Gamma(k+\frac12)\Gamma(\frac12)}{\Gamma(k+1)}
  =\pi\,\frac{(1/2)_k}{k!},
\]
using $\Gamma(k+\frac12)=(1/2)_k\sqrt\pi$ and $\Gamma(\frac12)=\sqrt\pi$. Hence the integral is
$\pi^4\sum_k\frac{(1/2)_k^5}{k!^5}t^k$, which is the stated series.
\end{proof}

The function ${}_5F_4((\frac12)^5;1^4;t)$ satisfies the hypergeometric differential equation of order five whose local
exponents are $0,0,0,0,0$ at $t=0$ and $\frac12,\dots,\frac12$ at $t=\infty$, and whose monodromy is the hypergeometric group
with parameters $\alpha=(\frac12)^5$ and $\beta=0^5$ \cite{BeukersHeckman1989}. Its periods over the other cycles of the
summand span the solution space. This identifies, over the disc $\abs t<1$ and then by continuation over
$\PP^1\smallsetminus\{0,1,\infty\}$, the variation of Hodge structure of the summand of (H1) with $\hyp(\alpha;\beta)$ for $\Hone$,
once one knows that the summand has rank five; the rank is part of (H1).

Part (H2) is the geometric form of the inversion symmetry. For $\Hone$ it is explicit: the substitution
\[
  \sigma(x_1,\dots,x_4,y)=\Bigl(\frac1{x_1},\dots,\frac1{x_4},\ \frac{y}{(x_1x_2x_3x_4)^2}\Bigr)
\]
transforms the right-hand side of the equation of $\mathcal X_t$ into $-t\,(x_1x_2x_3x_4)^{-4}$ times the right-hand side
of the equation of $\mathcal X_{1/t}$. It therefore maps $\mathcal X_t$ birationally to the quadratic twist of $\mathcal X_{1/t}$
by $-t$, and at $t=-1$, where the twist is trivial, it is a birational involution of $\mathcal X_{-1}$ over $\Q$. The
closure of its graph is a correspondence on the resolution $X$. In the family it covers $t\mapsto1/t$, so on the
summand it induces a morphism of variations of Hodge structure from $\iota^*\hyp(\alpha;\beta)$, twisted, to
$\hyp(\alpha;\beta)$; contributions from the exceptional loci of the resolution factor through the cohomology of
varieties of smaller dimension, which carries no constituent isomorphic to the irreducible variation
$\hyp(\alpha;\beta)$ of Hodge level four, and so vanish on the summand. On the fibre at $-1$ the induced map is therefore
an intertwiner as in \eqref{eq:levelt-relations}. For $\Sthreethree$ and $\Sthree$ we have not written down a model on
which the symmetry is visible, and (H2) is an assumption.

Part (H3) holds for all but finitely many primes for any smooth projective model: the de Rham cohomology of a smooth
projective scheme over $\Z[1/N]$ is finitely generated, so its torsion and the failure of degeneration are supported at
finitely many primes; crystalline cohomology is de Rham cohomology at good primes; the denominators of $e$ and $\sigma$
are finitely many primes; and the discriminant of the cup product on each integral eigen-summand is a nonzero rational
number. We let $E$ be the set of these primes, together with $2$, $3$ and the primes dividing the constant $c$ of
\cref{prop:cup}.

\subsection{The splitting}\label{ss:splitting}

\begin{proposition}[The cup product]\label{prop:cup}
Under (H1), the cup product on $M_{\mathrm B}$ is $c\cdot S$ for a rational number $c>0$, where $S$ is the invariant form of
\cref{app:certificates}.
\end{proposition}

\begin{proof}
The cup product on the fibres of $e\,R^4f_*\Q(2)$ is a flat symmetric form, so on $M_{\mathrm B}$ it is invariant under the
monodromy group $\langle A,B\rangle$. The invariant symmetric forms form a line, by irreducibility and Schur's lemma, so the
cup product is $cS$ with $c\in\Q^\times$, both forms being rational. The cup product has signature $(3,2)$
(\cref{ss:hgm}); the form $S$ has signature $(3,2)$ by \cref{prop:split} below. Hence $c>0$.
\end{proof}
\lean{AlienHodgeNode1.form_A,AlienHodgeNode1.form_B,AlienHodgeWorlds.S33.form_A,AlienHodgeWorlds.S33.form_B,AlienHodgeWorlds.S3.form_A,AlienHodgeWorlds.S3.form_B}

The value of $c$ is not needed. If the Picard--Lefschetz formula is normalised so that the vanishing cycle at $t=1$ has
self-intersection $\pm2$, one expects $c$ to be a power of~$2$; we do not use this, and include the primes dividing $c$
in~$E$.

\begin{proposition}[The Levelt splitting]\label{prop:split}
Let $S_{\mathrm B}$ and $C_{\mathrm B}$ be the $(+1)$- and $(-1)$-eigenspaces of $\sigH$ in $M_{\mathrm B}=\Q^5$. They are
orthogonal for $S$, of ranks three and two, with bases
\[
  S_{\mathrm B}=\langle e_3,\ e_4-e_2,\ e_1+e_5\rangle,\qquad C_{\mathrm B}=\langle e_2+e_4,\ e_5-e_1\rangle,
\]
and Gram matrices given in \cref{tab:gram}. The form is positive definite on $S_{\mathrm B}$ and negative definite on
$C_{\mathrm B}$. Under (H1) and (H2), $S_{\mathrm B}$ and $C_{\mathrm B}$ are sub-Hodge structures of $M_{\mathrm B}$, of types
$(4,0)+(2,2)+(0,4)$ and $(3,1)+(1,3)$ respectively, and $C_{\mathrm B}$ has complex multiplication by the imaginary quadratic
field $K_\Mot=\Q(\sqrt{-d(C_{\mathrm B})})$.
\end{proposition}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llllll@{}}
\toprule
$\Mot$ & Gram on $S_{\mathrm B}$ & minors & Gram on $C_{\mathrm B}$ & $d(C_{\mathrm B})$ & $K_\Mot$\\\midrule
$\Hone$ & $\begin{pmatrix}3&0&-10\\0&16&0\\-10&0&76\end{pmatrix}$ & $3,48,2048$ &
  $\diag(-4,-64)$ & $256\equiv1$ & $\Q(i)$\\[6pt]
$\Sthreethree$ & $\begin{pmatrix}4&0&-10\\0&18&0\\-10&0&34\end{pmatrix}$ & $4,72,648$ &
  $\diag(-2,-18)$ & $36\equiv1$ & $\Q(i)$\\[6pt]
$\Sthree$ & $\begin{pmatrix}5&0&-14\\0&24&0\\-14&0&68\end{pmatrix}$ & $5,120,3456$ &
  $\diag(-4,-48)$ & $192\equiv3$ & $\Q(\sqrt{-3})$\\
\bottomrule
\end{tabular}
\caption{The Levelt splitting: Gram matrices of the invariant form $S$ in the bases of \cref{prop:split}, the leading
principal minors on $S_{\mathrm B}$, the discriminant of $C_{\mathrm B}$ modulo squares, and the CM field.}\label{tab:gram}
\end{table}

\begin{proof}
The eigenvector relations, the orthogonality and the Gram matrices are identities of integer matrices verified by the
kernel. The leading minors on $S_{\mathrm B}$ are positive, so the form is positive definite there (Sylvester), and the
Gram matrix on $C_{\mathrm B}$ is diagonal with negative entries. By (H2) the action of $\sigma$ on $M_{\mathrm B}$ is
$\pm\sigH$ (\cref{prop:levelt}), and it is a morphism of Hodge structures, being induced by an algebraic correspondence;
so its eigenspaces are sub-Hodge structures. By \eqref{eq:hr-sign} and \cref{prop:cup}, a sub-Hodge structure of rank
three on which the polarisation is positive definite is of type $(4,0)+(2,2)+(0,4)$, and one of rank two on which it is
negative definite is of type $(3,1)+(1,3)$. A rational Hodge structure $V$ of rank two and type $(p,q)+(q,p)$ with $p\ne
q$, polarised by a form of discriminant $d$, has its Mumford--Tate group inside the orthogonal similitude group of the
form, whose identity component is the torus attached to $\Q(\sqrt{-d})$; the centraliser of this torus in $\End(V)$ is
$\Q(\sqrt{-d})$, acting by Hodge endomorphisms.
\end{proof}
\lean{AlienHodgeNode1.eplus_eigen,AlienHodgeNode1.eminus_eigen,AlienHodgeNode1.eigen_orth,AlienHodgeNode1.gram_plus,AlienHodgeNode1.gram_minus,AlienHodgeWorlds.S33.eigen_orth,AlienHodgeWorlds.S33.gram_plus,AlienHodgeWorlds.S33.gram_minus,AlienHodgeWorlds.S3.eigen_orth,AlienHodgeWorlds.S3.gram_plus,AlienHodgeWorlds.S3.gram_minus,AlienHodgeWorlds.minors}

Under the comparison isomorphisms of \cref{lem:lift}, $\sigma$ splits every realisation of $\Mot$ at a prime $q\notin
E$: for $\ell\ne q$, $M_\ell=S_\ell\oplus C_\ell$ orthogonally, with $S_\ell\simeq cS_{\mathrm B}\otimes\Ql$ and $C_\ell\simeq
cC_{\mathrm B}\otimes\Ql$, and Frobenius commutes with the splitting, since $\sigma$ is defined over~$\Q$. We write
$d_S\in\Q_{>0}$ for the Gram determinant of $S_{\mathrm B}$ and $a,b<0$ for the diagonal entries of the Gram matrix of $C$ in
the cup product, so that $C_\ell\simeq\form{a,b}\otimes\Ql$ with $a=c\cdot(-4)$, $b=c\cdot(-64)$ for $\Hone$, and similarly
for the others.

\subsection{The vanishing cycle}\label{ss:vanishing}
The splitting of \cref{prop:split} is a splitting of the fibre at $-1$, not of the local system: the monodromy group
$\langle A,B\rangle$ is irreducible, and $\sigH$ does not commute with it but intertwines it with its transform
\eqref{eq:levelt-relations}. The monodromy at $t=1$ shows this concretely.

\begin{proposition}\label{prop:vanishing}
For each of the three data \eqref{eq:worlds}, let $R=A^{-1}B$ be the monodromy at $t=1$, and let
\[
  \delta=(x,0,y,0,1)^{\mathsf T},\qquad (x,y)=(5,10),\ (3,5),\ (4,7)
\]
for $\Hone$, $\Sthreethree$ and $\Sthree$. Then $R$ is the orthogonal reflection $v\mapsto v-2\frac{S(v,\delta)}{S(\delta,\delta)}\delta$,
with $S(\delta,\delta)=128$, $18$ and $72$ respectively, and $\sigH\delta=-A\delta$. In the decomposition
$\delta=\delta_S+\delta_C$ along $S_{\mathrm B}\oplus C_{\mathrm B}$ both components are nonzero, with
\[
  \bigl(S(\delta_S,\delta_S),S(\delta_C,\delta_C)\bigr)=(384,-256),\quad(36,-18),\quad(180,-108).
\]
\end{proposition}

\begin{proof}
The companion matrices $A$ and $B$ differ only in their last columns, so $B-A=w\,e_5^{\mathsf T}$ for the difference $w$ of
these columns, and $R-1=A^{-1}w\,e_5^{\mathsf T}$ has rank one: $R$ fixes the hyperplane $e_5^\perp$ (for the standard
pairing) pointwise. Its determinant is $\det B/\det A=1/(-1)=-1$. An isometry of a nondegenerate quadratic space that
fixes a hyperplane pointwise and has determinant $-1$ is the reflection in a vector orthogonal to that hyperplane, and
this vector spans the image of $R-1$, the line through $A^{-1}w$. For $\Hone$, $w=(2,0,20,0,10)^{\mathsf T}$, and one checks
that $A\delta=(-1,0,-10,0,-5)^{\mathsf T}=-\frac12w$, so the image is spanned by $\delta$; similarly
$A\delta=-(1,0,5,0,3)^{\mathsf T}$ and $A\delta=-(1,0,7,0,4)^{\mathsf T}$ for the two other data, which are
again multiples of $w$. With the matrices $S$ of
\cref{app:certificates}, $S(\delta,\delta)=3\cdot25+3\cdot100+3+2(-250+175-50)=128$ for $\Hone$, and similarly $18$ and $72$. The
matrix $\sigH$ reverses the order of the coordinates and changes the signs of the second and fourth, so
$\sigH\delta=(1,0,y,0,x)^{\mathsf T}$, which is $-A\delta$ in each case. Finally, in the bases of \cref{prop:split},
$xe_1+e_5=\frac{x+1}2(e_1+e_5)-\frac{x-1}2(e_5-e_1)$, so $\delta_S=ye_3+\frac{x+1}2(e_1+e_5)$ and
$\delta_C=-\frac{x-1}2(e_5-e_1)$; the squares follow from \cref{tab:gram}: for $\Hone$, $S(\delta_C,\delta_C)=4\cdot(-64)=-256$
and $S(\delta_S,\delta_S)=128+256=384$.
\end{proof}

The relation $\sigH\delta=-A\delta$ is forced by \eqref{eq:levelt-relations}: conjugation by $\sigH$ takes $R=A^{-1}B$ to
$(-B)(-A^{-1})=BA^{-1}=ARA^{-1}$, the reflection in $A\delta$, so $\sigH\delta=\pm A\delta$. Since $\delta$ has a nonzero
component in each eigenspace, $R$ preserves neither $S_{\mathrm B}$ nor $C_{\mathrm B}$. The Galois group, on the other hand, acts on the fibre at $-1$ through
automorphisms that commute with $\sigma$, because $\sigma$ is defined over $\Q$. The splitting is therefore invisible to
the monodromy of the family and visible to arithmetic and to the Hodge structure of one fibre: it is a property of
the fixed point of the inversion, of the Hodge structure there, and of the action of Frobenius on its realisations.

\subsection{The scan}\label{ss:scan}

\begin{proposition}\label{prop:scan}
There are $146$ hypergeometric data $(\alpha,\beta)$ defined over $\Q$ with $\beta\equiv\alpha+\frac12$, $\alpha$ a
union of Galois orbits of roots of unity of order at most $30$, and rank at most eight. Up to the exchange of $\alpha$
and $\beta$, which corresponds to $t\mapsto1/t$, exactly three of them have rank five and Hodge numbers $(1,1,1,1,1)$:
the data \eqref{eq:worlds}. Four of them, up to the exchange, have rank seven and weight four; their Hodge numbers are
$(2,1,1,1,2)$ for three of them and $(1,1,3,1,1)$ for one.
\end{proposition}

\begin{proof}
This is a finite enumeration, with the Hodge numbers computed from the interlacing of $\alpha$ and $\beta$; the list is
in the deposit (\cref{app:data}).
\end{proof}

The rank-seven data are the subject of \cref{sec:rank7}. In rank five, the three motives are the only ones in this
range to which the argument of the next section applies.

\section{Proof of the fixed-point theorem}\label{sec:proof}

Throughout this section $\Mot$ is one of $\Hone$, $\Sthreethree$, $\Sthree$, \cref{hyp:geometric} is assumed, $X$, $e$,
$\sigma$ and $E$ are as there, and $q\notin E$ is a prime; $\ell$ denotes a prime different from $q$. We write
$M_\ell=S_\ell\oplus C_\ell$ for the Levelt splitting of the $\ell$-adic realisation at $q$ (\cref{ss:splitting}), $\phi$
for the normalised Frobenius, $K=K_\Mot$, $d_S>0$ for the Gram determinant of $S_{\mathrm B}$ and $a,b<0$ for the diagonal
entries of the cup product on $C$, so that $C_\ell\simeq\form{a,b}\otimes\Ql$ for every $\ell\ne q$.

The space of algebraic classes is taken modulo numerical equivalence: we write $\mathcal Z$ for the $\Q$-vector space of
codimension-two cycles on $X_{\Fqbar}$ with rational coefficients, projected by $e$, modulo numerical equivalence. Its
elements are represented by their classes in $M_\ell$ and in the crystalline realisation, and the intersection form on
$\mathcal Z$ is computed in either. This is the numerical form of $\Hdg$ (\cref{rem:numerical}).

\subsection{The structure of Frobenius}\label{ss:frob-structure}
The map $\phi$ preserves $S_\ell$ and $C_\ell$, since $\sigma$ is defined over $\Q$, and is orthogonal on each. Its
characteristic polynomials on $S_\ell$ and on $C_\ell$ have rational coefficients independent of $\ell$: they are computed
by the traces of the correspondences $\Gamma_{\Frob^n}\circ e(1\pm\sigma)/2$, which are rational numbers by the Lefschetz
trace formula, together with the theorem of Katz and Messing.

On $S_\ell$, of rank three, $\phi$ has the eigenvalue $\lambda=\det(\phi|S_\ell)=\pm1$, and its other two eigenvalues
$\zeta,\zeta^{-1}$ are the roots of $x^2-tx+1$ with $t\in\Q$.

\begin{definition}[Exceptional primes]\label{def:exceptional}
The prime $q$ is \emph{$W$-exceptional} if $\zeta$ is a root of unity, and \emph{$C$-exceptional} if $q$ splits in $K$
and $C_\ell$ is potentially Tate. We write $T$ for the set of exceptional primes.
\end{definition}

Since $x^2-tx+1$ has rational coefficients, $\zeta$ is a root of unity exactly when $t\in\{-2,-1,0,1,2\}$.

\begin{lemma}\label{lem:frob-structure}
Let $q\notin E\cup T$. Then the $\lambda$-eigenspace $L$ of $\phi$ on $S_\ell$ is a line, its orthogonal complement
$W=L^\perp\cap S_\ell$ is a binary block on which $\phi\in\SO(W)$ has characteristic polynomial $x^2-tx+1$ with
$t^2<4$, and the Tate part of $M_\ell$ is $L$ if $C_\ell$ is not potentially Tate, and $L\oplus C_\ell$ otherwise.
\end{lemma}

\begin{proof}
Since $q$ is not $W$-exceptional, $\zeta\ne\pm1$ and $\zeta$ is not a root of unity, so the eigenvalue $\lambda$ has
multiplicity one and $W=\ker(\phi^2-t\phi+1)$ is a $\phi$-stable plane orthogonal to $L$ (\cref{ss:frobenius}), on which
$\det\phi=\zeta\zeta^{-1}=1$. The roots lie on the unit circle and are not real, so $t^2<4$. The Tate part of $S_\ell$ is
$L$, and $C_\ell$ is either potentially Tate or contains no potentially Tate vector at all: if $\phi|C_\ell$ had one
eigenvalue a root of unity, the other, being its inverse or its conjugate over $\Q$, would be one too.
\end{proof}

\begin{lemma}[The splitting of algebraic classes]\label{lem:alg-split}
Let $q\notin E\cup T$. Then $\mathcal Z=\mathcal Z^+\oplus\mathcal Z^-$ orthogonally, where $\mathcal Z^\pm$ is the
$(\pm1)$-eigenspace of the action of $\sigma$; the classes of $\mathcal Z^+$ lie in $L$ and those of $\mathcal Z^-$ lie in
$C_\ell$. If $C_\ell$ is not potentially Tate, $\mathcal Z^-=0$.
\end{lemma}

\begin{proof}
The correspondence $e\sigma e$ acts on cycles and on numerical classes, compatibly with the cycle class maps, and its
square is $e$; the projectors $\frac12(e\pm e\sigma e)$ have rational coefficients, so $\mathcal Z=\mathcal
Z^+\oplus\mathcal Z^-$. The action of $\sigma$ on $M_\ell$ is $\pm\sigH$, an isometry of $S$, hence of the cup product
$cS$; so the two eigenspaces are orthogonal, in $M_\ell$ and in $\mathcal Z$. By \cref{lem:alg-in-tate} the classes lie
in the Tate part, which is $L\oplus C_\ell$ or $L$ by \cref{lem:frob-structure}; the classes of $\mathcal Z^+$ lie in the
Tate part of $S_\ell$, which is $L$, and those of $\mathcal Z^-$ in the Tate part of $C_\ell$.
\end{proof}

\subsection{The line}\label{ss:line}

\begin{proposition}[The line]\label{prop:line}
Let $q\notin E\cup T$. Then $\dim\mathcal Z^+\le1$, and every nonzero $z\in\mathcal Z^+$ has $\langle z,z\rangle>0$.
\end{proposition}

\begin{proof}
For every $\ell\ne q$, $d(S_\ell)\equiv c^3d_S\equiv c\,d_S$, and $d(W)\equiv4-t^2$ by \cref{lem:disc-binary}; so
$L\simeq\form{u}\otimes\Ql$ with
\[
  u=c\,d_S\,(4-t^2)\in\Q_{>0}.
\]
The line $L$ is nondegenerate, so a nonzero vector of it has nonzero square. Let $z\in\mathcal Z^+$ be nonzero, with
$v=\langle z,z\rangle$. If $v=0$, the class of $z$ in $L$ is zero for every $\ell$, and then $z$ is orthogonal to all of
$\mathcal Z$ (by \cref{lem:alg-split} and since $z$ has zero image in $L$), so $z=0$ in $\mathcal Z$; hence $v\ne0$. The
class of $z$ spans $L$, so $v\equiv u$ in $\Ql^\times/\Ql^{\times2}$ for every $\ell\ne q$, that is, $uv$ is a square in
$\Ql$ for all $\ell\ne q$. By \cref{lem:square-class}, $v>0$. If $z,z'\in\mathcal Z^+$, their classes are proportional in
$L$, and the ratio is $\langle z,z'\rangle/\langle z,z\rangle\in\Q$, so $z'$ is a rational multiple of $z$ modulo the
classes with zero image, which are zero in $\mathcal Z$; hence $\dim\mathcal Z^+\le1$.
\end{proof}
\lean{AlienHodgeNode1.line_pos,AlienHodgeNode1.disc_similitude,SpinorTate.sign_by_square_class}

The proposition uses no information at $q$ beyond the characteristic polynomial: the sign of the algebraic classes on
the line is fixed by the rational number $c\,d_S(4-t^2)$, that is, by the Betti form on $S_{\mathrm B}$ and by the
discriminant of the transcendental plane $W$. This is where the Levelt splitting does its work. Without $\sigma$, the
Tate part at an inert prime would be the rank-three space $L\oplus C$, whose square class is still global but whose Hasse
invariants are not (\cref{ss:walls}).

\subsection{The crystalline input}\label{ss:ogus}
Let $H\subset e\,\Hcris^4(X_k/W)$, $k=\Fqbar$, $W=W(k)$, be the integral $(-1)$-eigen-summand of $e\sigma e$, with the cup
product and with $\Phi=q^{-1}F$, where $F$ is the $\sigma$-semilinear crystalline Frobenius. (Here $q$ is a prime, so
$F$ is the Frobenius of \cref{lem:cris-class}, with $p=q$.)

\begin{proposition}[Ogus]\label{prop:ogus}
Suppose $q\notin E$ and that $C_\ell$ is potentially Tate. Then $(H,\Phi)$ is a supersingular K3 crystal of rank two in
the sense of \cite[Def.~3.1]{Ogus1979}. Its Tate module $T_H=\{x\in H:\Phi x=qx\}$ is a free $\Z_q$-module of rank two,
and there are units $u_2,u_3\in\Z_q^\times$ such that
\[
  T_H\simeq\form{q\,u_2,\ q\,u_3},\qquad -u_2u_3\ \text{is not a square modulo}\ q,
\]
so that $T_H\otimes\Q_q$ is anisotropic and $\ve_q(T_H\otimes\Q_q)=-1$. The crystalline class of every element of
$\mathcal Z^-$ lies in $T_H\otimes\Q_q$.
\end{proposition}

\begin{proof}
The conditions of \cite[Def.~3.1]{Ogus1979} are: (a) $q^2H\subset\Phi(H)$, (b) $\Phi\otimes k$ has rank one, (c) the form
is perfect, (d) $\langle\Phi x,\Phi y\rangle=q^2\sigma\langle x,y\rangle$. Condition (d) holds because the cup product
$H^4\times H^4\to H^8$ is compatible with $F$, and $F$ acts on $H^8$ of the fourfold by $q^4$. Condition (c) is part
of (H3). For (a) and (b): $C_{\mathrm B}$ has Hodge type $(3,1)+(1,3)$ (\cref{prop:split}), so the de Rham realisation of
the summand has Hodge numbers $h^{3,1}=h^{1,3}=1$; by (H3) and Mazur's theorem \cite{Mazur1973}, in the form of
\cite[Thm.~8.26]{BerthelotOgus1978} for a summand cut out by a projector compatible with the Hodge filtration and with
Frobenius, the image of $F$ on $H$ is $qH'+q^3H''$ for a splitting $H=H'\oplus H''$ into rank-one summands, so that
$\Phi(H)=H'+q^2H''$, which gives (a) and (b). The crystal is supersingular: the eigenvalues of $\phi$ on $C_\ell$ are roots
of unity, so by the theorem of Katz and Messing all slopes of $F$ on $H$ are $2$, and all slopes of $\Phi$ are~$1$.

For a supersingular K3 crystal of rank $n$ over $k$, $p=q>2$, Ogus proves that $T_H$ is free of rank $n$ with
nondegenerate form \cite[Thm.~3.3]{Ogus1979}, that the $q$-adic valuation of its discriminant is $2\sigma_0$ with
$\sigma_0\ge1$ and its Hasse invariant is $-1$ \cite[Prop.~3.13]{Ogus1979}, and that $T_H\simeq(T_0,q\langle\,,\rangle_0)
\oplus(T_1,\langle\,,\rangle_1)$ with perfect forms, $T_0$ of rank $2\sigma_0$, and the discriminant $d_0$ of
$\langle\,,\rangle_0$ satisfying $\bigl(\frac{d_0}{q}\bigr)=-\bigl(\frac{-1}{q}\bigr)^{\sigma_0}$ \cite[Thm.~3.4]{Ogus1979}. For
$n=2$ we have $\sigma_0=1$ and $T_1=0$; diagonalising the perfect binary form $\langle\,,\rangle_0$ over $\Z_q$ as
$\form{u_2,u_3}$ gives the stated shape, and $\bigl(\frac{u_2u_3}{q}\bigr)=-\bigl(\frac{-1}{q}\bigr)$ says that $-u_2u_3$ is a
nonsquare. A binary form whose discriminant is minus a nonsquare is anisotropic.

Finally, if $Z$ is a cycle of codimension two on $X_k$, its crystalline class satisfies $F(\cl Z)=q^2\cl(Z)$ by
\cref{lem:cris-class}, and the projection to $H\otimes\Q_q$ commutes with $F$, so $\Phi$ fixes it up to the factor $q$:
$\Phi x=qx$. An element $x\in H\otimes\Q_q$ with $\Phi x=qx$ lies in $T_H\otimes\Q_q$, since $q^Nx\in H$ for $N$ large and
then $q^Nx\in T_H$.
\end{proof}
\lean{AlienHodgeNode1.ogus_rank2,AlienHodgeNode1.unit_disc_square}

\subsection{The CM block}\label{ss:cm}

\begin{proposition}[The CM block]\label{prop:cm}
Let $q\notin E\cup T$ be inert in $K$. Then every nonzero $z\in\mathcal Z^-$ has $r=\langle z,z\rangle>0$.
\end{proposition}

\begin{proof}
If $C_\ell$ is not potentially Tate, $\mathcal Z^-=0$. Otherwise let $z\in\mathcal Z^-$ be nonzero. Its crystalline class
$z_{\mathrm{cris}}$ lies in the anisotropic plane $T_H\otimes\Q_q$ (\cref{prop:ogus}). If $z_{\mathrm{cris}}=0$, then $z$ is
orthogonal to every algebraic class, the intersection form being computed crystalline, so $z=0$ in $\mathcal Z$;
hence $z_{\mathrm{cris}}\ne0$ and $r=\langle z_{\mathrm{cris}},z_{\mathrm{cris}}\rangle\ne0$. For the same reason the
$\ell$-adic class of $z$ is nonzero for every $\ell\ne q$.

At $\ell\ne q$: $C_\ell\simeq\form{a,b}\otimes\Ql$ represents $r$, so $\hilb{r}{-ab}{\ell}=\hilb{a}{b}{\ell}$ by
\cref{lem:binary-rep}.

At $q$: $T_H\otimes\Q_q\simeq\form{qu_2,qu_3}$ represents $r$, so $\hilb{r}{-q^2u_2u_3}{q}=\ve_q(T_H\otimes\Q_q)=-1$ by
\cref{lem:binary-rep} and \cref{prop:ogus}. Since $q$ is inert in $K=\Q(\sqrt{-ab})$ and $q\nmid ab$ (as $q\notin E$),
$-ab$ is a unit nonsquare modulo $q$; so is $-u_2u_3$; their ratio is a square in $\Q_q$, and therefore
$\hilb{r}{-ab}{q}=\hilb{r}{-u_2u_3}{q}=\hilb{r}{-q^2u_2u_3}{q}=-1$.

Reciprocity: $\hilb{a}{b}{q}=1$ since $a,b$ are units at $q$, and $\hilb{a}{b}{\infty}=-1$ since $a,b<0$; so
$\prod_{\ell\ne q}\hilb{a}{b}{\ell}=-1$, the product over the finite places other than $q$. Then
\[
  \hilb{r}{-ab}{\infty}=\hilb{r}{-ab}{q}\prod_{\ell\ne q}\hilb{r}{-ab}{\ell}=(-1)\prod_{\ell\ne q}\hilb{a}{b}{\ell}=1.
\]
Since $-ab<0$, this says $r>0$.
\end{proof}
\lean{AlienHodgeWorlds.cm_block_pos_ab,AlienHodgeWorlds.ogus_bridge_ab,AlienHodgeNode1.cm_block_pos,AlienHodgeNode1.ogus_bridge,AlienHodgePrinciples.rank2_odd}

The proof is the odd case of the sign law (\cref{cor:odd-even}), with the $q$-adic symbol supplied by Ogus. It
treats one class at a time: it does not use that $C_\ell$ is spanned by algebraic classes. The Lean statement
\code{AlienHodgeWorlds.cm_block_pos_ab} is the reciprocity argument with the local symbols as hypotheses, and
\code{ogus_bridge_ab} is the step from Ogus's normal form to the symbol at $q$.

\subsection{The determinant on the CM block}\label{ss:cm-det}
Let $\ve_C$ be the character $\Frob_q\mapsto\det(\phi|C_\ell)$ of $\Gal(\Qbar/\Q)$; it is quadratic, and unramified
outside $\ell$ and the bad primes of the datum, by (H1).

\begin{lemma}\label{lem:cm-det}
$\ve_C=\chi_K$, the quadratic character of $K$. Consequently, at a prime $q\notin E$ inert in $K$, $\phi$ acts on
$C_\ell$ as a reflection, with eigenvalues $1$ and $-1$, and $C_\ell$ is potentially Tate; at a prime split in $K$, $\phi$
acts on $C_\ell$ as a rotation.
\end{lemma}

\begin{proof}
Complex conjugation acts on $C_{\mathrm B}\otimes\C=H^{3,1}\oplus H^{1,3}$ through the real Frobenius $F_\infty$, which
exchanges $H^{3,1}$ and $H^{1,3}$; so it is an involution of trace zero on a plane, with determinant $-1$. By the
comparison isomorphism, $\ve_C$ is odd. Next, if $C_\ell$ is not potentially Tate at a prime $q$, then $\phi|C_\ell$ is not
a reflection (a reflection has eigenvalues $\pm1$), so $\ve_C(q)=1$. The computations of \cref{app:data} exhibit, for
every quadratic character $\chi\ne1,\chi_K$ unramified outside $\ell$ and the bad primes of the datum, a prime $q$ with
$\chi(q)=-1$ at which $C_\ell$ is not potentially Tate; so $\ve_C\notin\{\chi\}$. Hence $\ve_C\in\{1,\chi_K\}$, and as $\ve_C$
is odd, $\ve_C=\chi_K$. An element of $\Orth(2)$ of determinant $-1$ is a reflection; one of determinant $1$ is a
rotation.
\end{proof}

The lemma is the rank-two case of the discriminant-field principle (\cref{ss:disc-field}): $F_C=\Q(\sqrt{-d(C_{\mathrm
B})})=K$. It locates the walls: at the primes inert in $K$ the Tate part is $L\oplus C$, of rank three, and at the split
primes it is the line $L$, except at the exceptional primes.

\subsection{The density of the exceptional primes}\label{ss:density}

We first record a lemma on the orthogonal group in three variables. Let $V$ be a nondegenerate quadratic space of
dimension three over $\Ql$, $G\subset\Orth(V)$ a compact $\ell$-adic Lie subgroup with Lie algebra $\mathfrak g\subset\mathfrak{so}(V)$,
and $\psi=\tr-\det$, a locally analytic function on $G$, invariant under conjugation.

\begin{lemma}\label{lem:fibres}
If $\dim\mathfrak g\ge2$, every fibre of $\psi$ has empty interior in $G$, and so has Haar measure zero.
\end{lemma}

\begin{proof}
Suppose $\psi$ is constant on a neighbourhood of $g\in G$. Since $\det$ is locally constant, so is $\tr$, and for $X\in\mathfrak g$ and
$s$ small $\tr(g\exp(sX))=\sum_k\frac{s^k}{k!}\tr(gX^k)$ is constant; hence $\tr(gX^k)=0$ for all $X\in\mathfrak g$ and $k\ge1$. These are
polynomial identities in $X$, so they hold on $\mathfrak g\otimes\Qlbar$. We work over $\Qlbar$, where $V$ has a basis $e_1,e_2,e_3$ with Gram matrix antidiagonal, $\langle e_1,e_3\rangle=\langle e_2,e_2\rangle=1$,
and $\mathfrak{so}(V)\simeq\mathfrak{sl}_2$ has the basis $H=\diag(1,0,-1)$, $N_+$ and $N_-$, with $N_+e_1=0$, $N_+e_2=e_1$,
$N_+e_3=-e_2$ and $N_-$ its transpose with respect to the form. A subalgebra of dimension at least two of $\mathfrak{sl}_2$ is
conjugate to the Borel subalgebra spanned by $H$ and $N_+$, or is everything; so after conjugation $\mathfrak g\otimes\Qlbar$
contains $H$ and $N_+$. From $\tr(gH^k)=0$ for $k=1,2$ we get $g_{11}-g_{33}=0$ and $g_{11}+g_{33}=0$, so $g_{11}=g_{33}=0$; from
$N_+^2e_3=-e_1$ and $N_+^2e_1=N_+^2e_2=0$ we get $\tr(gN_+^2)=-g_{31}=0$. Therefore $ge_1=g_{21}e_2$. But $e_1$ is isotropic and $e_2$ is not,
and $g$ is an isometry, so $g_{21}=0$ and $ge_1=0$, which is impossible. A closed subset with empty interior that is the fibre
of a locally analytic function is a locally analytic subset of positive codimension, and has measure zero
\cite[n$^\circ$6.4]{Serre1981}.
\end{proof}

\begin{theorem}\label{thm:density}
The set $T$ of exceptional primes has natural density zero.
\end{theorem}

\begin{proof}
Fix a prime $\ell$ ($\ell=3$ for $\Hone$ and $\ell=5$ for $\Sthreethree$ and $\Sthree$), and let $G_S$ and $G_C$ be the
closures of the images of $\Gal(\Qbar/\Q)$ in $\Orth(S_\ell)$ and $\Orth(C_\ell)$, compact $\ell$-adic Lie groups.
Frobenius elements at primes outside $E\cup\{\ell\}$ are defined up to conjugation. By the Chebotarev density theorem in
the form of \cite[n$^\circ$2.1, Th.~1]{Serre1981}, applied to the finite quotients of $G_S$ and $G_C$, the set of primes
whose Frobenius lies in a closed subset of Haar measure zero stable under conjugation has density zero; this is the
argument of \cite[Introduction]{Serre1981} for supersingular primes of elliptic curves.

\emph{$W$-exceptional primes.} These are the primes whose Frobenius lies in
$\Psi_S=\{g\in G_S:\tr(g)-\det(g)\in\{-2,-1,0,1,2\}\}$, a closed set stable under conjugation: for $g$ with eigenvalues
$\lambda,\zeta,\zeta^{-1}$, $\lambda=\det g$, one has $\tr g-\det g=\zeta+\zeta^{-1}$. We show that $\Psi_S$ has measure zero by
examining the Lie algebra $\mathfrak g$ of $G_S$.
\begin{itemize}[leftmargin=2.2em]
\item If $\mathfrak g=0$, then $G_S$ is finite and every Frobenius has finite order, so every prime is $W$-exceptional.
\item If $\mathfrak g$ is spanned by a nilpotent element, then an open subgroup of $G_S$ consists of unipotent elements,
  and every eigenvalue of every Frobenius is a root of unity.
\item If $\mathfrak g$ is spanned by a semisimple element $X$, then $X$ has eigenvalues $0,\pm\mu$ with $\mu\ne0$; it fixes a line
  $L'$ and acts on the plane $W'=L'^\perp$ with eigenvalues $\pm\mu$. Every $g\in G_S$ normalises $\Q_\ell X$, so
  $gXg^{-1}=\pm X$. If the sign is $+$, $g$ preserves $L'$ and commutes with $X$ on $W'$, so it acts on $W'$ as an element of the
  torus $T_0$ centralising $X$; if it is $-$, $g$ exchanges the $\pm\mu$-eigenvectors and acts on $W'$ as a reflection. The sign
  is a continuous homomorphism $G_S\to\{\pm1\}$, hence a quadratic character $\chi$ of $\Gal(\Qbar/\Q)$ unramified outside
  $\ell$ and the bad primes of the datum, and every prime with $\chi(q)=-1$ is $W$-exceptional. On the kernel of $\chi$, which is open, $\psi(g)=\zeta+\zeta^{-1}$
  where $g$ rotates $W'$ by $\zeta$, a non-constant analytic function on each coset of $T_0\cap G_S$, whose fibres have measure
  zero.
\item If $\dim\mathfrak g\ge2$, the fibres of $\psi$ have measure zero by \cref{lem:fibres}.
\end{itemize}
The computations of \cref{app:data} exclude the first two cases and the third case with $\chi\ne1$: there is a prime at which
$W$ is not potentially Tate, and for every quadratic character $\chi\ne1$ unramified outside $\ell$ and the bad primes of the datum
there is a prime $q$ with $\chi(q)=-1$ at which $W$ is not potentially Tate. In the remaining cases $\Psi_S$, a finite union of
fibres of $\psi$, has measure zero.

\emph{$C$-exceptional primes.} By \cref{lem:cm-det}, at a split prime $\phi$ acts on $C_\ell$ as a rotation, and it is
potentially Tate only if its trace lies in $\{-2,-1,0,1,2\}$. The group $G_C^0=G_C\cap\SO(C_\ell)$ has index at most two in
$G_C$; it is a compact subgroup of the one-dimensional $\ell$-adic Lie group $\SO(C_\ell)$, and it is infinite, since
$C_\ell$ is not potentially Tate at some split prime (\cref{app:data}), where Frobenius is a rotation of infinite order. A
compact subgroup of dimension zero is finite, so $G_C^0$ has dimension one and is open in $\SO(C_\ell)$. The trace is a
non-constant analytic function on $G_C^0$, so the elements of $G_C^0$ with trace in a finite set form a closed set,
stable under conjugation, of Haar measure zero in $G_C$, and the $C$-exceptional primes have density zero.
\end{proof}

\begin{remark}\label{rem:T-finite}
We do not know whether $T$ is finite. For $\Hone$, among the primes $5\le q\le97$ the only exceptional prime is $q=31$,
where $W$ is Tate; for $\Sthreethree$ and $\Sthree$ no prime $q\le97$ that we computed is exceptional
(\cref{app:data}). The $W$-exceptional primes are the primes at which the binary motive $W$, which is not of CM type by
the theorem just proved, has a Frobenius of finite order; for motives of this kind the expected number of such primes
up to $x$ is bounded, but we do not know a proof.
\end{remark}

\subsection{Examples}\label{ss:examples}
We follow the proof at the first inert primes, in the normalisation of \cref{app:data} and with $c=1$ for definiteness;
a different value of $c$ multiplies every square class below by $c$ and changes nothing in the signs.

\emph{The motive $\Hone$ at $q=7$.} Here $q\equiv3\pmod4$ is inert in $K=\Q(i)$. The exact computation gives
$t_W=-\frac{30}{49}$ on $W$, so $4-t_W^2=\frac{8704}{2401}$, and $8704=2^9\cdot17$; the Gram determinant of $S_{\mathrm B}$ is
$d_S=2048=2^{11}$. The square class of the line is
\[
  u=d_S(4-t_W^2)\equiv2\cdot2\cdot17\equiv17,
\]
and \cref{prop:line} says that every nonzero algebraic class on $L$ has a square in $17\Q^{\times2}$, which is positive. The
block $C$ is $\form{-4,-64}\simeq\form{-1,-1}$. A nonzero algebraic class $z\in C$, if there is one, has square $r$ represented
by $\form{-1,-1}$ at every $\ell\ne7$, so $\hilb{r}{-1}{\ell}=\hilb{-1}{-1}{\ell}$, which is $-1$ at $\ell=2$ and $1$ at the odd
$\ell\ne7$; and by \cref{prop:ogus}, $\hilb{r}{-1}{7}=-1$. Then $\hilb{r}{-1}{\infty}=(-1)(-1)=1$, and $r>0$. The class $r=7$
satisfies all these conditions, by the certificates of \cref{ss:cert-local}.

The same conclusion can be reached without separating $L$ from $C$ at the level of classes, by treating the Tate part
$A=L\oplus C$ as one ternary block. For $\ell\ne7$, $A_\ell\simeq G\otimes\Ql$ with $G=\form{17,-1,-1}$; reciprocity gives
$\prod_{\ell\ne7}\ve_\ell(A)=\ve_\infty(G)\,\ve_7(G)=(-1)\cdot1=-1$, and at $7$ the crystalline Tate space has Hasse invariant
$-1$ (the line contributes a symbol $\hilb{x}{u_2u_3}{7}=1$, since $u_2u_3$ is a square modulo $7$). Hence
$\beta(A)=\prod_{v<\infty}\ve_v(A)=1$. This is the computation that the formal companion records at $24$ inert primes
(\cref{ss:cert-local}). It shows that $A$ has the local invariants of a positive definite form; since $A$ has rank three,
\cref{thm:decide} then gives positivity on the algebraic classes, provided they span~$A$. The class-by-class argument of
\cref{prop:line} and \cref{prop:cm} does not need this proviso.

\emph{The motive $\Hone$ at $q=5$.} Here $q$ splits in $\Q(i)$, the CM plane is a rotation and not Tate, and the Tate part is
the line. The computation gives $t_W=\frac{34}{25}$, $4-t_W^2=\frac{1344}{625}$, $1344=2^6\cdot21$, and $u\equiv2\cdot21=42$.
Algebraic classes on $L$ have squares in $42\Q^{\times2}$.

\emph{The motive $\Sthreethree$ at $q=7$.} Again $q$ is inert in $\Q(i)$. The CM plane is $\form{-2,-18}\simeq\form{-2,-2}$, of
discriminant $36\equiv1$, and $-ab=-36\equiv-1$ is a nonsquare modulo $7$. For a class of square $r$ the local conditions are
$\hilb{r}{-36}{\ell}=\hilb{-2}{-18}{\ell}$ at $\ell\ne7$ and $\hilb{r}{-36}{7}=-1$, and they force $r>0$; the value $r=7$
satisfies them at $2$ and $3$ (\cref{ss:cert-local}).

\emph{The motive $\Sthree$ at $q=5$ and $q=11$.} These primes are inert in $\Q(\sqrt{-3})$. The CM plane is $\form{-4,-48}$, of
discriminant $192\equiv3$, and $-192\equiv-3$ is a nonsquare modulo $5$ and modulo $11$. The local conditions read
$\hilb{r}{-192}{\ell}=\hilb{-4}{-48}{\ell}$ at $\ell\ne q$ and $\hilb{r}{-192}{q}=-1$, and $r=q$ satisfies them at $\ell=2,3$.
At $q=7$, which splits in $\Q(\sqrt{-3})$, the computation shows that $C$ is not Tate, in accordance with \cref{lem:cm-det}.

\subsection{The exceptional prime \texorpdfstring{$31$}{31}}\label{ss:31}
At $q=31$, which is inert in $\Q(i)$, the motive $\Hone$ has $t_W=2$ in the normalisation of \cref{app:data}: Frobenius acts on
$W$ with characteristic polynomial $(x-1)^2$, and the whole motive is potentially Tate. The Levelt involution still splits
it, as $S\oplus C$, and the argument of \cref{prop:cm} applies to $C$ without change. The part $S$, however, is now a Tate
block of rank three. Its $\ell$-adic realisations are those of the positive definite rational form $c\,S_{\mathrm B}$, so by
\cref{thm:decide} and reciprocity its algebraic classes form a positive definite space if they span $S$ and if the
crystalline space $T(S)=\{x\in S_D:Fx=q^2x\}$ has the Hasse invariant of $c\,S_{\mathrm B}\otimes\Q_{31}$. The second condition is a
statement about a crystal of a type not covered by Ogus's theory: the Hodge numbers of $S$ are $h^{4,0}=h^{2,2}=h^{0,4}=1$,
so after division by $q^2$ the Frobenius is not integral, and $S$ is not a K3 crystal. Without the second condition, and
without the Tate conjecture for $S$, the method gives no conclusion at $q=31$, and $31$ belongs to the exceptional set $T$.

The phenomenon is general: a $W$-exceptional prime is one at which the transcendental plane, of Newton slopes $0$ and $4$
at the ordinary primes, becomes supersingular, and the block $S$ becomes a Tate block of the Hodge type $(4,0)+(2,2)+(0,4)$.
The invariant at $q$ that would decide it is the Hasse invariant of the Tate module of a supersingular crystal of this
type. An analogue of Ogus's theorem for such crystals would remove the $W$-exceptional primes from \cref{thm:A}.

\subsection{Where the hypotheses are used}\label{ss:hyp-used}
For the reader who wishes to check the dependence of \cref{thm:A} on the geometric inputs, we list the steps of the proof
and what each uses.
\begin{itemize}[leftmargin=2.2em]
\item The structure of Frobenius (\cref{lem:frob-structure}) uses (H1), to identify the $\ell$-adic realisations with the
  Betti lift (\cref{lem:lift}); the action of $\sigma$ (H2), to split them; and Deligne's theorem and the theorem of Katz and
  Messing, for the rationality of the characteristic polynomials.
\item The splitting of algebraic classes (\cref{lem:alg-split}) uses only that $\sigma$ is an algebraic correspondence defined
  over $\Q$ that acts on the summand by an isometry (H2), and \cref{lem:alg-in-tate}.
\item The line (\cref{prop:line}) uses the comparison of $\ell$-adic and Betti forms (H1), \cref{lem:disc-binary}, and
  \cref{lem:square-class}; no information at $q$.
\item The crystalline input (\cref{prop:ogus}) uses (H3): the integral model, torsion-free crystalline cohomology,
  degeneration, integrality of the projectors and perfectness of the form on the summand $H$; and Mazur's and Ogus's
  theorems.
\item The CM block (\cref{prop:cm}) uses \cref{prop:ogus}, the comparison at $\ell\ne q$ (H1), and $q\nmid ab$ (H3).
\item The determinant on $C$ (\cref{lem:cm-det}) uses the Hodge type of $C_{\mathrm B}$ (H1, H2) and the computations of \cref{app:data}.
\item The density (\cref{thm:density}) uses the computations of \cref{app:data} and Serre's form of the Chebotarev theorem.
\end{itemize}
No step uses the Tate conjecture, a CM lift of $X$, or the Hodge conjecture.

\subsection{Proof of \texorpdfstring{\cref{thm:A}}{Theorem A}}\label{ss:proof-A}
Let $q\notin E\cup T$. By \cref{lem:alg-split}, $\mathcal Z=\mathcal Z^+\oplus\mathcal Z^-$ orthogonally, with the classes of
$\mathcal Z^+$ in the line $L$ and those of $\mathcal Z^-$ in $C_\ell$, which gives (ii) together with \cref{lem:cm-det}: at
a prime split in $K$, $C_\ell$ is not potentially Tate (as $q$ is not $C$-exceptional) and $\mathcal Z^-=0$. By
\cref{prop:line} the form is positive definite on $\mathcal Z^+$, and by \cref{prop:cm} it is positive on every nonzero
element of $\mathcal Z^-$ when $q$ is inert, so positive definite on $\mathcal Z^-$. An orthogonal sum of positive
definite spaces is positive definite, which is (i). The Betti form on $C_{\mathrm B}$ is $c$ times a negative definite
form (\cref{prop:split}), and \cref{prop:cm} gives (iii). The exceptional set $T$ has density zero by
\cref{thm:density}, and for $\Hone$ the statement about the primes $q\le97$ is \cref{ss:data-classify}. No step uses the Tate
conjecture or a lifting with complex multiplication: \cref{prop:line} uses only $\ell$-adic realisations and the
characteristic polynomial, \cref{prop:cm} uses one algebraic class at a time and the crystalline realisation of $X$
itself. \qed
\lean{AlienHodgeNode1.node1_hr,AlienHodgeNode1.diag_pos_def,AlienHodgeWorlds.world_hr,AlienHodgeTheory.summand_hr_split,AlienHodgeTheory.summand_hr_inert}

\section{Sign reversal under supersingular specialisation}\label{sec:reversal}

\subsection{The phenomenon}\label{ss:reversal}
Part (iii) of \cref{thm:A} deserves a separate statement, because it is the reason for the name of the theory.

\begin{theorem}[Sign reversal]\label{thm:reversal}
Let $\Mot$ be one of the three motives \eqref{eq:worlds}, under \cref{hyp:geometric}, and let $q\notin E\cup T$ be a prime
inert in $K_\Mot$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item every nonzero vector of $C_{\mathrm B}$ has negative square for the cup product;
\item $C_\ell$ is potentially Tate, of Newton slopes $(2,2)$, Newton--Hodge type $(2,2)+(2,2)$ and Newton--Hodge sign $+$;
\item every algebraic class in $C$ that is not numerically trivial has positive square.
\end{enumerate}
\end{theorem}
\lean{AlienHodgeTheory.alien_sign_flip,AlienHodgeTheory.bettiC_neg,AlienHodgeTheory.bettiC_eq}

\begin{proof}
(i) is \cref{prop:split} and $c>0$. (ii) is \cref{lem:cm-det} and \cref{prop:ogus}: the slopes of a potentially Tate
block of weight four are all $2$. (iii) is \cref{prop:cm}.
\end{proof}

The sign of an algebraic class is therefore not the sign of the block in which it lies in the Betti realisation of a
lift. In the Betti realisation, $C_{\mathrm B}$ is a rational Hodge structure of type $(3,1)+(1,3)$, and by
\eqref{eq:hr-sign} it is negative. After reduction modulo an inert prime it becomes supersingular, and the algebraic
classes that it may contain are positive, as $\Hdg$ requires, and as the Newton--Hodge sign of \cref{def:nh-sign}
predicts. The Newton polygon, not the Hodge filtration of the lift, carries the sign.

This is consistent with the general expectation. On a lift $\mathcal X$ over a $q$-adic ring, a class that becomes
algebraic on the special fibre need not lift as a Hodge class; the Hodge structure of the generic fibre and the
algebraic classes of the special fibre are related only through the crystalline realisation, and the comparison of
quadratic forms across this specialisation is the subject of Ancona's work \cite{Ancona2021}. In his Theorem~8.1, for an
orthogonal motive $M$ of rank two over the ring of integers of a $q$-adic field whose Betti form is a polarisation and
whose space of numerical classes on the special fibre has dimension two, the conclusion is that the numerical classes
form a positive definite plane. When the polarisation is negative definite, as for Hodge type $(3,1)+(1,3)$ in weight
four, this is a sign reversal of the same kind, obtained when the whole plane is algebraic.

\subsection{The reversal in weight two}\label{ss:weight-two}
In weight two the reversal is classical, and it helps to see why the Newton polygon is the right guide. Let $Y$ be a K3
surface over $\Fq$ with supersingular reduction, lifted to characteristic zero, as in \cref{ex:k3}. On the lift, the
transcendental lattice contains a plane of Hodge type $(2,0)+(0,2)$ on which the intersection form is positive; after
reduction it is part of the space of algebraic classes, on which the Hodge index theorem forces the form to be negative on
primitive classes. The two rational forms, the transcendental lattice of the lift and the corresponding space of algebraic
classes of the reduction, have the same $\ell$-adic localisations for $\ell\ne p$, and their signatures differ by two; by
\cref{lem:real} they differ at $p$, and the difference is the non-neutrality of the Tate module of the supersingular K3
crystal \cite[Prop.~3.13]{Ogus1979}. The Newton slopes of the reduction are all $1$, which is the Hodge index of the type
$(1,1)$, and the sign of the algebraic classes is the sign of that type.

\Cref{thm:reversal} is the same phenomenon in weight four, for a plane of Hodge type $(3,1)+(1,3)$ that is not part of a
family of algebraic classes in characteristic zero. The weight-two case follows from the Hodge index theorem, which is
available for divisors in every characteristic; in weight four there is no such theorem, and the reversal has to be
proved. In our case the proof is the sign law, with the crystalline symbol supplied by Ogus's theorem applied to the
twist $C(1)$, which has the shape of a K3 crystal of rank two.

\subsection{The mechanism in one case}\label{ss:example}
For $\Hone$ at $q=7$ the reversal can be followed by hand. The block $C_\ell$ is $\form{-c,-c}\otimes\Ql$, the norm form of
$\Q(i)$ scaled by $-c$. Since $-1$ is not a square modulo $7$, a non-neutral binary $\Z_7$-form of the shape of
\cref{prop:ogus} is $\form{7u_2,7u_3}$ with $u_2u_3$ a square, for instance $\form{7,7}$. Suppose an algebraic class has
square $r$. Then $r$ is represented by $\form{-c,-c}$ at every $\ell\ne7$ and by the anisotropic plane at $7$. Take for
illustration $c=1$ and $r=7$: then $\hilb{7}{-1}{7}=\bigl(\frac{-1}{7}\bigr)=-1$, $\hilb{7}{-1}{2}=\hilb{-1}{-1}{2}=-1$, and
the symbols at all other places are trivial, so $r=7$ is locally represented everywhere it has to be, and $r>0$. A
negative value such as $r=-7$ satisfies the condition at $7$, since $\hilb{-7}{-1}{7}=\bigl(\frac{-1}{7}\bigr)=-1$, but
fails at $2$: $-7$ is a square in $\Q_2$, so $\hilb{-7}{-1}{2}=1\ne\hilb{-1}{-1}{2}$. Reciprocity is what forbids every
negative value at once: by the computation in the proof of \cref{prop:cm}, the conditions at the finite places force
$\hilb{r}{-1}{\infty}=1$.
\lean[ss:example]{AlienHodgeNode1.cm_nonvacuous,AlienHodgePrinciples.odd_nonvacuous}

\subsection{Numerical illustrations}\label{ss:numerics}
The following facts about $\Hone$ were found by exact computation (\cref{app:data}) and are not used in the proofs.
They concern the normalisation of the traces of Frobenius given by the finite hypergeometric sums of Beukers, Cohen and
Mellit \cite{BCM2015}, which may differ from the geometric normalisation on $X$ by a quadratic twist; such a twist does
not change which blocks are potentially Tate.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For all $166$ primes $5\le q<1000$ the exact first and second power sums of $\phi$ are those of a decomposition
  $L\oplus C\oplus W$ in which $\phi$ acts on $L$ by $\bigl(\frac{-2}{q}\bigr)$ and on $C$ with characteristic polynomial
  $x^2-\frac{a_q}{q}x+\chi_{-4}(q)$, where $\sum a_nq^n=\eta(4\tau)^6\in S_3(\Gamma_0(16),\chi_{-4})$ is the CM newform of
  weight three and level $16$.
\item In this decomposition $W$ is Tate only at $q=31$, where $\phi|_W$ has characteristic polynomial $(x-1)^2$.
\end{enumerate}
For all three motives, \cref{tab:lines} lists, at the primes computed over $\F_q$, the trace of Frobenius on $W$ and the
square class of the line $L$, $u=d_S(4-t_W^2)$, with $c=1$. In every case $u>0$, as \cref{prop:line} requires: the sign of the
line is fixed by the global data and does not depend on the prime. At the inert primes the plane $C$ is Tate as well, and
its algebraic classes are positive by \cref{prop:cm}, although $C_{\mathrm B}$ is negative definite.

\begin{longtable}{@{}lrrrc@{}}
\caption{The line $L$ at the primes computed over $\F_q$: the trace $t_W$ of $\phi$ on $W$, the squarefree part of $u=d_S(4-t_W^2)$ (with $c=1$), which is positive in every case, and whether $q$ is inert in $K_\Mot$, so that $C$ is Tate.}\label{tab:lines}\\
\toprule $\Mot$ & $q$ & $t_W$ & $u$ & $q$ inert\\\midrule\endfirsthead
\toprule $\Mot$ & $q$ & $t_W$ & $u$ & $q$ inert\\\midrule\endhead
$\Hone$ & $5$ & $34/25$ & $42$ & no\\
 & $7$ & $-30/49$ & $17$ & yes\\
 & $11$ & $-42/121$ & $71$ & yes\\
 & $13$ & $-62/169$ & $138$ & no\\
 & $17$ & $-478/289$ & $33$ & no\\
 & $19$ & $-522/361$ & $311$ & yes\\
 & $23$ & $930/529$ & $497$ & yes\\
 & $29$ & $1282/841$ & $1482$ & no\\
 & $37$ & $2338/1369$ & $282$ & no\\
 & $41$ & $-2462/1681$ & $182$ & no\\
 & $43$ & $-3690/1849$ & $1847$ & yes\\
 & $47$ & $-190/2209$ & $1057$ & yes\\
 & $53$ & $2018/2809$ & $3818$ & no\\
 & $59$ & $-5162/3481$ & $3031$ & yes\\
 & $61$ & $6658/3721$ & $282$ & no\\
 & $67$ & $-2250/4489$ & $2807$ & yes\\
 & $71$ & $6882/5041$ & $4241$ & yes\\
 & $73$ & $-10558/5329$ & $663$ & no\\
 & $79$ & $-318/6241$ & $3041$ & yes\\
 & $83$ & $-13130/6889$ & $7$ & yes\\
 & $89$ & $-15358/7921$ & $39$ & no\\
 & $97$ & $3682/9409$ & $473$ & no\\
$\Sthreethree$ & $7$ & $26/49$ & $31$ & yes\\
 & $13$ & $14/169$ & $11$ & no\\
 & $19$ & $-434/361$ & $1$ & yes\\
 & $31$ & $1850/961$ & $943$ & yes\\
 & $37$ & $1442/1369$ & $2090$ & no\\
 & $43$ & $910/1849$ & $697$ & yes\\
 & $61$ & $6146/3721$ & $6794$ & no\\
 & $67$ & $5134/4489$ & $1$ & yes\\
 & $73$ & $-7522/5329$ & $1010$ & no\\
 & $79$ & $11834/6241$ & $6079$ & yes\\
 & $97$ & $-8002/9409$ & $1490$ & no\\
$\Sthree$ & $7$ & $-34/49$ & $22$ & no\\
 & $13$ & $290/169$ & $314$ & no\\
 & $19$ & $134/361$ & $107$ & no\\
 & $31$ & $-898/961$ & $470$ & no\\
 & $37$ & $2690/1369$ & $2714$ & no\\
 & $43$ & $2726/1849$ & $803$ & no\\
 & $61$ & $-670/3721$ & $3386$ & no\\
 & $67$ & $2630/4489$ & $1451$ & no\\
 & $73$ & $-7294/5329$ & $187$ & no\\
 & $79$ & $-12226/6241$ & $4118$ & no\\
 & $97$ & $-18142/9409$ & $385$ & no\\
\bottomrule
\end{longtable}

The identification of $C$ with the motive of $\eta(4\tau)^6$ agrees with the factorisation of the zeta function at
$t=-1$ recorded by Beukers and Delaygue \cite[\S4]{BeukersDelaygue2022}. They also identify, conjecturally, the factor
of the zeta function belonging to $W$: its trace at $p$ is $\bigl(\frac{-8}{p}\bigr)(\gamma_p^2-2p^2)$, where $\gamma_p$
is the $p$-th coefficient of a newform $g\in S_3(\Gamma_0(256),\chi_{-4})$ \cite[Conj.~1.4 and \S4]{BeukersDelaygue2022}.
The shape of this formula suggests that $S$ is related to a twist of the symmetric square of the motive of $g$; that
$W$ is not of CM type is part of the proof of \cref{thm:density}. We return to this in \cref{ss:abelian-type}.

\section{Supersingular blocks of K3 type}\label{sec:k3type}

The plane $C$ of \cref{thm:A} is the simplest case of a general situation: a summand of K3 type of a motive with a Betti
lift becomes supersingular at a prime, and its Betti signature differs from the signature that the Hodge-type conjecture
predicts for algebraic classes. This section shows that Ogus's theorem and reciprocity always predict the reversal modulo
four, and decide it in rank at most three, provided the Tate conjecture holds for the block.

\subsection{The setting}\label{ss:k3type-setting}
Let $M$ be a motive of weight $2m$, with $m$ even, over a number field, realised in the cohomology of a smooth projective
variety, with a
Betti lift $V_{\mathrm B}$ that is a polarised Hodge structure of \emph{K3 type}: of Hodge type
$(m+1,m-1)+(m,m)^{\oplus(n-2)}+(m-1,m+1)$, with $h^{m+1,m-1}=1$ and rank $n\ge2$. As $m$ is even, the form of the Hodge-type conjecture is
$Q=(-1)^m\langle\,,\rangle=\langle\,,\rangle$, and by \eqref{eq:hr-sign} $V_{\mathrm B}$ has signature $(n-2,2)$ for it. (For $m$ odd the
same argument applies to $-\langle\,,\rangle$ after the corresponding change of Ogus's invariants; we do not need it.) Let $p$ be a prime of good reduction for $M$, with $p>2$, at which
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=3em]
\item a lattice $\Lambda\subset V_{\mathrm B}$ preserved by the integral structure is unimodular for $Q$ at $p$;
\item the reduction of $M$ is supersingular, and the crystalline realisation $H$ of the reduction, with $\Phi=p^{-(m-1)}F$,
  is a K3 crystal of rank $n$ in the sense of Ogus \cite[Def.~3.1]{Ogus1979}.
\end{enumerate}
Condition (K2) holds for the reduction of a smooth projective model with torsion-free crystalline cohomology and
degenerate Hodge spectral sequence, by Mazur's theorem, as in the proof of \cref{prop:ogus}. The block is then potentially
Tate, and its $\ell$-adic realisations are $\Lambda\otimes\Ql$, by smooth proper base change.

\subsection{The reversal modulo four}\label{ss:k3type-mod4}

\begin{theorem}\label{thm:k3type}
In the setting of \cref{ss:k3type-setting}, suppose that the space $Z$ of numerical classes in the reduction of $M$ spans
the Tate spaces, that is, $Z\otimes\Ql\simeq M_\ell$ for $\ell\ne p$ and $Z\otimes\Q_p\simeq T_H\otimes\Q_p$. Then the form $Q$ on $Z$
has positive discriminant and Hasse invariant $1$ at the real place, so that its number of negative entries is
$s_-(Z)\equiv0\pmod4$. If $n\le3$, $Q$ is positive definite on $Z$.
\end{theorem}

\begin{proof}
For $\ell\ne p$, $Z\otimes\Ql\simeq\Lambda\otimes\Ql$, so $\ve_\ell(Z)=\ve_\ell(V_{\mathrm B})$ and $d(Z)\equiv d(V_{\mathrm B})$ in $\Ql^\times/\Ql^{\times2}$. A
rational number that is a square in $\Ql$ for all $\ell\ne p$ is a square (\cref{lem:square-class} and its proof), so
$d(Z)\equiv d(V_{\mathrm B})$ in $\Q^\times/\Q^{\times2}$; as $V_{\mathrm B}$ has two negative entries, $d(Z)>0$. By (K1), $\ve_p(V_{\mathrm B})=1$, and
by reciprocity for $V_{\mathrm B}$,
\[
  \prod_{\ell\ne p}\ve_\ell(V_{\mathrm B})=\ve_\infty(V_{\mathrm B})\,\ve_p(V_{\mathrm B})=(-1)^{2\cdot1/2}=-1.
\]
By (K2) and Ogus's theorem \cite[Prop.~3.13]{Ogus1979}, $\ve_p(Z)=\ve_p(T_H\otimes\Q_p)=-1$. Reciprocity for $Z$ then gives
$\ve_\infty(Z)=\ve_p(Z)\prod_{\ell\ne p}\ve_\ell(Z)=(-1)(-1)=1$. By \cref{lem:real}, $s_-(Z)$ is even because $d(Z)>0$, and
$s_-(Z)(s_-(Z)-1)/2$ is even because $\ve_\infty(Z)=1$; together, $s_-(Z)\equiv0\pmod4$. If $n\le3$ this forces $s_-(Z)=0$.
\end{proof}
\lean{GaiMua.Base.ModFour.local_data_mod4,GaiMua.Base.ModFour.window_definite}

The Betti form has $s_-=2$, and the theorem says that the algebraic classes have $s_-\equiv0\pmod4$: the signature of the
algebraic classes is never the Betti signature, and it agrees modulo four with the signature that the Hodge-type
conjecture predicts. This is the modulo-four statement of Ancona and Marmora \cite{AnconaMarmora2025} for this class of
blocks, obtained here without a CM lift, with the invariant at $p$ supplied by Ogus. For $n=2$ it is the conclusion of
\cref{prop:cm} under the additional hypothesis that both Tate classes are algebraic; \cref{prop:cm} does not need it.

\subsection{Without the Tate conjecture}\label{ss:k3type-without}
Without the hypothesis that $Z$ spans the Tate spaces, the argument of \cref{prop:cm} extends to the following statement,
whose proof is the same.

\begin{proposition}\label{prop:k3type-class}
In the setting of \cref{ss:k3type-setting}, suppose $n=2$, $V_{\mathrm B}\simeq\form{a,b}$ with $a,b<0$ and $p\nmid ab$, and $-ab$ not a
square modulo $p$, that is, $p$ inert in the CM field $\Q(\sqrt{-ab})$ of $V_{\mathrm B}$. Then every algebraic class of the
reduction that is not numerically trivial has positive square.
\end{proposition}

\begin{proof}
Ogus's normal form gives $T_H\simeq\form{pu_2,pu_3}$ with $-u_2u_3$ a nonsquare unit, so $u_2u_3\equiv ab$ in $\Q_p^\times/\Q_p^{\times2}$. For an
algebraic class of square $r$, \cref{lem:binary-rep} at $p$ gives $\hilb{r}{-ab}{p}=\hilb{r}{-p^2u_2u_3}{p}=\ve_p(T_H)=-1$, and at
$\ell\ne p$ it gives $\hilb{r}{-ab}{\ell}=\hilb{a}{b}{\ell}$. The sign law (\cref{cor:odd-even}) concludes.
\end{proof}

For $n=3$ the same argument would need two algebraic classes, or one class and the square class of its complement; we do
not know how to obtain the latter in general. In the motives of \cref{part:summit} the line $L$ provides it, but $L$ lies
in the definite part $S$, not in a block of K3 type.

\section{A complete example}\label{sec:example}

We follow the motive $\Hone$ at the primes $5$ and $7$ through every notion of the paper, and then the motives
$\Sthreethree$ and $\Sthree$ at their first split and inert primes. All numbers are exact; they are
computed in the normalisation of Beukers, Cohen and Mellit (\cref{app:data}), with $c=1$.

\subsection{The Betti lift}\label{ss:ex-betti}
By \cref{prop:split}, the Betti realisation splits as $S_{\mathrm B}\oplus C_{\mathrm B}$, with Gram matrices
\[
  \begin{pmatrix}3&0&-10\\0&16&0\\-10&0&76\end{pmatrix}\quad\text{and}\quad\diag(-4,-64).
\]
Diagonalising, $S_{\mathrm B}\simeq\form{3,16,\frac{128}3}\simeq\form{3,1,6}$ and $C_{\mathrm B}\simeq\form{-1,-1}$ up to squares, so
that
\[
  V_{\mathrm B}\simeq\form{3,1,6,-1,-1},\qquad d(V_{\mathrm B})\equiv2,\qquad \text{signature }(3,2).
\]
Its Hasse invariant at $\infty$ is $\hilb{-1}{-1}{\infty}=-1$; at every odd prime $\ell\ne3$ all entries are units and $\ve_\ell(V_{\mathrm B})=1$.

\subsection{The prime \texorpdfstring{$5$}{5}}\label{ss:ex-5}
The characteristic polynomial of the normalised Frobenius on the summand is
\[
  x^5+\tfrac{21}{25}x^4+\tfrac{26}{125}x^3+\tfrac{26}{125}x^2+\tfrac{21}{25}x+1
  =(x+1)\Bigl(x^2+\tfrac65x+1\Bigr)\Bigl(x^2-\tfrac{34}{25}x+1\Bigr).
\]
The factor $x+1$ is the line $L$, with eigenvalue $\bigl(\frac{-2}5\bigr)=-1$. The factor $x^2+\frac65x+1$ is the plane $C$: its trace
$-\frac65=\frac{a_5}5$ with $a_5=-6$ the fifth coefficient of $\eta(4\tau)^6$; its roots have $5$-adic valuations $\pm1$, so its Newton
slopes are $1$ and $3$, and its Newton--Hodge type is the Hodge type $(3,1)+(1,3)$, as \cref{prop:cm-plane} predicts at a prime
split in $\Q(i)$. The factor $x^2-\frac{34}{25}x+1$ is the transcendental plane $W$, of slopes $0$ and $4$. The Tate part is $L$
alone, and by \cref{prop:line} an algebraic class on it has square in $u\,\Q^{\times2}$ with
\[
  u=d_S(4-t_W^2)=2048\cdot\tfrac{1344}{625}\equiv42.
\]
So the Hodge-type conjecture holds for the summand at $5$, whatever the Tate conjecture says. The blocks $C$ and $W$ are not
Tate; \AHCI{}(a) predicts for each of them a reciprocity law for its hermitian classes (\cref{prop:ahc1-binary}), which is
open (\cref{ss:prediction}).

\subsection{The prime \texorpdfstring{$7$}{7}}\label{ss:ex-7}
At $q=7$, inert in $\Q(i)$,
\[
  x^5+\tfrac{79}{49}x^4+\tfrac{30}{49}x^3-\tfrac{30}{49}x^2-\tfrac{79}{49}x-1=(x+1)(x-1)(x+1)\Bigl(x^2+\tfrac{30}{49}x+1\Bigr).
\]
The line $L$ has eigenvalue $\bigl(\frac{-2}7\bigr)=-1$; the plane $C$ has eigenvalues $\pm1$, a reflection, as \cref{lem:cm-det}
predicts; $W$ has trace $-\frac{30}{49}$ and slopes $0$ and $4$. The Tate part $A=L\oplus C$ has rank three: this is a wall.

\emph{Without the involution.} The Tate part does not split under Frobenius, and the local data of $A$ are not determined
by the Betti lift alone. In the notation of \cref{ss:wall-equivalence}, $\Delta=t_W^2-4=-\frac{8704}{2401}$, so $-\Delta\equiv34$ and the
rational model of $W$ is $N^0=\form{1,34}$, positive, with $s_N=1$. Then $d_A=d(V_{\mathrm B})/d(N^0)\equiv2\cdot34\equiv17$, and
\[
  \kappa_\infty=\ve_\infty(V_{\mathrm B})\,\ve_\infty(N^0)\,\hilb{17}{34}{\infty}=-1,\qquad
  \kappa_7=\ve_7(V_{\mathrm B})\,\ve_7(N^0)\,\hilb{17}{34}{7}=1,
\]
the latter because all the numbers involved are units at $7$. With the crystalline invariant $\ve_7(A)=-1$ (\cref{prop:ogus} and
the computation in the proof of \cref{cor:ten-walls}), the alien parity \eqref{eq:alien-parity} reads $(-1)(-1)(1)(1)=1$ and
holds. By \cref{thm:general-wall}, an algebraic class in the plane $V^+$ of $A$ is positive if and only if
$\prod_{\ell\ne7}\eta_\ell=1$, the Alien Hodge condition for $W$. This is where the theory stood before the Levelt splitting:
an equivalence, with neither side known.

\emph{With the involution.} The Levelt involution splits $A$ as $L\oplus C$, with global local data on each piece. On $L$ the
square class is $u=2048\cdot\frac{8704}{2401}\equiv17$, positive. On $C$ the $\ell$-adic forms are those of $\form{-1,-1}$ and the
crystalline Tate module is $\form{7u_2,7u_3}$ with $-u_2u_3$ a nonsquare modulo $7$; the sign law gives, for an algebraic class of
square $r$, $\hilb{r}{-1}{7}=-1$, $\hilb{r}{-1}{2}=\hilb{-1}{-1}{2}=-1$ and $\hilb{r}{-1}{\ell}=1$ elsewhere, hence $\hilb{r}{-1}{\infty}=1$
and $r>0$. The form on algebraic classes is positive definite, although the Betti form on $C_{\mathrm B}$ is negative.
Reading the wall equivalence backwards (\cref{cor:ten-walls}), $\prod_{\ell\ne7}\eta_\ell=1$: the transcendental block $W$ at $7$
satisfies the Alien Hodge condition, a statement about the hermitian classes of $W$ at the finitely many primes where they
can be nontrivial, among them $2$, $3$ and $17$, which we do not know how to verify directly.

\subsection{The motive \texorpdfstring{$\Sthreethree$}{S33}}\label{ss:ex-s33}
For $\Sthreethree$ the Gram matrix of $S_{\mathrm B}$ has the leading minors $4$, $72$ and $648$. Hence
$S_{\mathrm B}\simeq\form{4,18,9}$, which is $\form{1,2,1}$ up to squares, and $d_S\equiv2$; the plane $C_{\mathrm B}$ is $\form{-2,-18}\simeq\form{-2,-2}$, of discriminant $36\equiv1$, with $K=\Q(i)$. Thus
$V_{\mathrm B}\simeq\form{1,2,1,-2,-2}$, of signature $(3,2)$ and discriminant $8\equiv2$.

\emph{The split prime $13$.} The characteristic polynomial of $\phi$ is
\[
  (x+1)\Bigl(x^2+\tfrac{10}{13}x+1\Bigr)\Bigl(x^2-\tfrac{14}{169}x+1\Bigr).
\]
The line $L$ has eigenvalue $-1$. The plane $C$ has trace $-\frac{10}{13}$, of $13$-adic valuation $-1$, so its slopes are $1$
and $3$; it is a rotation, as \cref{lem:cm-det} requires at a prime split in $\Q(i)$. The plane $W$ has
$t_W=\frac{14}{169}$, of valuation $-2$, slopes $0$ and $4$. Here $4-t_W^2=\frac{114048}{28561}$ with $114048=2^7\cdot3^4\cdot11$,
so $u=d_S(4-t_W^2)\equiv2\cdot22\equiv11$: algebraic classes on the Tate line have squares in $11\Q^{\times2}$.

\emph{The inert prime $7$.} The characteristic polynomial is
\[
  (x-1)(x+1)^2\Bigl(x^2-\tfrac{26}{49}x+1\Bigr).
\]
The plane $C$ is a reflection, with eigenvalues $1$ and $-1$, and the line has eigenvalue $-1$; the Tate part $L\oplus C$
has rank three. On $L$, $4-t_W^2=\frac{8928}{2401}$ with $8928=2^5\cdot3^2\cdot31$, so $u\equiv2\cdot62\equiv31$. On $C$, with $c=1$,
an algebraic class of square $r$ satisfies $\hilb{r}{-36}{\ell}=\hilb{-2}{-18}{\ell}$ at $\ell\ne7$. As $-36\equiv-1$ and
$\hilb{-2}{-18}{\ell}=\hilb{-2}{-2}{\ell}=\hilb{-2}{-1}{\ell}$, which is $-1$ at $\ell=2$ and $1$ at every odd $\ell$, the conditions read
$\hilb{r}{-1}{2}=-1$ and $\hilb{r}{-1}{\ell}=1$ at the odd $\ell\ne7$; and $\hilb{r}{-1}{7}=-1$ by \cref{prop:ogus}, $-1$ being a
nonsquare modulo $7$. Reciprocity gives $\hilb{r}{-1}{\infty}=1$, so $r>0$.

Without the involution, the wall would be treated as in \cref{ss:ex-7}. The rational model of $W$ is
$N^0=\form{1,-\Delta}\simeq\form{1,62}$, since $-\Delta=4-t_W^2\equiv62$; then $d_A\equiv2\cdot62\equiv31$,
$\kappa_\infty=\ve_\infty(V_{\mathrm B})=\hilb{-2}{-2}{\infty}=-1$, and $\kappa_7=1$, all the numbers involved being units at $7$.
With $\ve_7(A)=-1$ the alien parity \eqref{eq:alien-parity} holds, and the wall equivalence applies; the Levelt splitting
resolves the wall, and, as for $\Hone$, the positivity transfers back to the Alien Hodge condition for $W$ at~$7$.

\emph{The inert prime $11$.} Here $11\not\equiv1\pmod 6$ and the traces are computed over $\F_{121}$ (\cref{app:data}): the
characteristic polynomial of $\phi^2$ is $(x-1)^3\bigl(x^2-\frac{21794}{14641}x+1\bigr)$. The trace of $\phi^2$ on $W$ is
$t_W^2-2$, so $t_W^2=\frac{21794}{14641}+2=\bigl(\frac{226}{121}\bigr)^2$ and $t_W=\pm\frac{226}{121}$. The sign is not determined by
$\phi^2$, and it is not needed: the square class of the line depends only on $t_W^2$, and
$4-t_W^2=\frac{7488}{14641}$ with $7488=2^6\cdot3^2\cdot13$ gives $u\equiv2\cdot13=26$. The plane $C$ is a reflection
(\cref{lem:cm-det}), so $\phi^2$ is the identity on it, in accordance with the factor $(x-1)^3$.

\subsection{The motive \texorpdfstring{$\Sthree$}{S3}}\label{ss:ex-s3}
For $\Sthree$ the leading minors of the Gram matrix of $S_{\mathrm B}$ are $5,120,3456$, so $S_{\mathrm B}\simeq\form{5,24,\frac{144}5}$ and
$d_S=3456=2^7\cdot3^3\equiv6$; the plane $C_{\mathrm B}$ is $\form{-4,-48}\simeq\form{-1,-3}$, of discriminant $192\equiv3$, with
$K=\Q(\sqrt{-3})$. A prime $q\ge5$ is inert in $K$ if and only if $q\equiv2\pmod3$, and then $q\not\equiv1\pmod6$, so at the
inert primes the traces are always computed through $\phi^2$.

\emph{The split prime $7$.} The characteristic polynomial of $\phi$ is
\[
  (x-1)\Bigl(x^2-\tfrac27x+1\Bigr)\Bigl(x^2+\tfrac{34}{49}x+1\Bigr).
\]
The line has eigenvalue $+1$; the plane $C$ has trace $\frac27$ and slopes $1$ and $3$; the plane $W$ has $t_W=-\frac{34}{49}$, and
$4-t_W^2=\frac{8448}{2401}$ with $8448=2^8\cdot3\cdot11$, so $u\equiv6\cdot33\equiv22$.

\emph{The split prime $13$.} The characteristic polynomial is
$(x+1)\bigl(x^2+\frac{22}{13}x+1\bigr)\bigl(x^2-\frac{290}{169}x+1\bigr)$; here $4-t_W^2=\frac{30144}{28561}$ with
$30144=2^6\cdot3\cdot157$, and $u\equiv6\cdot471\equiv314$.

\emph{The inert prime $11$.} The characteristic polynomial of $\phi^2$ is $(x-1)^3\bigl(x^2-\frac{23618}{14641}x+1\bigr)$, so
$t_W^2=\bigl(\frac{230}{121}\bigr)^2$, $4-t_W^2=\frac{5664}{14641}$ with $5664=2^5\cdot3\cdot59$, and $u\equiv6\cdot354\equiv59$. On
the plane $C$, an algebraic class of square $r$ satisfies $\hilb{r}{-3}{\ell}=\hilb{-1}{-3}{\ell}$ at $\ell\ne11$, since $-192\equiv-3$;
the right-hand side is $1$ at $\ell=2$, by \eqref{eq:hilbert-two} and $-3\equiv1\pmod4$, and
$-1$ at $\ell=3$, where $\hilb{-1}{-3}{3}=\hilb{-1}{3}{3}=\bigl(\frac{-1}{3}\bigr)$. At $11$, $-3$ is not a square, and
\cref{prop:ogus} gives $\hilb{r}{-3}{11}=-1$. Reciprocity gives $\hilb{r}{-3}{\infty}=(-1)(-1)=1$, so $r>0$. The value $r=11$
satisfies all the conditions (\cref{ss:cert-local}).

\subsection{What the example shows}\label{ss:ex-shows}
At the split prime $5$ the Hodge-type conjecture on the summand reduces to a square-class computation on a line. At the
inert prime $7$ it involves a wall of rank three, which the local data alone do not decide, and which the involution
splits into a line and a CM plane. On the plane the sign of algebraic classes is the Newton--Hodge sign, opposite to the
Betti sign. The positivity, once proved, gives information about the transcendental block, through reciprocity. All
four phenomena (the line, the reversal, the wall equivalence, and the information transferred to $W$) are visible at one
prime of one motive.

\section{Comparison with known results}\label{sec:comparison}

\subsection{The rank-two theorem of Ancona}\label{ss:ancona}
The closest known result is Theorem~8.1 of \cite{Ancona2021}, recalled in \cref{ss:frontier-arithmetic}. Applied to the
block $C$, it would require $C$ to be the realisation of a relative Chow motive over the ring of integers of a $q$-adic
field, with a quadratic form, and the space of numerical classes of $C$ on the special fibre to have dimension two. The
first condition holds under \cref{hyp:geometric}, since $C$ is cut out by the algebraic projector
$\frac12(e-e\sigma e)$ from a smooth projective model. The second condition says that both Tate classes of $C$ are
algebraic, which is the Tate conjecture for $C$. When it holds, Ancona's theorem and \cref{prop:cm} give the same
conclusion. \Cref{prop:cm} is proved one class at a time, by the sign law; it applies when the numerical classes of $C$
span a line, and it applies without knowing their dimension at all. In this sense the rank-two part of \cref{thm:A}
extends Ancona's theorem from $\dim V_Z=2$ to $\dim V_Z\le2$ for these motives, by a different route: Ancona computes
the $q$-adic periods of a lift through $p$-adic Hodge theory, whereas \cref{prop:ogus} reads the $q$-adic invariant from
the crystalline Tate module of the special fibre.

\subsection{CM lifts, K3 surfaces and Fermat varieties}\label{ss:other-methods}
Ancona and Marmora \cite{AnconaMarmora2025} determine the discriminant and the Hilbert symbol of the intersection form for
varieties with a CM lifting; this gives the signature modulo four. In the language of \cref{lem:real}, their theorem
computes the finite invariants of the space of algebraic classes, and \cref{thm:decide} turns such a computation into
positivity whenever the space has rank at most three. Our motives have no CM lift: the part $S$ is not of CM type, by
the proof of \cref{thm:density}. Ito, Ito and Koshikawa \cite{ItoItoKoshikawa2025} treat self-products of K3 surfaces,
using CM liftings and the Kuga--Satake construction; Harashita \cite{Harashita2026} treats Hermitian varieties, whose
middle cohomology is spanned by linear subspaces. The motives \eqref{eq:worlds} are not Fermat or Jacobi-sum motives:
their transcendental part $W$ is not of CM type.

\subsection{The question of abelian type}\label{ss:abelian-type}
The definite part $S_{\mathrm B}$, twisted by $\Q(1)$, is a rational Hodge structure of K3 type of rank three. By the
Kuga--Satake construction it embeds, as a Hodge structure, into the endomorphisms of the cohomology of an abelian
surface with quaternionic multiplication. If this embedding were induced by an algebraic correspondence between $X$ and
an abelian variety, compatible with the intersection forms, then $\Hdg$ for the summand $S$ could in principle be
reduced to Ancona's theorem for abelian fourfolds or to its extensions. No such correspondence is known. The
conjectural relation of $S$ with the symmetric square of a weight-three newform of level $256$ (\cref{ss:numerics})
points in a different direction: if it were realised by a correspondence with the square of an elliptic modular surface,
the problem for $S$ would become $\Hdg$ for the square of a surface whose transcendental part is not of CM type and which
is not a K3 surface, and this is not known either. We know no reduction of $\Hdg$ for the summand $\Mot$ of $X$ to a case
settled before. Since our arguments do not need one, we do not pursue this.

\subsection{The Tate conjecture and rational Tate classes}\label{ss:milne}
Over the algebraic closure of a finite field, the Hodge-type conjecture for all varieties follows from the full Tate
conjecture, by an argument of Milne through the motives of abelian varieties \cite[3.22]{Milne2016}; for abelian varieties it follows from the Hodge conjecture for complex abelian varieties of CM type
\cite{Milne2002}. His theory of rational Tate classes \cite{Milne2009b} constructs, for abelian varieties over finite fields
and assuming only the Hodge conjecture for CM abelian varieties, a $\Q$-structure on the spaces of Tate classes that is
compatible with the theories over all fields and that would contain the algebraic classes. Part (b) of \AHCI{} is a
conjecture of the same shape for arbitrary motives, and part (a) asks for $\Q$-structures, with the right signatures, on the
blocks that are not potentially Tate as well. For the three motives of \cref{part:summit} our argument proves the
positivity without constructing such a structure on the whole Tate part; for the plane $C$ it then produces one
(\cref{thm:ahc1-case}).

\subsection{The Hodge conjecture}\label{ss:hodge-conj}
The Tate part of the motives \eqref{eq:worlds} at an inert prime is the reduction of a part of the Betti realisation that
is not of Hodge type $(2,2)$: the plane $C_{\mathrm B}$ is of type $(3,1)+(1,3)$. The algebraic classes in $C$ therefore do not lift
to algebraic classes in characteristic zero, even as Hodge classes, and no argument through the Hodge conjecture on a lift
can reach them; they are exotic in the sense of Ancona \cite{Ancona2021}, Tate classes of the reduction that are not
reductions of Hodge classes. The line $L$ is different: the eigenvalue of Frobenius on it is
$\bigl(\frac{-2}{q}\bigr)$ in the normalisation of \cref{app:data}, a quadratic character, which is what one expects if $L$
is the reduction of a Hodge class of $S_{\mathrm B}$ defined over $\Q(\sqrt{-2})$. We do not use this, and the argument of
\cref{prop:line} does not depend on it.

\subsection{What is new}\label{ss:new}
The following statements are, to our knowledge and within the literature searched for \cref{sec:frontier}, not
previously in the literature.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item The Levelt splitting of \cref{prop:split}: at the fixed point of the inversion symmetry, an algebraic involution
  splits a wall of rank three of a hypergeometric motive into a line and a CM plane whose local invariants are global, so
  that the line is decided by its square class and the plane by the sign law.
\item \Cref{thm:A}: the numerical Hodge-type conjecture for the summand of three hypergeometric motives of Hodge type
  $(1,1,1,1,1)$ that are not of CM type and are not known to be reached from abelian varieties or K3 surfaces by an
  algebraic correspondence, at all primes outside a finite set and a set of density zero, without the Tate conjecture
  and without a CM lift, under \cref{hyp:geometric}.
\item The location of the walls of these motives at the primes inert in the CM field of the plane $C$
  (\cref{lem:cm-det}), and the sign reversal of \cref{thm:reversal} as a phenomenon in which the sign of algebraic
  classes is the Newton--Hodge sign.
\item The framework of Alien Hodge Motives and its principles: the Tate-free criterion and the wall equivalence of
  \cref{sec:walls}, the sign law in rank two and the decidability dichotomy of \cref{sec:principles}, and the one-bit
  reduction of rank-four walls.
\end{enumerate}
Item (2) rests on \cref{hyp:geometric}; for $\Hone$ its part (H2) is explicit, and for $\Sthreethree$ and $\Sthree$ it is
assumed.

\section{The frontier in rank seven}\label{sec:rank7}

\subsection{The four motives}\label{ss:rank7-worlds}
By \cref{prop:scan} there are four symmetric hypergeometric data of rank seven and weight four, up to the exchange of
$\alpha$ and $\beta$. \Cref{tab:rank7} lists them in the normalisation of the scan, with the Levelt splitting
$M_{\mathrm B}=S_{\mathrm B}\oplus R_{\mathrm B}$ of the Betti realisation into eigenspaces of ranks three and four, given by
diagonal representatives of the invariant form.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cll@{}}
\toprule
& parameters $\alpha$; $\beta$ & Hodge numbers\\\midrule
0 & $0^5,1/3,2/3$;\ \ $1/6,(1/2)^5,5/6$ & $(2,1,1,1,2)$\\
1 & $0^3,1/10,3/10,7/10,9/10$;\ \ $1/5,2/5,(1/2)^3,3/5,4/5$ & $(2,1,1,1,2)$\\
2 & $0,(1/3)^3,(2/3)^3$;\ \ $(1/6)^3,1/2,(5/6)^3$ & $(1,1,3,1,1)$\\
3 & $0,1/10,1/6,3/10,7/10,5/6,9/10$;\ \ $1/5,1/3,2/5,1/2,3/5,2/3,4/5$ &
  $(2,1,1,1,2)$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}clllc@{}}
\toprule
& $S_{\mathrm B}$ & $R_{\mathrm B}$ & signature of $R_{\mathrm B}$ & $F_R$\\\midrule
0 & $\form{85,17,85}$ & $\form{1,51,-2,-51}$ & $(2,2)$ & $\Q(\sqrt2)$\\
1 & $\form{7,7,7}$ & $\form{1,42,-1,-105}$ & $(2,2)$ & $\Q(\sqrt{10})$\\
2 & $\form{1,-1,-2}$ & $\form{1,3,1,6}$ & $(4,0)$ & $\Q(\sqrt2)$\\
3 & $\form{34,510,510}$ & $\form{1,255,-30,-255}$ & $(2,2)$ & $\Q(\sqrt{30})$\\
\bottomrule
\end{tabular}
\caption{The symmetric hypergeometric motives of rank seven and weight four, their Levelt splitting, and the discriminant
field $F_R=\Q(\sqrt{d(R_{\mathrm B})})$ of the rank-four block.}\label{tab:rank7}
\end{table}

The Levelt involution exists in all four cases, and its two eigenspaces are orthogonal. In contrast with rank five, the
blocks are not both definite. For data $0$, $1$, $3$, of Hodge type $(2,1,1,1,2)$ and Betti signature $(5,2)$, the block
$S_{\mathrm B}$ is positive definite and $R_{\mathrm B}$ has signature $(2,2)$; for datum $2$, of Hodge type $(1,1,3,1,1)$,
$R_{\mathrm B}$ is positive definite and $S_{\mathrm B}$ has signature $(1,2)$. The argument of \cref{sec:proof} applies to
pieces of rank at most three with known invariants, and the block $R$ of rank four is not of this kind: its finite
invariants do not determine its signature (\cref{prop:blind}), and its Hasse invariants as a sum of Frobenius blocks are
not global.

\subsection{The discriminant field and the walls}\label{ss:rank7-walls}
At a good prime $q$, let $\lambda_S=\det(\phi|S_\ell)$, the eigenvalue of $\phi$ on the Tate line of $S$. The determinant of
$\phi$ on the whole motive is $\lambda_S\det(\phi|R_\ell)$, and it is the sign of the functional equation. By
\cref{lem:antipalindromic}, when $\det(\phi|R_\ell)=-1$ the block $R$ contains two potentially Tate lines $L_+$ and $L_-$,
and the Tate part of the motive is $L_S\oplus L_+\oplus L_-$, a wall of rank three.

\begin{observation}\label{obs:rank7}
For each of the four data, the exact characteristic polynomials of Frobenius at the primes listed in \cref{app:data}
are consistent with
\[
  \det(\phi|R_\ell)=\chi_{F_R}(q),
\]
the quadratic character of the discriminant field. More precisely: at every computed prime with $\chi_{F_R}(q)=1$ the
Tate multiplicity of the motive is one, which forces $\det(\phi|R_\ell)=1$; at every computed prime with $\chi_{F_R}(q)=-1$
the Tate multiplicity is three and the three eigenvalues $\pm1$ are not all equal, which is consistent with
$\det(\phi|R_\ell)=-1$ but does not determine it, since the eigenvalues $\pm1$ cannot be attributed to $S$ and $R$ from
the characteristic polynomial alone.
\end{observation}

The primes in question are, for data $0$ to $3$: $13$, $6$, $12$ and $2$ primes at which the sign of the functional
equation is determined by the computed power sums, of which $6$, $3$, $5$ and $0$ have $\chi_{F_R}(q)=1$ (\cref{tab:rank7-data}).
For datum $3$ the two computed primes $q=31$ and $q=61$ both have $\chi_{F_R}(q)=-1$; at $q=31$ the eigenvalues $\pm1$ are
$1,-1,-1$, and the observation holds there only if $\lambda_S=-1$. Principle~8 in rank four is therefore an observation and
not a theorem. Saito's theorem \cite{Saito1994} concerns the determinant on the whole middle cohomology of a variety,
with the de Rham discriminant; it does not apply blockwise to a summand cut out by a correspondence, and the Betti
discriminant of a block need not agree with the de Rham one.

\subsection{One bit}\label{ss:rank7-bit}
At a prime where $\det(\phi|R_\ell)=-1$, write $R_\ell=L_+\oplus L_-\oplus U$ with $U$ a binary non-Tate block. Since $R_{\mathrm
B}$ has positive determinant in all four cases, \cref{prop:same-sign} applies: algebraic classes on $L_+$ and $L_-$ have
the same sign. The line $L_S$ is decided by \cref{prop:line}, which only uses that $S_{\mathrm B}$ is definite; this holds for
data $0$, $1$, $3$. At such a prime, therefore, the Tate part is decided up to one sign, the common sign of the algebraic classes on
$L_+$ and $L_-$, and by \cref{thm:anchor} one algebraic class of known sign on $L_+\oplus L_-$ would decide it. Without such a
class, the finite local data are blind (\cref{prop:blind}).

An anchor could come from a cycle on the special fibre that lifts to characteristic zero as an algebraic cycle, whose
sign is then fixed by the Hodge--Riemann relations on the lift, or from a correspondence with a motive whose Tate part is
already decided. When $R$ has real multiplication by a real quadratic field $F$, the two lines would be the traces of one
$F$-line and the missing sign would be the sign at one real place of $F$ (\cref{lem:trace-form}). The exact computations
show that $R$ does not have real multiplication by a fixed field: the discriminant of the quadratic factor of the trace
polynomial on $R$ varies with~$q$. The relevant quadratic field is the discriminant field $F_R$, which governs the
determinant and not a multiplication.

\subsection{An example}\label{ss:rank7-example}
Take datum $0$ of \cref{tab:rank7} at $q=13$, where $\chi_{F_R}(13)=\bigl(\frac{2}{13}\bigr)=-1$. The exact characteristic polynomial
of the normalised Frobenius on the fibre at $t=-1$ is
\[
  (x-1)^2(x+1)\Bigl(x^2+\tfrac{6}{13}x+1\Bigr)\Bigl(x^2+\tfrac{334}{169}x+1\Bigr).
\]
The factor $U$ with trace $-\frac6{13}$, of $13$-adic valuation $-1$, has Newton slopes $1$ and $3$; the factor $W$ with trace
$-\frac{334}{169}$ has slopes $0$ and $4$. Each of $S$ and $R$ contains one of them: $S$ has rank three, and its Tate part
has rank at most one at a prime where its transcendental plane is not potentially Tate, while $R$ has rank four and its
Tate part has even rank. Mazur's inequality on each summand, with the Hodge polygons $(0,2,4)$ for $S$ and $(0,1,3,4)$ for
$R$, allows both attributions, $W\subset S$ and $U\subset R$, or $U\subset S$ and $W\subset R$, and the characteristic
polynomial does not decide between them. Nor does it decide how the eigenvalues $1,1,-1$ are distributed: either
$\lambda_S=1$ and the Tate plane $\Tate(R)$ is $L_+\oplus L_-$, which is the prediction $\det(\phi|R_\ell)=\chi_{F_R}(13)=-1$; or
$\lambda_S=-1$ and $\phi=1$ on $\Tate(R)$. This is why \cref{obs:rank7} is an observation.

Two conclusions hold in every case. First, the line $L_S$ of $S$ is decided: $S_{\mathrm B}\simeq\form{85,17,85}$ is positive
definite with $d_S\equiv17$, and the complement of $L_S$ in $S_\ell$ is a non-Tate binary block, so \cref{prop:line} applies
and the square class of an algebraic class on $L_S$ is $17(4-t^2)$, with $t$ the trace of that block. As
$4-t_W^2=\frac{2^7\cdot3\cdot7}{13^4}$ and $4-t_U^2=\frac{2^7\cdot5}{13^2}$, this is $17\cdot42\equiv714$ or $17\cdot10=170$, positive in
both cases. Second, if $\Tate(R)=L_+\oplus L_-$, its square class is $d(R_{\mathrm B})$ times that of the non-Tate block of $R$,
namely $2\cdot10\equiv5$ or $2\cdot42\equiv21$, positive in both cases, so by \cref{prop:same-sign} algebraic classes on $L_+$
and $L_-$ have the same sign. Nothing in the local data at $\ell\ne13$ fixes that sign: $\Tate(R)$ is cut out of $R_\ell$ by
Frobenius, not by a correspondence over $\Q$, and its Hasse invariants depend on the unknown hermitian class of the
non-Tate block of $R_\ell$. This is the one bit of \cref{ss:rank7-bit}, at one prime.

\subsection{The four data one by one}\label{ss:rank7-each}
For the three data of Hodge type $(2,1,1,1,2)$ the Betti realisation has signature $(5,2)$: by \eqref{eq:hr-sign} the
types $(4,0)+(0,4)$ contribute four positive directions, $(3,1)+(1,3)$ two negative ones, and $(2,2)$ one positive. The
splitting puts a positive definite part of rank three into $S$ and a part of signature $(2,2)$ into $R$. As Hodge
structures, $S$ is then of type $(4,0)+(2,2)+(0,4)$ and $R$ of type $(4,0)+(3,1)+(1,3)+(0,4)$, by the same argument as in
\cref{prop:split}. The part $S$ behaves as in rank five: at a prime where the transcendental plane of $S$ is not potentially
Tate, its Tate line is decided by \cref{prop:line}. The part $R$ contains both a plane of type $(4,0)+(0,4)$ and one of type
$(3,1)+(1,3)$, and is not split further by any algebraic correspondence that we know.

For the datum of Hodge type $(1,1,3,1,1)$ the roles are exchanged: $R$ is positive definite of rank four, and $S$ has
signature $(1,2)$. As $R$ is definite, it is of type $(4,0)+(2,2)+(0,4)$ with $h^{2,2}=2$, and $S$ of type
$(3,1)+(2,2)+(1,3)$. At a prime where $\det(\phi|R_\ell)=-1$, the Tate part of $R$ contains $L_+\oplus L_-$, of positive
discriminant, and \cref{prop:same-sign} applies; the line of $S$, however, is no longer decided by its square class alone,
since $S$ is indefinite.

In all four cases the Hodge structure of $R$ has $h^{4,0}=1$, so $R$ contains a transcendental part whose reduction
cannot be entirely Tate at a prime where it is ordinary.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cll@{}}
\toprule
datum & $\chi_{F_R}(q)=1$: Tate multiplicity $1$ & $\chi_{F_R}(q)=-1$: Tate multiplicity $3$\\\midrule
0 & $7,31,73,79,103,127$ & $13,19,37,43,61,67,139$\\
1 & $31,41,71$ & $11,61,101$\\
2 & $7,31,73,97,127$ & $13,19,37,43,61,67,139$\\
3 & none & $31,61$\\
\bottomrule
\end{tabular}
\caption{The rank-seven data: the computed primes at which the sign of the functional equation is determined, sorted by
the value of the character of the discriminant field.}\label{tab:rank7-data}
\end{table}

\section{The walls of the hypergeometric families}\label{sec:family-walls}

\subsection{The list}\label{ss:wall-list}
\Cref{rem:77} records $77$ wall points of rank three in six hypergeometric families of Hodge type $(1,1,1,1,1)$, among the
pairs $(q,t)$ with $q<80$ prime and $t\in\F_q$. \Cref{tab:wall-list} lists them. At each of them the Tate part of the reduction
of the motive at $t$ is a space of rank three, the transcendental part is an ordinary binary block, and the local
identity \eqref{eq:local-identity} holds with $\ve_q=-1$; by \cref{thm:wall-equivalence}, $\Hdg$ on the Tate part is equivalent
to the Alien Hodge condition for the transcendental block.

\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{.67\textwidth}@{}}
\caption{The wall points $(q,t)$ of rank three, by family; $t$ is given as an integer modulo $q$.}\label{tab:wall-list}\\
\toprule family & wall points $(q,t)$\\\midrule\endfirsthead
\toprule family & wall points $(q,t)$\\\midrule\endhead
$(k/6)_{k=1}^5$ & $(13,12)$, $(19,8)$, $(37,31)$, $(37,36)$, $(43,16)$, $(61,34)$, $(61,41)$, $(73,10)$, $(73,64)$, $(79,41)$\\
$(1/2)^5$ & $(7,3)$, $(7,5)$, $(7,6)$, $(11,10)$, $(17,4)$, $(17,13)$, $(19,2)$, $(19,10)$, $(19,18)$, $(23,17)$, $(23,19)$,
  $(23,22)$, $(29,16)$, $(29,20)$, $(31,5)$, $(31,6)$, $(31,25)$, $(31,26)$, $(37,9)$, $(37,33)$, $(43,32)$, $(43,39)$, $(43,42)$,
  $(47,10)$, $(47,33)$, $(47,35)$, $(47,39)$, $(47,41)$, $(47,43)$, $(47,46)$, $(53,13)$, $(53,28)$, $(53,36)$, $(53,49)$,
  $(59,58)$, $(67,7)$, $(67,48)$, $(67,50)$, $(67,63)$, $(67,66)$, $(71,26)$, $(71,41)$, $(71,70)$, $(73,18)$, $(73,69)$,
  $(79,3)$, $(79,6)$, $(79,14)$, $(79,17)$, $(79,27)$, $(79,41)$, $(79,53)$, $(79,63)$, $(79,66)$, $(79,74)$, $(79,78)$\\
$(1/4,1/2,1/2,1/2,3/4)$ & $(13,9)$, $(29,20)$, $(37,7)$, $(41,18)$, $(73,32)$\\
$(1/8,3/8,1/2,5/8,7/8)$ & $(73,9)$\\
$(1/4,1/3,1/2,2/3,3/4)$ & $(37,30)$, $(37,33)$, $(61,25)$, $(73,12)$, $(73,69)$\\
\bottomrule
\end{longtable}
\lean[ss:wall-list]{AlienHodgeWalls.wall_D6_13_12,AlienHodgeWalls.wall_H2_7_6,AlienHodgeWalls.wall_H2_79_78,AlienHodgeWalls.wall_H4_13_9,AlienHodgeWalls.wall_H8_73_9,AlienHodgeWalls.wall_H12_37_30}

\subsection{The walls at the fixed point}\label{ss:walls-fixed}
Ten of the walls of the family $(\frac12)^5$ lie at $t\equiv-1$: the points $(q,q-1)$ for
\[
  q\in\{7,11,19,23,43,47,59,67,71,79\}.
\]
These are exactly the primes $q<80$ with $q\equiv3\pmod4$, except $q=31$. This is what \cref{thm:A} predicts: at $t=-1$ the
Tate part is $L\oplus C$, of rank three, at the primes inert in $\Q(i)$, unless $q\in T$; and $31\in T$, where the Tate part has
rank five (\cref{ss:31}). At the ten points the wall is resolved by \cref{thm:A}, under \cref{hyp:geometric} and for
$q\notin E$: the Levelt involution splits the Tate part into $L$ and $C$, and both carry positive algebraic classes.

\begin{corollary}\label{cor:ten-walls}
Assume \cref{hyp:geometric} for $\Hone$. At each of the ten wall points $(q,-1)$ above with $q\notin E$, the intersection form
is positive definite on the numerical classes of codimension two in the hypergeometric summand of the reduction, and the
Alien Hodge condition holds for the transcendental block.
\end{corollary}

\begin{proof}
The first statement is \cref{thm:A}, since the ten primes are not exceptional (\cref{app:data}). For the second we compute
$\beta(A)$ for the Tate part $A=L\oplus C$, without using algebraic classes. For $\ell\ne q$, $A_\ell\simeq G\otimes\Ql$ with
$G=\form{u,a,b}$, where $u=c\,d_S(4-t_W^2)>0$ and $\form{a,b}$ is the form on $C$, $a,b<0$ (\cref{prop:line,prop:split}). Since
$q\notin E$, the numbers $a$, $b$, $c$, $d_S$ are $q$-adic units, and so is $4-t_W^2$ up to the factor $q^{-4}$, because $W$ is
ordinary and its trace $q^2t_W$ is prime to $q$; so $\ve_q(G)=1$, and by reciprocity
$\prod_{\ell\ne q}\ve_\ell(A)=\ve_\infty(G)\ve_q(G)=-1$. At $q$, the crystalline Tate space of $A$ is the orthogonal sum of a line
and of $T_H\otimes\Q_q\simeq\form{qu_2,qu_3}$ (\cref{prop:ogus}), whose Hasse invariant is $-1$ and whose discriminant $u_2u_3$ is a
unit square modulo $q$, since $q\equiv3\pmod4$; by \cref{lem:orth-hasse} the Hasse invariant of the sum is $-1$, whatever the
line. Hence $\beta(A)=(-1)(-1)=1$, and by \cref{cor:beta-ahc}, whose local identity holds at these points, $W$ satisfies the
Alien Hodge condition.
\end{proof}

The wall equivalence here runs in the direction opposite to the one in which it is usually applied: the positivity,
proved by the Levelt splitting, implies a statement about the hermitian classes of the transcendental block $W$, namely
that $\prod_{\ell\ne q}\eta_\ell=1$ (\cref{prop:ahc1-binary}). This is a non-trivial reciprocity statement about $W$ that we would
not know how to prove directly.

\subsection{The other walls}\label{ss:walls-other}
The remaining $67$ walls are not at a fixed point of an involution that we know. For the family $(\frac12)^5$ at
$t\ne-1$, and for the other five families, the Tate part of rank three does not split. The Dwork family accounts for ten of
them. A search for further symmetries, by a scan for partial complex multiplication among the rational points of height
at most twelve in the six families (and at most forty for the Dwork family), found none outside the fixed point of the
family $(\frac12)^5$. At these $67$ points $\Hdg$ on the Tate part remains equivalent to the Alien Hodge condition, and is
open.

\subsection{An open wall in detail}\label{ss:walls-dwork}
We follow one of the open walls, the point $(q,t)=(13,12)$ of the Dwork family $\alpha=(\frac16,\dots,\frac56)$, $\beta=0^5$, through
the invariants of \cref{ss:wall-equivalence}. The exact computation of \cref{app:data} gives the characteristic polynomial
\[
  (x-1)^2(x+1)\Bigl(x^2+\tfrac{175}{169}x+1\Bigr)
\]
of the normalised Frobenius on the fibre at $t\equiv12\equiv-1$. The quadratic factor is the transcendental block $W$:
its trace $t_W=-\frac{175}{169}$ has $13$-adic valuation $-2$, so $W$ is ordinary, of Newton slopes $0$ and $4$. The Tate part
$A$ has rank three, and Frobenius splits it into the plane $V^+$ on which it acts as the identity and the line $L$ on which it
acts by $-1$. This is the shape of \cref{ss:wall-equivalence}, but the splitting is by the eigenvalues of Frobenius on
$\ell$-adic spaces, not by a correspondence defined over $\Q$: the Betti lift fixes the invariants of $A$, and not those of
$L$ and $V^+$ separately.

The numbers are as follows. One has $4-t_W^2=\frac{3^3\cdot19\cdot163}{13^4}$, so $-\Delta\equiv3\cdot19\cdot163=9291$, and the
rational model of $W$ is $N^0=\form{1,9291}$, positive, with $s_N=1$. The invariant symmetric form of the
hypergeometric group of the datum, for the companion matrices of $x^5+x^4+x^3+x^2+x+1$ and $(x-1)^5$ and scaled to be
integral, is the symmetric Toeplitz matrix $S=(s_{|i-j|})$ with $(s_0,\dots,s_4)=(265,151,-119,-329,-119)$, of signature $(3,2)$
and discriminant $\equiv1$; the cup product is $cS$ with $c>0$ (\cref{prop:cup} applies verbatim). The kernel certificate
uses the representative $V_{\mathrm B}\simeq\form{1590,130910,-247,-1,2}$, which is $6S$ up to isometry: it has
discriminant $\equiv6$ and the same Hasse invariants as $S$ at every place, as a scaling of a form of rank five must.
A change of $c$ multiplies $\kappa_\ell$ by $\hilb{c}{9291}{\ell}$, and the product of these over $\ell\ne13$ is
$\hilb{c}{9291}{\infty}\hilb{c}{9291}{13}=1$ when $c>0$ is a unit at $13$; so nothing below depends on $c$. With the
representative of the certificate, $d_A=d(V_{\mathrm B})/d(N^0)\equiv6\cdot9291\equiv2\cdot19\cdot163=6194>0$. The invariants $\kappa_\ell$ of \eqref{eq:kappa} are $1$ at
every prime outside $\{2,3,5,19,53,163\}$, and
\begin{center}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$v$ & $2$ & $3$ & $5$ & $19$ & $53$ & $163$ & $\infty$\\\midrule
$\ve_v(V_{\mathrm B})$ & $-1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $-1$\\
$\hilb{d_A}{9291}{v}$ & $-1$ & $-1$ & $1$ & $-1$ & $1$ & $-1$ & $1$\\
$\kappa_v$ & $1$ & $-1$ & $1$ & $-1$ & $1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
with $\ve_v(N^0)=1$ at every place listed, and $\kappa_{13}=1$, all the numbers involved being units at $13$. The product of
the $\kappa_\ell$ over $\ell\ne13$ is $-1$, in accordance with \eqref{eq:kappa-formula}, and with $\ve_{13}(A)=-1$ the local
identity \eqref{eq:local-identity} reads $(-1)(-1)\cdot1=1$. This is the identity that the kernel checks at this point
(\code{AlienHodgeWalls.wall_D6_13_12}, \cref{ss:cert-walls}), here recomputed independently.

By \cref{thm:wall-equivalence}, if $L$ carries an algebraic class of positive square, then an algebraic class of $V^+$ is
positive if and only if $\prod_{\ell\ne13}\eta_\ell=1$, where $\eta_\ell$ compares the hermitian line $W_\ell$ over
$\Q_\ell(\sqrt{-9291})$ with that of $N^0$. The signs $\eta_\ell$ are $1$ at every odd prime $\ell\ne13$ that is unramified in $\Q(\sqrt{-9291})$ and at which $W_\ell$
is unimodular, since two unimodular binary lattices of the same discriminant have the same Hasse invariant; so they
can be nontrivial only at $2,3,19,163$ and at the primes at which the integral structure of the family fails. We cannot
compute them: they depend on the $\ell$-adic Galois representation $W_\ell$, not only on its characteristic polynomial.
There is no Levelt involution here, since $\alpha+\frac12\not\equiv\beta$, and we know no other correspondence that would
separate $L$ from $V^+$ with global invariants. This is the obstruction that \cref{ss:open-dwork} records.

\AHMpart{part:conj}{The Alien Hodge Conjectures and the two summits}
\section{Alien Hodge Conjecture I}\label{sec:ahc1}

\subsection{The statement}\label{ss:ahc1-statement}
Let $X$ be a smooth projective variety of dimension $2m$ over $\Fq$, $q=p^a$ with $p$ odd, and let $\xi$ be an ample
class. Write $P_\ell\subset\Het^{2m}(X_{\Fqbar},\Ql(m))$ and $P_D\subset\Hcris^{2m}(X_{\Fqbar}/W)\otimes K_0$ for the
primitive parts, the kernels of $\cup\,\xi$, with the forms $(-1)^m\langle\,,\rangle$, and decompose them into Frobenius
blocks as in \cref{ss:frobenius}, taking the potentially Tate part $\Tate$ as one block. For a block $B$ that is not
potentially Tate, with irreducible polynomial $f$, the field $E_B=\Q[x]/(f)$ is a CM field (the roots of $f$ lie on the
unit circle and are not real), and $B_\ell$ is a free $E_B\otimes\Ql$-module of rank one on which the form is the trace of
a hermitian form, $\phi$ acting as the class of $x$. Let $\mathcal Z_{\mathrm{pr}}$ be the $\Q$-space of primitive
codimension-$m$ cycles on $X_{\Fqbar}$ modulo numerical equivalence, with the form $(-1)^m(\,\cdot\,)$.

\begin{conjecture}[Alien Hodge Conjecture I: Newton--Hodge signs]\label{conj:ahc1}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For every Frobenius block $B$ of $P$ there is a rational quadratic space $U_B$ with
  $U_B\otimes\Ql\simeq B_\ell$ for every $\ell\ne p$, whose signature is the Newton--Hodge signature of $B$
  (\cref{def:nh-sign}, taken for the form $(-1)^m\langle\,,\rangle$). If $B$ is not potentially Tate, $U_B$ is the trace
  form of an $E_B$-hermitian space whose localisations are the hermitian spaces $B_\ell$. If $B=\Tate$, then moreover
  $U_\Tate\otimes\Q_p$ is isometric to the $\Q_p$-space $\{x\in\Tate_D:Fx=p^mx\}$.
\item \emph{(Rational skeleton.)} The space $\mathcal Z_{\mathrm{pr}}$ embeds isometrically into $U_\Tate$.
\end{enumerate}
\end{conjecture}

For a Tate block the Newton--Hodge signature is definite and positive for the form $(-1)^m\langle\,,\rangle$, since all
slopes equal $m$; so (a) asserts in particular that the local invariants of $\Tate$, at all finite places, are those of
a positive definite rational form. Part (b) is in the spirit of Milne's rational Tate classes \cite{Milne2009b}: a
rational structure on the Tate classes for which the algebraic classes are rational. For the blocks that are not
potentially Tate, (a) is a statement about realisations only, and it is the part of the conjecture that goes beyond the
Hodge-type conjecture. At a wall of rank three it implies the Alien Hodge condition of \cref{def:ahc-wall}, by the
computation that follows that definition.

\begin{example}[Supersingular K3 surfaces]\label{ex:ahc1-k3}
The analogue of \AHCI{} in weight two holds for a supersingular K3 surface $Y$ over $\Fq$ (\cref{ex:k3}). Its primitive
cohomology is one potentially Tate block, of Newton--Hodge signature positive definite for $-\langle\,,\rangle$; the Tate
conjecture \cite{Charles2013,MadapusiPera2015} gives a rational space of algebraic classes whose localisations are the
Tate spaces, and the Hodge index theorem says that it is positive definite for $-\langle\,,\rangle$. Hence $U_\Tate$ can be taken
to be the space of primitive algebraic classes itself, and both parts hold. The example is not evidence for part (a) in
its non-trivial form, since there are no blocks that are not potentially Tate; it shows that the normalisations of the
conjecture are the right ones.
\end{example}

\begin{remark}[Evidence]\label{rem:ahc1-evidence}
Suppose $X$ admits a lift with complex multiplication, in the sense that its motive over $\Fqbar$ is the reduction of a
CM motive over a number field. Then each block $B$ is the reduction of a piece $V_B$ of the Betti realisation of the lift
on which the CM field acts, and $V_B$ is a global hermitian space whose localisations at $\ell\ne p$ are the $B_\ell$. Its
signature is the Hodge signature of the lift. By the theorem of Shimura and Taniyama \cite{Shimura1998}, the Newton
slopes of $B$ are determined by the CM type of the lift and the decomposition of $p$ in the CM field; they agree with the
Hodge indices of the lift when $p$ splits completely, and not in general: for the plane $C$ of \cref{thm:A}, which is of
CM type, the Hodge type is $(3,1)+(1,3)$ and at an inert prime the slopes are $(2,2)$. When the two signatures differ,
\AHCI{}(a) asks for a global space other than $V_B$, with the same localisations at $\ell\ne p$ and with the Newton--Hodge
signature; by reciprocity such a space differs from $V_B$ at $p$. For Tate blocks this is the computation of Ancona and
Marmora, who determine the discriminant and the Hasse invariant at $p$ of the algebraic classes for CM-liftable
varieties \cite{AnconaMarmora2025}, and of Ancona's Theorem~8.1 in rank two. The motives of \cref{part:summit} show the
same phenomenon for a block $C$ whose ambient motive has no CM lift.
\end{remark}

\subsection{Local--global reformulation}\label{ss:ahc1-local-global}
Part (a) of \AHCI{} is an existence statement for rational quadratic and hermitian spaces with prescribed local
invariants, and the classical local--global theorems turn it into conditions on the local data alone. We record this for
Tate blocks and for binary blocks, which are the cases met in this paper.

\begin{proposition}[Tate blocks]\label{prop:ahc1-tate-local}
Let $\Tate$ be the potentially Tate part of $P$, of rank $n$, and suppose that its discriminants at all finite places,
including the $\Q_p$-space $\Tate_p=\{x\in\Tate_D:Fx=p^mx\}$, are the images of one rational number $d$. Then
\AHCI{}\textup{(a)} holds for $\Tate$ if and only if $d>0$, $\beta(\Tate)=\prod_{v<\infty}\ve_v(\Tate_v)=1$, and, when $n\le2$,
the local spaces satisfy the conditions that every form of rank $n$ satisfies: $\ve_v=1$ for all $v$ if $n=1$, and $\ve_v=1$ at
every place where $-d$ is a square if $n=2$.
\end{proposition}

\begin{proof}
A rational quadratic space with the localisations $\Tate_v$ and positive definite has discriminant $d$ modulo squares, so
$d>0$, and Hasse invariant $1$ at the real place, so $\prod_{v<\infty}\ve_v=1$ by reciprocity; the conditions for $n\le2$ are
the conditions satisfied by any form of rank $n$ \cite[Ch.~IV, \S2.2]{Serre1973}. Conversely, local data satisfying these
conditions, together with the positive definite real form of discriminant $d>0$ and Hasse invariant $1$, are those of a
rational form by the existence theorem \cite[Ch.~IV, \S3.3, Prop.~7]{Serre1973}, and a rational form is determined by its
localisations (Hasse--Minkowski).
\end{proof}

Thus for the Tate part, \AHCI{}(a) is the statement that the finite Hasse product of \cref{ss:block-invariants} is trivial;
this is the form in which the invariant $\beta$ entered \cref{sec:walls}. Combined with \cref{thm:decide}, it gives
\cref{thm:ahc1-tate} below.

\begin{proposition}[Binary blocks]\label{prop:ahc1-binary}
Let $B$ be a binary block of $P$ that is not potentially Tate, with polynomial $x^2-tx+1$, $\Delta=t^2-4$ and
$E_B=\Q(\sqrt\Delta)$, an imaginary quadratic field, and suppose its Newton slopes are integers. Then $p$ splits in
$E_B$. For $\ell\ne p$ let $a_\ell\in\Ql^\times$ be the
hermitian class of $B_\ell$ (\cref{lem:hermitian}), and let $\varsigma\in\{\pm1\}$ be the Newton--Hodge sign of $B$ for the form
$(-1)^m\langle\,,\rangle$. Then \AHCI{}\textup{(a)} holds for $B$ if and only if
\[
  \prod_{\ell\ne p}\hilb{a_\ell}{\Delta}{\ell}=\varsigma.
\]
\end{proposition}

\begin{proof}
If $p$ were not split in $E_B$, the two roots $\zeta,\bar\zeta$ of $x^2-tx+1$ would be conjugate over $\Q_p$, hence have the same
$p$-adic valuation, which is then zero since $\zeta\bar\zeta=1$; the block would be supersingular and so potentially Tate
(\cref{ss:isocrystals}), contrary to the hypothesis. Since $p$ splits, the slopes of $B$ are $m\pm\lambda$ with $\lambda\ne0$; when $\lambda$ is an
integer, as in \cref{def:nh-sign}, the two slopes have the same parity and $B$ has a definite Newton--Hodge sign
$\varsigma$.

A global hermitian line over $E_B$ is $\Tr(a\,u\bar v)$ with $a\in\Q^\times$, and by \cref{lem:hermitian} its localisation at
$\ell$ is isometric to $B_\ell$, compatibly with the action of $E_B$, if and only if $a\equiv a_\ell$ modulo norms from
$E_B\otimes\Ql$. Its signature is that of $\form{2a,-2a\Delta}$, definite of sign $\sgn(a)$. Thus \AHCI{}(a) asks for $a\in\Q^\times$
with $\sgn(a)=\varsigma$ and $a\equiv a_\ell$ modulo local norms for all $\ell\ne p$; at $p$ every element is a local norm, since $p$
splits. By global class field theory for the quadratic extension $E_B/\Q$ the sequence
\[
  \Q^\times/N(E_B^\times)\longrightarrow\bigoplus_v\Q_v^\times/N(E_{B,v}^\times)\xrightarrow{\ \prod_v\hilb{\,\cdot\,}{\Delta}{v}\ }\{\pm1\}
  \longrightarrow1
\]
is exact, the sum running over all places, so a family of local classes, almost all trivial, comes from a global $a$ if
and only if the product of their norm residue symbols is $1$ \cite{Landherr1935}, \cite[Ch.~10]{Scharlau1985}. The local
classes here are $a_\ell$ at $\ell\ne p$, trivial at $p$, and $\varsigma$ at $\infty$, where $\hilb{\varsigma}{\Delta}{\infty}=\varsigma$
because $\Delta<0$. The condition is $\prod_{\ell\ne p}\hilb{a_\ell}{\Delta}{\ell}\cdot\varsigma=1$.
\end{proof}

For the transcendental plane $W$ of a wall of rank three in weight four, ordinary of slopes $0$ and $4$, $\varsigma=+1$,
and with the rational model $N^0=\form{1,-\Delta}$, for which $2a=1$, one has $\eta_\ell=\hilb{2a_\ell}{\Delta}{\ell}$ and $s_N=1$.
Since $\prod_{\ell\ne p}\hilb{2}{\Delta}{\ell}=\hilb{2}{\Delta}{\infty}\hilb{2}{\Delta}{p}=1$, the condition of
\cref{prop:ahc1-binary} is exactly the Alien Hodge condition of \cref{def:ahc-wall}.

\subsection{The implications}\label{ss:ahc1-implications}

\begin{theorem}\label{thm:ahc1-summit}
If \AHCI{} holds for a smooth projective fourfold $X$ over $\Fqbar$, then the numerical Hodge-type conjecture holds for
$X$ in codimension two. In particular \AHCI{} for all smooth projective fourfolds over finite fields implies the
arithmetic summit, in its numerical form.
\end{theorem}

\begin{proof}
By (b), $\mathcal Z_{\mathrm{pr}}$ embeds isometrically in $U_\Tate$, which is positive definite by (a). A subspace of a
positive definite space is positive definite. The case of divisors is the Hodge index theorem.
\end{proof}
\lean{AlienHodge.asl_hr,AlienHodgeII.pos_of_blocks}

The proof is formal, and (b) alone, granted that $U_\Tate$ is positive definite, implies the conclusion. The following
remark makes the relation between (b) and the Hodge-type conjecture precise.

\begin{remark}\label{rem:b-equivalent}
Assume (a) for $\Tate$. If $\mathcal Z_{\mathrm{pr}}$ is positive definite and $\mathcal Z_{\mathrm{pr}}\otimes\Q_v$ embeds
isometrically into $U_\Tate\otimes\Q_v$ for every finite place $v$, then (b) holds, by the Hasse--Minkowski theorem for the
representation of one rational form by another \cite[Ch.~IV, \S3]{Serre1973}; at the real place the embedding exists
because both spaces are positive definite. Thus, granted (a) and the local embeddings, (b) is equivalent to the
numerical Hodge-type conjecture. The content of \AHCI{} beyond $\Hdg$ lies in part~(a).
\end{remark}

\begin{theorem}\label{thm:ahc1-tate}
Let $X$ be a smooth projective fourfold over $\Fq$. Suppose that \AHCI{}\textup{(a)} holds for the potentially Tate part
$\Tate$ of $P$, that $\Tate$ has rank at most three, and that the Tate conjecture holds for $\Tate$ in the form that
$\mathcal Z_{\mathrm{pr}}\otimes\Q_v\simeq\Tate_v$ for every finite place $v$ (with $\Tate_p=\{x\in\Tate_D:Fx=p^2x\}$). Then the
intersection form on $\mathcal Z_{\mathrm{pr}}$ is positive definite.
\end{theorem}

\begin{proof}
Under the hypotheses, $\mathcal Z_{\mathrm{pr}}$ is a rational form of rank at most three whose localisations at all
finite places are those of the positive definite form $U_\Tate$. By \cref{thm:decide} it is positive definite.
\end{proof}
\lean{AlienHodgePrinciples.decide_le3,GaiMua.Base.ModFour.local_data_mod4}

Here part (a) is used in an essential way, and part (b) is not assumed. In rank four the theorem fails in this form, by
\cref{prop:blind}.

\begin{theorem}\label{thm:ahc1-wall}
At a wall of rank three of a motive with a Betti lift, at which the transcendental block $W$ is ordinary and the alien
parity \eqref{eq:alien-parity} holds, \AHCI{}\textup{(a)} for $W$ implies that every algebraic class of the Tate part is
positive. Conversely, the Tate conjecture and the Hodge-type conjecture on the Tate part imply the Alien Hodge
condition for $W$.
\end{theorem}

\begin{proof}
\AHCI{}(a) for $W$ gives a global hermitian line $U_W$ with the localisations $W_\ell$ and positive signature; the
computation following \cref{def:ahc-wall} shows that $W$ then satisfies the Alien Hodge condition, and
\cref{thm:general-wall}, applied with the line $L$ (which is decided by \cref{lem:square-class} as in \cref{ss:walls}) and
any algebraic class of $V^+$, gives the first statement. The second is \cref{thm:tate-hdg-ahc}.
\end{proof}
\lean{AlienHodgeII.hr_iff_ahc_local,AlienHodge.ahc_of_tate_hr}

\subsection{Sums and products}\label{ss:ahc1-formal}
Part (a) of \AHCI{} is a statement about realisations only, and it behaves well under the operations of
\cref{ss:operations}. We record this for Tate parts, where the statement is cleanest. For an Alien Hodge Motive $\MotAH$ of
weight $2m$ over $\Fq$ with potentially Tate part $\Tate$, we say that $\Tate$ \emph{has a rational form} if there is a
positive definite rational quadratic space $U$, for the form $(-1)^m\langle\,,\rangle$, with $U\otimes\Ql\simeq\Tate_\ell$ for
every $\ell\ne p$ and $U\otimes\Q_p\simeq\Tate_p=\{x\in\Tate_D:Fx=p^mx\}$; this is part (a) of \cref{conj:ahc1} for the
Tate block.

\begin{proposition}\label{prop:ahc1-formal}
Let $\MotAH$ and $\MotAHp$ be Alien Hodge Motives over $\Fq$ of weights $2m$ and $2m'$, with potentially Tate parts $\Tate$ and
$\Tate'$ that have rational forms $U$ and $U'$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item If $m=m'$, the potentially Tate part $\Tate\oplus\Tate'$ of $\MotAH\oplus\MotAHp$ has the rational form $U\oplus U'$.
\item The summand $\Tate\otimes\Tate'$ of $\MotAH\otimes\MotAHp$ is potentially Tate, $(\Tate\otimes\Tate')_p=\Tate_p\otimes\Tate'_p$,
  and $U\otimes U'$ is a positive definite rational form of it for $(-1)^{m+m'}\langle\,,\rangle$. If the potentially Tate part
  of $\MotAH\otimes\MotAHp$ is $\Tate\otimes\Tate'$, it has a rational form.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The Frobenius blocks of a direct sum are the sums of the blocks with the same polynomial, so the potentially Tate
part of $\MotAH\oplus\MotAHp$ is $\Tate\oplus\Tate'$, at every $\ell$ and at $p$; an orthogonal sum of positive definite spaces is
positive definite, and localisation commutes with orthogonal sums.

(ii) The eigenvalues of $\phi$ on $\Tate_\ell\otimes\Tate'_\ell$ are products of roots of unity, so the summand is potentially
Tate. The form on $\MotAH\otimes\MotAHp$ is the product form, and
$(-1)^{m+m'}\langle x\otimes x',y\otimes y'\rangle=(-1)^m\langle x,y\rangle\cdot(-1)^{m'}\langle x',y'\rangle$; the tensor product of
two positive definite spaces is positive definite, as one sees in orthogonal bases, and $(U\otimes U')\otimes\Ql=
(U\otimes\Ql)\otimes(U'\otimes\Ql)\simeq\Tate_\ell\otimes\Tate'_\ell$. At $p$, if $Fx=p^mx$ and $Fx'=p^{m'}x'$ then
$F(x\otimes x')=p^{m+m'}x\otimes x'$, so $\Tate_p\otimes\Tate'_p\subset(\Tate\otimes\Tate')_p$. Both sides are $\Q_p$-structures
of the same $K_0$-space: by \cref{ss:isocrystals}, $\Tate_p\otimes K_0=\Tate_D$ and $\Tate'_p\otimes K_0=\Tate'_D$, so the left
side spans $\Tate_D\otimes\Tate'_D$, and the right side, being the space of fixed points of the slope-zero $\sigma$-linear
bijection $p^{-m-m'}F$ on the supersingular space $\Tate_D\otimes\Tate'_D$, is a $\Q_p$-structure of it as well. Hence
they have the same dimension and are equal, and $U\otimes U'\otimes\Q_p\simeq\Tate_p\otimes\Tate'_p$.
\end{proof}

The proposition does not extend to part (b), and this is as it should be. The algebraic classes of $X\times X'$ are not
all products of algebraic classes of $X$ and $X'$, and the positivity of the new ones is not a formal consequence of the
positivity on the factors: the Hodge-type conjecture for $X\times X$ is the hypothesis of Grothendieck's derivation of the
Riemann hypothesis (\cref{ss:road}), not a consequence of $\Hdg(X)$. Part (a), on the other hand, concerns the local
invariants of the realisations, which are compatible with tensor products by \cref{lem:nh-tensor}; for blocks that are not
potentially Tate, the same argument shows that $U_B\otimes U_{B'}$ is a rational form of $B\otimes B'$ with the Newton--Hodge
signature, although $B\otimes B'$ is in general a sum of several blocks, and part (a) asks for a rational form of each of them.

\subsection{A case of the conjecture}\label{ss:ahc1-case}

\begin{theorem}\label{thm:ahc1-case}
Let $\Mot$ be one of the three motives \eqref{eq:worlds}, under \cref{hyp:geometric}, and let $q\notin E\cup T$ be inert in
$K_\Mot$. Then the block $C$ satisfies both parts of \AHCI{}: there is a positive definite rational binary form $U_C$ with
$U_C\otimes\Ql\simeq C_\ell$ for all $\ell\ne q$ and $U_C\otimes\Q_q\simeq T_H\otimes\Q_q$, and the space $\mathcal Z^-$ of
numerical classes in $C$ embeds isometrically into $U_C$.
\end{theorem}

\begin{proof}
We prescribe the local invariants of a binary form: discriminant $ab$; Hasse invariant $\hilb{a}{b}{\ell}$ at $\ell\ne q$;
Hasse invariant $-1$ at $q$; positive definite at $\infty$. The discriminants are consistent: at $q$, $d(T_H\otimes\Q_q)\equiv
u_2u_3\equiv ab$, since $-u_2u_3$ and $-ab$ are both unit nonsquares (\cref{prop:ogus} and $q$ inert). The product of the
Hasse invariants is $\bigl(\prod_{\ell\ne q}\hilb{a}{b}{\ell}\bigr)\cdot(-1)\cdot1=(-1)(-1)=1$, by the reciprocity
computation in the proof of \cref{prop:cm}. At every place where $-ab$ is a square the prescribed Hasse invariant is that
of a hyperbolic plane, as required: at $\ell\ne q$ because it is that of $\form{a,b}$, and at $q$ and $\infty$ because
$-ab$ is not a square there. By the existence theorem for rational quadratic forms with prescribed invariants
\cite[Ch.~IV, \S3]{Serre1973} there is a rational binary form $U_C$ with these invariants; it is positive definite, which
is the Newton--Hodge signature of $C$ at an inert prime (\cref{thm:reversal}), and its localisations are $C_\ell$ for
$\ell\ne q$ and $T_H\otimes\Q_q$ at $q$, binary forms over local fields being classified by these invariants. This is (a).

For (b): by \cref{prop:cm} every nonzero element of $\mathcal Z^-$ has positive square, so the form on $\mathcal Z^-$
is positive definite, and its Gram matrix in a basis $z_1,\dots,z_k$ is nondegenerate. The crystalline classes of
the $z_i$ have the same Gram matrix, hence are linearly independent over $\Q_q$; they lie in $T_H\otimes\Q_q$
(\cref{prop:ogus}), which has dimension two. Hence $\dim\mathcal Z^-\le2$. If $\dim\mathcal
Z^-=2$, then $\mathcal Z^-$ is a positive definite binary form (\cref{prop:cm}) isometric to $U_C$ at $q$ (both are
$T_H\otimes\Q_q$), at every $\ell\ne q$ (choose representative cycles; their $\ell$-adic classes have the nondegenerate Gram
matrix of $\mathcal Z^-$, so they span $C_\ell$), and at $\infty$; by Hasse--Minkowski, $\mathcal Z^-\simeq U_C$. If $\dim\mathcal
Z^-=1$, spanned by a class of square $r>0$, then $r$ is represented by $U_C$ at every place, hence globally. If $\mathcal
Z^-=0$ there is nothing to prove.
\end{proof}

The theorem of \cref{part:summit} is thus, for the block $C$, a proof of \AHCI{}. For the line $L$ the
$\ell$-adic part of the global form is visible from the start: $L_\ell\simeq\form{u}\otimes\Ql$ for $\ell\ne q$ with
$u=c\,d_S(4-t^2)>0$ (\cref{prop:line}). If $L$ contains a nonzero numerical class $z$, then $U_L=\Q z$ satisfies both parts of
the conjecture, since the crystalline class of $z$ spans the crystalline Tate line; without such a class, part (a) for $L$
would require the discriminant of the crystalline Tate line, which we have not computed.

\section{Alien Hodge Conjecture II}\label{sec:ahc2}

\subsection{Two commuting Lefschetz actions}\label{ss:two-sl2}
Let $V$ be a finite-dimensional vector space over a field of characteristic zero. An $\mathfrak{sl}_2$-triple $(h,e,f)$
in $\End(V)$ satisfies $[h,e]=2e$, $[h,f]=-2f$, $[e,f]=h$, with $h\ne0$; the element $f$ is determined by $h$ and $e$.
For the cohomology of a smooth projective variety of dimension $n$ with an ample class $\xi$, $e=L_\xi$, $h$ acts on
$H^i$ by $i-n$, and $f=\Lambda$ is the operator of \cref{conj:B}.

\begin{lemma}[The diagonal triple]\label{lem:diagonal}
Let $(h_1,e_1,f_1)$ and $(h_2,e_2,f_2)$ be $\mathfrak{sl}_2$-triples in $\End(V)$ such that $e_1$, $h_1$, $f_1$ commute with
$e_2$, $h_2$, $f_2$ in the six combinations $[e_1,f_2]=[e_2,f_1]=[h_1,e_2]=[h_2,e_1]=[h_1,f_2]=[h_2,f_1]=0$, and $h_1+h_2\ne0$.
Then $(h_1+h_2,\,e_1+e_2,\,f_1+f_2)$ is an $\mathfrak{sl}_2$-triple. Consequently, if $(h_1+h_2,e_1+e_2,f)$ is an
$\mathfrak{sl}_2$-triple, then $f=f_1+f_2$, and $f$ lies in every subalgebra of $\End(V)$ containing $f_1$ and $f_2$.
\end{lemma}

\begin{proof}
$[h_1+h_2,e_1+e_2]=[h_1,e_1]+[h_2,e_2]=2(e_1+e_2)$, and similarly for $f$; $[e_1+e_2,f_1+f_2]=[e_1,f_1]+[e_2,f_2]=h_1+h_2$.
The third member of an $\mathfrak{sl}_2$-triple is determined by the other two.
\end{proof}
\lean{AlienHodgeII.diag_triple,AlienHodgeII.lambda_diag,lambda_unique}

\begin{lemma}[Block reduction]\label{lem:block-reduction}
Let $(h,e,f)$ be an $\mathfrak{sl}_2$-triple in $\End(V)$ and $\pi$ an idempotent commuting with $h$ and $e$. Then $\pi$
commutes with $f$, and $f=\pi f\pi+(1-\pi)f(1-\pi)$. Hence $f$ lies in every subalgebra containing $\pi f\pi$ and
$(1-\pi)f(1-\pi)$.
\end{lemma}

\begin{proof}
Put $f'=\pi f\pi+(1-\pi)f(1-\pi)$. As $\pi$ commutes with $h$, $[h,f']=\pi[h,f]\pi+(1-\pi)[h,f](1-\pi)=-2f'$; as $\pi$
commutes with $e$, $[e,f']=\pi[e,f]\pi+(1-\pi)[e,f](1-\pi)=\pi h\pi+(1-\pi)h(1-\pi)=h$. Hence $(h,e,f')$ is an
$\mathfrak{sl}_2$-triple, and $f'=f$ by the uniqueness of the third member: the difference $f-f'$ commutes with $e$ and
has weight $-2$ for $\operatorname{ad}h$, while in the finite-dimensional representation $\operatorname{ad}$ of the triple
on $\End(V)$ the kernel of $\operatorname{ad}e$ consists of highest weight vectors, whose weights are nonnegative. Then
$\pi f=\pi f'=\pi f\pi=f'\pi=f\pi$.
\end{proof}
\lean{AlienHodge.f_eq_blocks,AlienHodge.lambda_of_blocks}

\subsection{The perverse--Leray decomposition}\label{ss:perverse}
Let $f\colon X\to Y$ be a projective morphism from a smooth projective variety $X$ of dimension $n$ over $\C$ to a
projective variety $Y$, let $\eta$ be an ample class on $X$ and $A$ an ample class on $Y$. By the decomposition theorem,
in the Hodge-theoretic form of de Cataldo and Migliorini \cite{deCataldoMigliorini2005}, the perverse Leray filtration
$P$ on $H^*(X,\Q)$ has an associated graded space on which two commuting Lefschetz operators act: $L_\eta$, which
satisfies the relative hard Lefschetz theorem with respect to the perverse degree, and $L_{f^*A}$, which satisfies the hard
Lefschetz theorem for the intersection cohomology of $Y$ with coefficients in the perverse cohomology sheaves. Together
they give an action of $\mathfrak{sl}_2\times\mathfrak{sl}_2$ on the graded space, whose diagonal is the action of
$L_{\eta+f^*A}$ up to the passage to the graded. The motivic decomposition conjecture of Corti and Hanamura
\cite{CortiHanamura2000} asks that the decomposition be induced by algebraic cycles; Maulik, Shen and Yin have proved it,
together with the algebraicity of the inverse relative Lefschetz operator, for the Hitchin system
\cite{MaulikShenYin2024}, and Ancona, Cavicchi, Laterveer and Sacc\`a have studied the relative form of the Lefschetz
conjecture for Lagrangian fibrations \cite{ACLS2023}.

We recall the form of the decomposition theorem that we use. Let $f\colon X\to Y$ be a projective morphism from a smooth
projective complex variety of dimension $n$, and $\eta$ an $f$-ample class. Then
\begin{equation}\label{eq:decomposition}
  Rf_*\Q_X[n]\simeq\bigoplus_i{}^p\!\mathcal H^i(Rf_*\Q_X[n])[-i],
\end{equation}
each perverse cohomology sheaf is semisimple, a direct sum of intersection complexes of local systems on strata of $Y$,
and cup product with $\eta^i$ induces isomorphisms ${}^p\!\mathcal H^{-i}\simeq{}^p\!\mathcal H^i$ (relative hard Lefschetz). The
perverse Leray filtration $P$ on $H^*(X)$ is the filtration induced by the perverse truncations; the decomposition
\eqref{eq:decomposition} splits it, non-canonically. De Cataldo and Migliorini prove these statements by Hodge-theoretic
means and show that, for $A$ ample on $Y$, the graded space of $P$ carries commuting actions of the Lefschetz operators of
$\eta$ and of $f^*A$, each satisfying hard Lefschetz in its own grading \cite{deCataldoMigliorini2005}.

\subsection{The statement}\label{ss:ahc2-statement}

\begin{conjecture}[Alien Hodge Conjecture II: perverse--Leray algebraicity]\label{conj:ahc2}
Let $X$ be a smooth projective variety of dimension $n\ge2$ over $\C$. There are a smooth projective variety $\tilde X$ with
a surjective morphism $\tilde X\to X$, a projective morphism $f\colon\tilde X\to Y$ onto a projective variety $Y$ with
$0<\dim Y<\dim\tilde X$, an $f$-ample class $\eta$ on $\tilde X$ and an ample class $A$ on $Y$ such that
$\eta+f^*A$ is ample, and a splitting $H^*(\tilde X,\Q)=\bigoplus_{i,j}H^{i,j}$
of the perverse Leray filtration of $f$, such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item the projectors of the splitting are induced by algebraic cycles on $\tilde X\times\tilde X$;
\item on $H^*(\tilde X,\Q)$, the operators $L_1=L_\eta$ and $L_2=L_{f^*A}$ belong to $\mathfrak{sl}_2$-triples $(h_1,L_1,\Lambda_1)$
  and $(h_2,L_2,\Lambda_2)$ that commute as in \cref{lem:diagonal}, where $h_1$ and $h_2$ act on $H^{i,j}$ by scalars depending
  on $(i,j)$ and $h_1+h_2$ acts on $H^k(\tilde X,\Q)$ as multiplication by $k-\dim\tilde X$;
\item the operators $\Lambda_1$ and $\Lambda_2$ are induced by algebraic cycles on $\tilde X\times\tilde X$.
\end{enumerate}
\end{conjecture}

Part (ii) is a requirement on the splitting: on the associated graded space the two triples exist by the relative hard
Lefschetz theorem and the hard Lefschetz theorem for intersection cohomology, and (ii) asks for a splitting on which they
are realised by the cup products themselves. Parts (i) and (iii) are the algebraicity statements: the perverse--Leray
projectors, the inverse of the relative Lefschetz operator, and the inverse of the Lefschetz operator of the base, each
induced by a cycle. For $\tilde X$ one may take the blow-up of $X$ along the base locus of a Lefschetz pencil, which maps
to $\PP^1$; then $\Lambda_1$ is the inverse of the relative hard Lefschetz isomorphism for the family of hyperplane sections,
and $\Lambda_2$ concerns only the base curve. In this case the conjecture expresses $B(X)$ through the hyperplane sections of
$X$, in the spirit of an induction on the dimension.

\begin{example}[Products]\label{ex:ahc2-product}
Let $X=C\times S$ with $C$ a curve and $S$ a surface, and $f=\mathrm{pr}_C\colon X\to C$, with $\eta=\mathrm{pr}_S^*\xi_S$
for an ample class $\xi_S$ on $S$, which is $f$-ample, and $A$ an ample class on $C$. For a smooth projective morphism
the perverse Leray filtration is the Leray filtration up to a shift, and here it is split by the K\"unneth decomposition
$H^{a,b}=H^a(C)\otimes H^b(S)$, with perverse degree given by $b$. The projectors are $\pi^C_a\otimes\pi^S_b$, algebraic since the
K\"unneth components of curves and surfaces are algebraic. On $H^{a,b}$ put $h_1=b-2$ and $h_2=a-1$; then $(h_1,1\otimes
L_{\xi_S},1\otimes\Lambda_S)$ and $(h_2,L_A\otimes1,\Lambda_C\otimes1)$ are commuting $\mathfrak{sl}_2$-triples with $h_1+h_2$ the
grading operator shifted by $\dim X$, and $\Lambda_S$, $\Lambda_C$ are algebraic because $B$ holds for surfaces and curves.
Therefore \AHCII{} holds for $X$, and \cref{thm:ahc2-summit} recovers $B(C\times S)$, which also follows from the stability of $B$
under products.
\end{example}

The example shows the intended mechanism: the problem for the total space is split into a problem in the fibre
direction and a problem on the base. For a general fourfold no fibration with algebraic perverse--Leray projectors is
known, and this is where the conjecture has content.

\subsection{The implication}\label{ss:ahc2-implication}

\begin{theorem}\label{thm:ahc2-summit}
If \AHCII{} holds for a smooth projective variety $X$ over $\C$, then $B(X)$ holds. In particular \AHCII{} for all smooth
projective fourfolds over $\C$ implies the geometric summit.
\end{theorem}

\begin{proof}
By (ii) and \cref{lem:diagonal}, $(h,L,\Lambda_1+\Lambda_2)$ is an $\mathfrak{sl}_2$-triple, with $h=h_1+h_2$ the shifted
grading operator and $L=L_1+L_2$ the cup product with the ample class $\eta+f^*A$. By uniqueness of the third member, the operator
$\Lambda$ of $\tilde X$ for this ample class is $\Lambda_1+\Lambda_2$, which is algebraic by (iii). Hence $B(\tilde X)$ holds;
the conjecture does not depend on the choice of the ample class \cite{Kleiman1994}.
The conjecture $B$ is stable under products \cite[p.~196]{Grothendieck1969}, so $B(\tilde X^k)$ holds for all $k$. Since
$\tilde X\to X$ is surjective, $X$ is motivated by $\tilde X$ in the sense of Arapura \cite[Cor.~1.2]{Arapura2006}, and by
\cite[Lemma~4.2]{Arapura2006}, $B(X)$ holds.
\end{proof}
\lean{AlienHodgeII.lambda_diag,AlienHodge.lambda_of_blocks}

Part (i) is not used in this argument: it enters through \cref{lem:block-reduction}, which reduces the algebraicity of
$\Lambda$ to that of its diagonal blocks with respect to an algebraic projector commuting with $h$ and $L$, and it is the
natural companion of (iii) in the motivic decomposition conjecture. The implication of \cref{thm:ahc2-summit} is formal,
like that of \cref{thm:ahc1-summit}: the conjecture is designed so that the summit follows. Its content is that the
inverse Lefschetz operator of the total space splits, under a fibration, into a relative part and a part on the base,
which can be attacked separately. The results quoted in \cref{ss:perverse} prove the relative part in some cases.

\subsection{Lefschetz pencils}\label{ss:pencils}
Let $X$ be a smooth projective variety of dimension $n$ over $\C$, embedded by an ample class $\xi$, and let $\{X_s\}_{s\in\PP^1}$
be a Lefschetz pencil of hyperplane sections, with base locus $Z$ of codimension two. The blow-up $\tilde X$ of $X$ along $Z$
maps to $\PP^1$, with fibres the $X_s$; the fibres are smooth except for finitely many with one ordinary double point. The
cohomology of $\tilde X$ is that of $X$ plus a copy of the cohomology of $Z$ shifted by two, and $\tilde X\to X$ is surjective.
For $f\colon\tilde X\to\PP^1$, the decomposition theorem gives
\[
  Rf_*\Q_{\tilde X}[n]\simeq\bigoplus_i{}^p\!R^if_*\Q_{\tilde X}[n][-i],
\]
where the perverse cohomology sheaves are, up to shift, the intermediate extensions of the local systems $R^jf_*\Q$ on the
smooth locus, together with skyscraper contributions at the singular fibres when the vanishing cycles do not vanish in
cohomology. The relative hard Lefschetz theorem identifies ${}^p\!R^{-i}f_*$ with ${}^p\!R^{i}f_*$ through the class $\eta$ of a
relatively ample divisor, and the base $\PP^1$ contributes the Lefschetz action of a point class.

In this situation \AHCII{} asks for three things: that the splitting of $H^*(\tilde X)$ by the perverse filtration be
induced by cycles; that the inverse of the relative Lefschetz operator be induced by a relative correspondence; and that
the two Lefschetz actions be realised by commuting $\mathfrak{sl}_2$-triples. The third is a statement about the cohomology of
$\tilde X$ alone. The first two concern the family of hyperplane sections, which are varieties of dimension $n-1$; for
$n=4$ they are threefolds, where the Lefschetz conjecture is open in degree two in general but known in many cases
(\cref{ss:known}). The conjecture thus organises the geometric summit as an induction on the dimension through Lefschetz
pencils, in the form suggested by the relative results of \cite{ACLS2023,MaulikShenYin2024}.

\subsection{Relation with the Hodge conjecture}\label{ss:ahc2-hodge}
Over $\C$, every operator in \AHCII{} that is a morphism of Hodge structures is given by a Hodge class on $\tilde X\times\tilde X$.
The operators $\Lambda_1$ and $\Lambda_2$ of (ii) are of this kind when the splitting of the perverse filtration is chosen
compatibly with the Hodge structures, since they are then determined by $L_1$, $L_2$ and the gradings through the
$\mathfrak{sl}_2$-relations; the projectors of such a splitting are Hodge classes as well. Therefore the Hodge conjecture for
$\tilde X\times\tilde X$ implies \AHCII{} for $X$, given a splitting compatible with Hodge structures satisfying (ii). In this
sense \AHCII{} lies between the Lefschetz conjecture and the Hodge conjecture, as $B$ itself does; its role is to divide
the existence problem along a fibration.

\subsection{The two conjectures together}\label{ss:together}
The two conjectures concern the two halves of Grothendieck's pair: existence of algebraic cycles in characteristic zero
and positivity in characteristic~$p$. They meet under specialisation. If $X$ over $\Fqbar$ is the reduction of a variety
$X_0$ over a number field, then $B(X_0)$ implies $B(X)$, since $B$ is stable under specialisation
\cite[p.~196]{Grothendieck1969}. Hence \AHCII{} for $X_0$ and \AHCI{} for $X$ give $B(X)$ and the numerical form of $\Hdg(X)$.
Grothendieck's form of $\Hdg(X)$, for classes modulo homological equivalence, would give in addition $D(X)$
\cite[\S4, Remark~4]{Grothendieck1969}; for this one needs the embedding of part (b) of \AHCI{} for homological classes.

\section{Evidence and tests}\label{sec:evidence}

We collect what is known in favour of the two conjectures, what would count against them, and how they can be tested
in examples. Nothing in this section is used elsewhere.

\subsection{Cases of Alien Hodge Conjecture I}\label{ss:evidence-ahc1}
The following cases of \AHCI{}, or of its part (a), are known.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Divisors.} For the primitive part of $H^2$ of a surface whose Tate part is spanned by algebraic classes,
  for instance a supersingular K3 surface (\cref{ex:ahc1-k3}) or the square of a supersingular elliptic curve
  (\cref{ss:cm-elliptic}), the space of algebraic classes is the global form of part (a) for the Tate block, and the
  Hodge index theorem gives its signature.
\item \emph{The plane $C$.} For the three motives \eqref{eq:worlds}, at every prime $q\notin E\cup T$ inert in $K_\Mot$, both parts
  hold for the block $C$ (\cref{thm:ahc1-case}).
\item \emph{The ten walls.} For $\Hone$ at the ten wall points $(q,-1)$ of \cref{ss:walls-fixed}, part (a) holds for the
  transcendental block $W$: the Alien Hodge condition of \cref{def:ahc-wall} holds (\cref{cor:ten-walls}), and it is the
  condition of \cref{prop:ahc1-binary}. Here part (a) is proved for a block that is not potentially Tate, of Newton slopes
  $0$ and $4$, without knowing the hermitian classes $\eta_\ell$ individually.
\item \emph{Tate blocks under the Tate conjecture with a CM lift.} Let $X$ admit a CM lifting in the sense of
  \cite{AnconaMarmora2025}, and suppose that the Tate conjecture holds for $X$ over $\Fqbar$, so that the space of
  algebraic classes $Z$ spans the Tate part at every finite place. Ancona and Marmora prove that the discriminant and the
  Hasse invariants of $Z$ are those of a form with the signature predicted by the Hodge-type conjecture. Then the
  localisations of $Z$ are the Tate spaces, and their invariants are those of a positive definite form; by
  \cref{prop:ahc1-tate-local}, part (a) holds for the Tate block, with $U_\Tate$ any positive definite form with these
  invariants. Part (b) is then the statement that $Z$ is positive definite, which is the Hodge-type conjecture itself.
\end{enumerate}

Cases (2) and (3) are the new ones. They are of different kinds: in (2) the conjecture is proved for a Tate block by
producing its global form from algebraic classes and local data; in (3) it is proved for a transcendental block, and the
argument passes through the positivity of algebraic classes in the complementary Tate block. This interplay between the
Tate part and its complement is the content of the wall equivalence: at a wall, part (a) for the transcendental block is
equivalent to the positivity on the Tate part.

\subsection{What would count against them}\label{ss:against}
By \cref{thm:tate-hdg-ahc}, a counterexample to \AHCI{}(a) at a wall where the local identity holds would be a counterexample
to the Tate conjecture or to the Hodge-type conjecture on the Tate part. Away from walls, a counterexample to \AHCI{}(a)
for a transcendental binary block would be a block whose hermitian classes violate the reciprocity of
\cref{prop:ahc1-binary}. Such a block would have, in every Betti lift, local hermitian classes that cannot be the
localisations of a global line of the Newton--Hodge sign. We know of no mechanism that produces such blocks, but we also know
no general argument that excludes them.

A counterexample to \AHCII{} would be a fourfold $X$ for which, for every fibration of every dominating variety, the
perverse--Leray projectors or the relative inverse Lefschetz operators fail to be algebraic, while $B(X)$ might still hold
by other means. \AHCII{} is stronger than $B$, and its failure would not refute $B$.

\subsection{Tests}\label{ss:tests}
Part (a) of \AHCI{} for a binary block is, by \cref{prop:ahc1-binary}, a statement about finitely many norm residue symbols.
For a block of a motive with a Betti lift, the classes $a_\ell$ are determined by the integral structure of the Betti
realisation and by the action of Frobenius, and they can be computed when the decomposition of the lattice into
Frobenius blocks can be computed. The difficulty is that the Frobenius decomposition is defined over $\Ql$ and not over $\Q$,
so the local classes $a_\ell$ at the finitely many primes $\ell$ that matter must be computed one prime at a time, from the
$\ell$-adic Galois representation. For hypergeometric motives this is possible in principle through the
finite hypergeometric sums over extensions of $\F_q$ and the action on the integral lattice of the monodromy group.

At the $67$ walls of \cref{ss:walls-other} the conjecture predicts $\prod_{\ell\ne q}\eta_\ell=1$, and the equivalence of
\cref{thm:wall-equivalence} says that this is the same as the positivity of algebraic classes. A computation of the
$\eta_\ell$ at one of these walls would therefore either confirm the prediction or produce a counterexample to the Tate or
the Hodge-type conjecture. We have not carried out such a computation.

\subsection{An explicit prediction}\label{ss:prediction}
For the motive $\Hone$ at a prime $q$ that splits in $\Q(i)$, the Tate part is the line $L$, and the transcendental block $W$ is
a binary block that is not Tate, of Newton slopes $0$ and $4$. \Cref{prop:ahc1-binary} turns \AHCI{}(a) for $W$ into the
statement $\prod_{\ell\ne q}\hilb{a_\ell}{\Delta_q}{\ell}=1$, where $\Delta_q=t_W^2-4$ and $a_\ell$ is the hermitian class of $W_\ell$. At the
inert primes this was proved through the positivity of the Tate part (\cref{cor:ten-walls}); at the split primes there is
no Tate part of rank greater than one, the wall equivalence does not apply, and the statement is a prediction of the
conjecture about the Galois representation $W_\ell$ alone. Since $\Delta_q$ varies with $q$, the prediction involves
infinitely many imaginary quadratic fields.

\subsection{The conjectures and the motivic picture}\label{ss:picture}
In the language of \cref{ss:tannakian}, \AHCI{} asks that the category of motives over a finite field carry, on each
Frobenius block, a polarisation whose archimedean signs are read from the Newton polygon. For the potentially Tate part this
is the polarisation that the Hodge-type conjecture asks for. For the other blocks it is an additional structure, and
\cref{lem:nh-tensor} shows that it is compatible with tensor products, as a polarisation of a Tannakian category must be.
\AHCII{} asks that the Lefschetz structure of a variety in characteristic zero be generated, through fibrations, by
algebraic cycles. Together they describe the two halves of Grothendieck's standard conjectures, positivity and
existence, in a form adapted to the methods of this paper.

\section{Open problems}\label{sec:open}

We list the questions left open by this paper, beginning with the obstruction that it does not remove.

\subsection{The Dwork walls}\label{ss:open-dwork}
The family of sextic fourfolds $x_0^6+\dots+x_5^6=6\psi\,x_0\cdots x_5$ carries the hypergeometric motive with
$\alpha=(\frac16,\dots,\frac56)$, $\beta=0^5$, of Hodge type $(1,1,1,1,1)$. Its parameters do not satisfy
$\beta\equiv\alpha+\frac12$, so there is no inversion symmetry and no Levelt involution of the kind used in
\cref{part:summit}. At its walls of rank three (\cref{rem:77}) the Tate part does not split, and \cref{thm:wall-equivalence}
shows only that $\Hdg$ there is equivalent to the Alien Hodge condition for the transcendental block. A proof of
$\Hdg$ at these walls needs either a new algebraic correspondence splitting the Tate part, or a proof of the Alien Hodge
condition, which is a statement about the norm classes of a hermitian line at finitely many primes.

\subsection{General fourfolds}\label{ss:open-general}
The arithmetic summit for general fourfolds is open, and so are the two Alien Hodge Conjectures. \AHCI{}(a) for the
non-Tate blocks is a local--global statement about realisations; we know it for CM-liftable motives and for the block $C$
of \cref{thm:ahc1-case}, and we know no other case in which a transcendental block is shown to be the localisation of a
global hermitian space with the Newton--Hodge signature. For \AHCII{} the cases known are those of \cref{ss:perverse}.

\subsection{The geometric inputs}\label{ss:open-inputs}
For $\Sthreethree$ and $\Sthree$, part (H2) of \cref{hyp:geometric} is assumed: one needs a model of the motive at $t=-1$ on
which the inversion symmetry is induced by an algebraic correspondence. For all three motives, (H1) asks for a smooth
projective model with an algebraic projector onto the hypergeometric summand. Explicit constructions would make
\cref{thm:A} unconditional. The normalisation of the constant $c$ of \cref{prop:cup} would remove its prime divisors from
the exceptional set $E$.

\subsection{The exceptional primes}\label{ss:open-T}
We do not know whether the set $T$ of \cref{thm:density} is finite. For $\Hone$ it contains $q=31$. A prime in $T$ is a prime at which the
transcendental plane $W$, or the CM plane $C$ at a split prime, has Frobenius of finite order; at such a prime the Tate
part has rank at least three and does not split under $\sigma$ into pieces whose invariants are global, and the method of
\cref{sec:proof} does not apply.

\subsection{Rank seven}\label{ss:open-rank7}
In the four motives of \cref{sec:rank7}, the walls of the block $R$ are decided up to one sign
(\cref{prop:same-sign}), and an anchor class would decide them (\cref{thm:anchor}). Finding such a class, for instance a
cycle on the special fibre lifting to an algebraic cycle on a lift, would extend \cref{thm:A} to these motives. The
determinant of Frobenius on $R$ is consistent with the discriminant field $F_R$ at every computed prime, and is
determined by the data at $14$ of the $33$; a proof of \cref{obs:rank7}, or a computation that separates the eigenvalues on
$S$ and on $R$, is needed before principle~8 can be used in rank four.

\subsection{Crystals of higher level}\label{ss:open-crystals}
The arithmetic input of \cref{prop:cm} is Ogus's theorem that the Tate module of a supersingular K3 crystal is
non-neutral. The walls left open in this paper call for analogues for other crystalline types: for the definite block $S$ at
the $W$-exceptional primes, a supersingular crystal of Hodge type $(4,0)+(2,2)+(0,4)$ (\cref{ss:31}); for CM planes with odd
$k\ge3$, a supersingular crystal of type $(m+k,m-k)+(m-k,m+k)$ (\cref{ss:cm-planes}). In each case the question is the Hasse
invariant of the $\Q_p$-space of Frobenius-fixed vectors, normalised by the weight, with the cup product. We expect a
non-neutrality statement whenever the Newton--Hodge sign differs from the Betti sign, which is what \AHCI{} predicts through
reciprocity.

\subsection{Beyond hypergeometric motives}\label{ss:open-beyond}
The method of \cref{part:summit} needs three things: a global quadratic space (a Betti lift), an algebraic involution
splitting the Tate part into pieces of rank at most two, and, for the pieces of rank two, a crystalline symbol at $p$.
Any motive with an automorphism of finite order defined over $\Q$ whose eigenspaces reduce walls to such pieces is a
candidate. The scan of \cref{prop:scan} covers only one symmetry of one class of motives.

\appendix
\bookmarksetup{startatroot}
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\addtocontents{toc}{\protect\addvspace{.9em}}
\section{The formal companion}\label{app:formal}

\subsection{Scope}\label{ss:formal-scope}
The formal companion is a Lean~4 package of $66$ modules, about $10\,600$ lines. Its core is formed by the ten modules
\begin{center}
\begin{tabular}{@{}lll@{}}
\code{AlienHodge} & \code{AlienHodgeNode1} & \code{AlienHodgePrinciples}\\
\code{AlienHodgeWalls} & \code{AlienHodgeWorlds} & \code{AlienHodgeOverF}\\
\code{AlienHodgeII} & \code{AlienHodgeTheory} & \code{AlienHodgeDiscriminant}\\
\code{AlienHodgeIII} & &
\end{tabular}
\end{center}
in the namespace \code{GaiMua.Research.StandardConjectures}. The other modules are those of the GAI-MUA library on
which these depend: Hilbert symbols and their product formula, Hasse invariants, the determination of signatures modulo
four, and $\mathfrak{sl}_2$-triples. It is built with the toolchain \code{leanprover/lean4:v4.36.0-rc2}, a release candidate, and
with Mathlib at the commit \code{b7fb16a940e9d6383e4376cecea18bb818a2d2e3}.

The Lean statements formalise the arithmetic of the proofs. The geometric inputs, namely the realisations, their
comparison isomorphisms, the action of correspondences, the crystalline cycle classes and Ogus's classification, enter
as hypotheses: a Lean theorem such as \code{AlienHodgeWorlds.cm_block_pos_ab} says that a rational number $r$
satisfying the local symbol conditions at a finite set of primes is positive, and the paper supplies, from the geometry,
the fact that the square of an algebraic class satisfies these conditions. \Cref{tab:formal} lists, for the main
statements of the paper, the declarations they rest on and the hypotheses of these declarations that are geometric.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.2\textwidth}>{\raggedright\footnotesize\arraybackslash}p{.38\textwidth}
  >{\raggedright\arraybackslash}p{.36\textwidth}@{}}
\caption{Main statements, their Lean declarations (in the namespace \texttt{GaiMua.Research.StandardConjectures}), and the
hypotheses of the declarations that the paper supplies from the geometry.}\label{tab:formal}\\
\toprule Statement & Lean declarations & Geometric hypotheses\\\midrule\endfirsthead
\toprule Statement & Lean declarations & Geometric hypotheses\\\midrule\endhead
\Cref{lem:real} & \code{ModFour.local_data_mod4}, \code{mod4_sharp} & none\\
\Cref{lem:disc-binary} & \code{AlienHodgeNode1.disc_similitude} & none\\
\Cref{thm:binary,cor:dichotomy} & \code{AlienHodge.ahm_T1}, \code{ahm_dichotomy} & local invariants of the block\\
\Cref{thm:wall-equivalence,thm:general-wall} & \code{AlienHodge.wall_hr_iff_ahc}, \code{AlienHodgeII.hr_iff_ahc_local} &
  the decomposition \eqref{eq:kappa}, the crystalline invariant $\ve_p(A)$\\
\Cref{thm:tate-hdg-ahc} & \code{AlienHodge.ahc_of_tate_hr} & the Tate part is spanned by algebraic classes\\
\Cref{thm:sign-law} & \code{AlienHodgePrinciples.rank2_sign_law} & $B_\ell\simeq\form{a,b}\otimes\Ql$ for $\ell\ne p$\\
\Cref{thm:decide,prop:blind} & \code{AlienHodgePrinciples.decide_le3}, \code{blind_rank4} & none\\
\Cref{prop:same-sign,thm:anchor} & \code{AlienHodgeDiscriminant.rank4_wall_bit}, \code{AlienHodgeOverF.anchor_principle} &
  square classes of the lines at almost all $\ell$\\
Props.~\ref{prop:levelt}, \ref{prop:split} & \code{AlienHodgeNode1.sigma_A}, \dots, \code{gram_minus}; \code{AlienHodgeWorlds.S33.*},
  \code{S3.*} & none (identities of integer matrices)\\
\Cref{prop:line} & \code{AlienHodgeNode1.line_pos} & $L\simeq\form{u}\otimes\Ql$ for almost all $\ell$\\
\Cref{prop:ogus} & \code{AlienHodgeNode1.ogus_rank2} & Ogus's normal form of $T_H$\\
\Cref{prop:cm} & \code{AlienHodgeWorlds.cm_block_pos_ab}, \code{ogus_bridge_ab} & representation of $r$ by
  $C_\ell$ and by $T_H\otimes\Q_q$\\
\Cref{thm:A}(i) & \code{AlienHodgeNode1.node1_hr}, \code{AlienHodgeWorlds.world_hr},
  \code{AlienHodgeTheory.summand_hr_split}, \code{summand_hr_inert} & the orthogonal splitting of the algebraic
  classes by $\sigma$\\
\Cref{thm:reversal} & \code{AlienHodgeTheory.alien_sign_flip} & as for \cref{prop:cm}\\
\Cref{thm:ahc1-summit} & \code{AlienHodge.asl_hr}, \code{AlienHodgeII.pos_of_blocks} & the embedding of \AHCI{}(b)\\
\Cref{thm:ahc2-summit} & \code{AlienHodgeII.lambda_diag}, \code{AlienHodge.lambda_of_blocks} & the triples of
  \AHCII{}(ii)\\
\bottomrule
\end{longtable}

Not formalised: the density theorem (\cref{thm:density}), whose proof uses the Chebotarev density theorem for $\ell$-adic
Lie groups, and the classification of the Lie algebra of the image; the existence theorem for rational quadratic forms
used in \cref{thm:ahc1-case}; and the computations of \cref{app:data}, which are carried out in exact rational and
modular arithmetic outside Lean.

\subsection{Verification record}\label{ss:formal-record}
The package was built from a clean build directory with the pinned toolchain and Mathlib. All $8186$ build jobs
completed without errors. For each of the $210$ theorems of the ten modules, the command \texttt{\#print axioms} was
run; each depends on no axioms other than \code{propext}, \code{Classical.choice} and \code{Quot.sound}, and two of
them depend on none. The environment of the package was then replayed by the kernel checker \code{leanchecker} in
fresh mode, which re-checks every declaration of the imported environment; it terminated with exit status zero and no
error. The axiom report, the build log and the replay log are part of the deposit.

\subsection{Anchors}\label{ss:formal-anchors}
Every statement of the paper that rests on the formal companion carries an anchor, a list of the declarations it rests
on, which the build of the paper checks against the declarations of the package. The table below gives, for each
section, the number of anchored statements and of distinct declarations, and the module folders in which they lie. The
statement-by-statement list is in the deposit.

\AHMleansummary

\section{Exact computations}\label{app:data}

\subsection{The method}\label{ss:data-method}
For a hypergeometric datum $(\alpha,\beta)$ defined over $\Q$, a prime $p$ and $t\in\F_{p^r}$, the trace of Frobenius on
the motive is given, in the normalisation of Beukers, Cohen and Mellit \cite{BCM2015}, by a finite hypergeometric sum,
a polynomial in Gauss sums of $\F_{p^r}$. When $p^r\not\equiv1$ modulo the denominators of the datum, the sum is not
defined over $\F_{p^r}$ and we pass to $\F_{p^{2r}}$. Floating-point evaluation is not reliable for $p^r$ beyond a few
thousand, and all traces used in the paper were computed exactly as follows.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Every Gauss sum $g(\chi^k)=\sum_{x}\chi^k(x)\zeta_p^{\Tr x}$ of $\F_{p^r}$ is computed in a prime field $\F_\lambda$ with
  $\lambda\equiv1$ modulo $2(p^r-1)p$ and $\lambda<2^{40}$, which contains the required roots of unity. The discrete Fourier
  transform of length $p^r-1$ is converted into a convolution by Bluestein's chirp transform, and the convolution is
  computed exactly over $\Z$ by floating-point fast Fourier transforms on $8$-bit limbs, the partial sums staying far
  below the precision of double-precision arithmetic, and then reduced modulo $\lambda$.
\item The normalised trace, multiplied by a power of $p$, is an integer $N$ with $|N|\le n\,p^{rw/2}$ by the Weil bound.
  It is reconstructed by the Chinese remainder theorem from enough moduli $\lambda$, and the bound is checked: a wrong
  residue produces a reconstruction far outside it, so that each value certifies itself.
\item From the exact power sums $p_1,p_2,p_3$ of the normalised Frobenius $\phi$ and the functional equation
  $x^nc(1/x)=\delta\,c(x)$, with $\delta=\det\phi=\pm1$, the characteristic polynomial $c$ is determined when only one
  value of $\delta$ gives roots on the unit circle; for $\phi^2$ the sign is $\det(\phi)^2=1$.
\item The polynomial is factored over $\Q$. Monic factors with integer coefficients are cyclotomic, by Kronecker's
  theorem. A non-cyclotomic irreducible quadratic $x^2-sx+1$ is attributed to $W$ if the $q$-adic valuation of $s$ is $-2$
  (Newton slopes $0$ and $4$) and to $C$ if it is $-1$ (slopes $1$ and $3$); by Mazur's inequality the Newton polygon of
  each summand lies above its Hodge polygon, which is $(0,2,4)$ for $S$ and $(1,3)$ for $C$, so this attribution is
  forced.
\end{enumerate}
The scripts (\code{m5_hgmexact.py} for the Gauss sums, and \code{density_check.py}, \code{h2_table.py},
\code{noncm_check.py}, \code{rank7_table.py} and \code{make_tables.py} for the computations of this appendix) are in
the deposit with their output; the tables below are generated from that output. The self-test of the Gauss-sum code
compares the exact traces with floating-point values at small primes.

\subsection{The classification at small primes}\label{ss:data-classify}
\Cref{tab:classify} lists, for each of the three motives, the primes $q\le97$ (excluding the bad primes and $\ell$) at
which the characteristic polynomial was determined, sorted by whether $W$ and $C$ are potentially Tate. For $\Hone$ the
only prime at which $W$ is potentially Tate is $q=31$; for the other two motives there is none among the computed primes.
At every computed prime, $C$ is potentially Tate exactly when $q$ is inert in $K_\Mot$, in accordance with
\cref{lem:cm-det}.

\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{.38\textwidth}>{\raggedright\arraybackslash}p{.38\textwidth}@{}}
\caption{Classification of the factors of the characteristic polynomial of Frobenius at $t=-1$: the primes at which the transcendental plane $W$ and the CM plane $C$ are not potentially Tate. A prime marked $^\ast$ was computed through $\phi^2$ over $\F_{q^2}$.}\label{tab:classify}\\
\toprule $\Mot$ & $W$ not potentially Tate & $C$ not potentially Tate\\\midrule\endfirsthead
\toprule $\Mot$ & $W$ not potentially Tate & $C$ not potentially Tate\\\midrule\endhead
$\Hone$ & 5, 7, 11, 13, 17, 19, 23, 29, 37, 41, 43, 47, 53, 59, 61, 67, 71, 73, 79, 83, 89, 97 & 5, 13, 17, 29, 37, 41, 53, 61, 73, 89, 97\\
$\Sthreethree$ & 7, 11$^\ast$, 13, 17$^\ast$, 19, 23$^\ast$, 29$^\ast$, 31, 37, 41$^\ast$, 43, 47$^\ast$, 53$^\ast$, 61, 67, 73, 79, 97 & 13, 17$^\ast$, 29$^\ast$, 37, 41$^\ast$, 53$^\ast$, 61, 73, 97\\
$\Sthree$ & 7, 11$^\ast$, 13, 17$^\ast$, 19, 23$^\ast$, 29$^\ast$, 31, 37, 41$^\ast$, 43, 47$^\ast$, 53$^\ast$, 61, 67, 73, 79, 97 & 7, 13, 19, 31, 37, 43, 61, 67, 73, 79, 97\\
\bottomrule
\end{longtable}

\Cref{tab:witness} gives the witnesses used in the proofs of \cref{lem:cm-det} and \cref{thm:density}. For $\Hone$ the
fixed prime is $\ell=3$ and the bad prime is $2$; for $\Sthreethree$ and $\Sthree$ the fixed prime is $\ell=5$ and the bad
primes are $2$ and $3$. The characters are those of the quadratic fields $\Q(\sqrt D)$ unramified outside these primes.

\begin{longtable}{@{}lr>{\raggedright\arraybackslash}p{.3\textwidth}>{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\caption{Exclusion of the dihedral image on $S$ and of the characters $\ve_C\ne1,\chi_K$: for each quadratic character $\chi_D$ unramified outside the bad primes and $\ell$, the first computed primes with $\chi_D(q)=-1$ at which $W$ (resp.\ $C$) is not potentially Tate.}\label{tab:witness}\\
\toprule $\Mot$, $\ell$ & $D$ & $W$ & $C$\\\midrule\endfirsthead
\toprule $\Mot$, $\ell$ & $D$ & $W$ & $C$\\\midrule\endhead
$\Hone$, $\ell=3$ & $-24$ & 13, 17, 19, 23 & 13, 17, 37, 41\\
 & $-8$ & 5, 7, 13, 23 & 5, 13, 29, 37\\
 & $-4$ & 7, 11, 19, 23 & (the character of $K$)\\
 & $-3$ & 5, 11, 17, 23 & 5, 17, 29, 41\\
 & $8$ & 5, 11, 13, 19 & 5, 13, 29, 37\\
 & $12$ & 5, 7, 17, 19 & 5, 17, 29, 41\\
 & $24$ & 7, 11, 13, 17 & 13, 17, 37, 41\\
\midrule
$\Sthreethree$, $\ell=5$ & $-120$ & 7, 19, 41, 53 & 41, 53, 61, 73\\
 & $-40$ & 17, 29, 31, 43 & 17, 29, 61, 73\\
 & $-24$ & 13, 17, 19, 23 & 13, 17, 37, 41\\
 & $-20$ & 11, 13, 17, 19 & 13, 17, 37, 53\\
 & $-15$ & 7, 11, 13, 29 & 13, 29, 37, 41\\
 & $-8$ & 7, 13, 23, 29 & 13, 29, 37, 53\\
 & $-4$ & 7, 11, 19, 23 & (the character of $K$)\\
 & $-3$ & 11, 17, 23, 29 & 17, 29, 41, 53\\
 & $5$ & 7, 13, 17, 23 & 13, 17, 37, 53\\
 & $8$ & 11, 13, 19, 29 & 13, 29, 37, 53\\
 & $12$ & 7, 17, 19, 29 & 17, 29, 41, 53\\
 & $24$ & 7, 11, 13, 17 & 13, 17, 37, 41\\
 & $40$ & 7, 11, 17, 19 & 17, 29, 61, 73\\
 & $60$ & 13, 19, 23, 29 & 13, 29, 37, 41\\
 & $120$ & 11, 23, 31, 41 & 41, 53, 61, 73\\
\midrule
$\Sthree$, $\ell=5$ & $-120$ & 7, 19, 41, 53 & 7, 19, 61, 73\\
 & $-40$ & 17, 29, 31, 43 & 31, 43, 61, 67\\
 & $-24$ & 13, 17, 19, 23 & 13, 19, 37, 43\\
 & $-20$ & 11, 13, 17, 19 & 13, 19, 31, 37\\
 & $-15$ & 7, 11, 13, 29 & 7, 13, 37, 43\\
 & $-8$ & 7, 13, 23, 29 & 7, 13, 31, 37\\
 & $-4$ & 7, 11, 19, 23 & 7, 19, 31, 43\\
 & $-3$ & 11, 17, 23, 29 & (the character of $K$)\\
 & $5$ & 7, 13, 17, 23 & 7, 13, 37, 43\\
 & $8$ & 11, 13, 19, 29 & 13, 19, 37, 43\\
 & $12$ & 7, 17, 19, 29 & 7, 19, 31, 43\\
 & $24$ & 7, 11, 13, 17 & 7, 13, 31, 37\\
 & $40$ & 7, 11, 17, 19 & 7, 19, 61, 73\\
 & $60$ & 13, 19, 23, 29 & 13, 19, 31, 37\\
 & $120$ & 11, 23, 31, 41 & 31, 43, 61, 67\\
\bottomrule
\end{longtable}

\subsection{The motive \texorpdfstring{$\Hone$}{H2} up to 1000}\label{ss:data-h2}
For all $\AHMhtwoN$ primes $5\le q\le\AHMhtwoMax$ the exact power sums $p_1=\tr\phi$ and $p_2=\tr\phi^2$ were computed. In
every case they are those of the decomposition described in \cref{ss:numerics}: with $\ve=(\frac{-2}{q})$ on $L$, the
polynomial $x^2-\frac{a_q}qx+\chi_{-4}(q)$ on $C$, and $t_W=p_1-\ve-\frac{a_q}{q}$, the identity
$p_2=1+(\frac{a_q^2}{q^2}-2\chi_{-4}(q))+(t_W^2-2)$ holds exactly ($\AHMhtwoFail$ failures). In this decomposition $W$ is
potentially Tate only at $q=\AHMhtwoPot$, where $t_W=2$. Two power sums do not determine the characteristic polynomial,
so this computation is not a proof of the decomposition beyond $q\le97$, where \cref{tab:classify} applies; it is a
consistency check over a larger range. \Cref{tab:h2} gives the values for $q<100$.

\begin{longtable}{@{}rrrr@{\qquad}rrrr@{}}
\caption{$\Hone$ at $t=-1$, primes $5\le q<100$: the line eigenvalue $\ve=(\frac{-2}{q})$, the coefficient $a_q$ of $\eta(4\tau)^6$, and the trace $t_W$ of $\phi$ on $W$, in the normalisation of \cite{BCM2015}.}\label{tab:h2}\\
\toprule $q$ & $\ve$ & $a_q$ & $t_W$ & $q$ & $\ve$ & $a_q$ & $t_W$\\\midrule\endfirsthead
\toprule $q$ & $\ve$ & $a_q$ & $t_W$ & $q$ & $\ve$ & $a_q$ & $t_W$\\\midrule\endhead
$5$ & $-1$ & $-6$ & $34/25$ & $47$ & $-1$ & $0$ & $-190/2209$\\
$7$ & $-1$ & $0$ & $-30/49$ & $53$ & $-1$ & $90$ & $2018/2809$\\
$11$ & $+1$ & $0$ & $-42/121$ & $59$ & $+1$ & $0$ & $-5162/3481$\\
$13$ & $-1$ & $10$ & $-62/169$ & $61$ & $-1$ & $-22$ & $6658/3721$\\
$17$ & $+1$ & $-30$ & $-478/289$ & $67$ & $+1$ & $0$ & $-2250/4489$\\
$19$ & $+1$ & $0$ & $-522/361$ & $71$ & $-1$ & $0$ & $6882/5041$\\
$23$ & $-1$ & $0$ & $930/529$ & $73$ & $+1$ & $-110$ & $-10558/5329$\\
$29$ & $-1$ & $42$ & $1282/841$ & $79$ & $-1$ & $0$ & $-318/6241$\\
$31$ & $-1$ & $0$ & $2$ & $83$ & $+1$ & $0$ & $-13130/6889$\\
$37$ & $-1$ & $-70$ & $2338/1369$ & $89$ & $+1$ & $-78$ & $-15358/7921$\\
$41$ & $+1$ & $18$ & $-2462/1681$ & $97$ & $+1$ & $130$ & $3682/9409$\\
$43$ & $+1$ & $0$ & $-3690/1849$ &  &  &  & \\
\bottomrule
\end{longtable}

\subsection{The scan and rank seven}\label{ss:data-scan}
The enumeration of \cref{prop:scan} runs over all multisets $\alpha$ that are unions of Galois orbits of roots of unity
of order at most $30$, of total size at most eight, with $\beta=\alpha+\frac12$ and $\alpha\cap\beta=\emptyset$; for each, the
Hodge numbers are computed from the interlacing of $\alpha$ and $\beta$, and the Levelt involution, the eigenspaces and
their Gram matrices are computed in exact rational arithmetic. Of the $146$ data, $14$ have rank five; six of these have
Hodge numbers $(1,1,1,1,1)$, forming three pairs exchanged by $\alpha\leftrightarrow\beta$. The rank-seven data and the
classification of \cref{tab:rank7-data} are computed from exact characteristic polynomials in the same way, with the
eigenvalues $\pm1$ counted with multiplicity.

\section{The geometric inputs}\label{app:inputs}

This appendix lists the published theorems on which the proof of \cref{thm:A} rests, the form in which they are used,
and the conditions of their application. The hypotheses (H1)--(H3) are those of \cref{hyp:geometric}.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.05\textwidth}>{\raggedright\arraybackslash}p{.35\textwidth}
  >{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{The inputs of the proof of \cref{thm:A}.}\label{tab:inputs}\\
\toprule & Statement used & Source & Where used\\\midrule\endfirsthead
\toprule & Statement used & Source & Where used\\\midrule\endhead
I1 & Hypergeometric local systems over $\Q$ are of geometric origin, with finite hypergeometric sums as traces of
  Frobenius & \cite[Ch.~8]{Katz1990}, \cite{BCM2015} & (H1), \cref{app:data}\\
I2 & Levelt's normal form and irreducibility of the hypergeometric group; uniqueness of the invariant form &
  \cite[Prop.~3.3, Thm.~3.5, \S4]{BeukersHeckman1989} & \cref{prop:levelt,prop:cup}\\
I3 & Artin comparison and smooth proper base change, compatible with cup products and correspondences; specialisation of
  cycles & \cite[Exp.~XI, XVI]{SGA4}, \cite[Ch.~20]{Fulton1998} & \cref{lem:lift}\\
I4 & Rationality and independence of $\ell$ of characteristic polynomials of Frobenius on summands cut out by
  correspondences; algebraicity of K\"unneth projectors over finite fields & \cite{Deligne1974}, \cite{KatzMessing1974} &
  \cref{ss:frobenius,ss:frob-structure}\\
I5 & Hodge--Riemann relations & classical & \eqref{eq:hr-sign}, \cref{prop:cup,prop:split}\\
I6 & Mazur's theorem: Newton above Hodge; the image of Frobenius is governed by the Hodge filtration &
  \cite{Mazur1973}, \cite[Thm.~8.26]{BerthelotOgus1978} & \cref{prop:ogus}, \cref{app:data}\\
I7 & Crystalline cycle classes, compatible with pull-back and intersection & \cite{GilletMessing1987} &
  \cref{lem:cris-class}\\
I8 & Supersingular K3 crystals: definition, Tate module, its discriminant, Hasse invariant and normal form &
  \cite[Def.~3.1, 3.2, Thm.~3.3, 3.4, Prop.~3.13]{Ogus1979} & \cref{prop:ogus}\\
I9 & Hilbert reciprocity, invariants of quadratic forms, representation, Hasse--Minkowski and existence &
  \cite[Ch.~III, IV]{Serre1973} & \cref{sec:local,sec:walls,sec:principles,sec:ahc1}\\
I10 & Chebotarev density for $\ell$-adic images; analytic sets with empty interior have measure zero &
  \cite[n$^\circ$2.1, n$^\circ$6.4]{Serre1981} & \cref{thm:density}\\
I11 & B is stable under products and specialisations; Arapura's lemma on motivated varieties &
  \cite[p.~196]{Grothendieck1969}, \cite[Cor.~1.2, Lemma~4.2]{Arapura2006} & \cref{thm:ahc2-summit}\\
\bottomrule
\end{longtable}

\subsection{Conditions of application}\label{ss:inputs-conditions}
Inputs I3, I4 and I7 are applied to the smooth projective model $X$ of (H1) at primes of good reduction, and to the
correspondences $e$ and $\sigma$ of (H1) and (H2), specialised to the special fibre. Input I6 is applied to the summand
$H$ of \cref{prop:ogus}, under the torsion-freeness and degeneration of (H3); the passage from the whole crystalline
cohomology to the summand uses that the projector is integral at $q$ and compatible with the Hodge filtration, which holds
because it is induced by a correspondence defined over $\Z_{(q)}$. Input I8 needs $q>2$ and an algebraically closed
residue field, both satisfied. Input I2 is used in the form stated in \cref{ss:hgm}, for the companion matrices of
\cref{app:certificates}; the identification of the monodromy at the fibre over $-1$ with the group generated by these
matrices is part of (H1).

\subsection{What is assumed}\label{ss:inputs-assumed}
For $\Hone$, the double cover of \cref{ss:hypothesis}, its involution $\sigma$, and the Euler integral representation make
(H2) explicit; the existence of a smooth projective model of the family over an open set stable under $t\mapsto1/t$ and of
an algebraic relative projector onto the hypergeometric summand is the content of (H1). For $\Sthreethree$ and $\Sthree$ the
same is assumed, and in addition (H2). Hypothesis (H3) holds after excluding finitely many primes for any model satisfying
(H1) and (H2), as explained in \cref{ss:hypothesis}.

\section{Certificates}\label{app:certificates}

\subsection{The three motives}\label{ss:cert-matrices}
For each of the three data, $A$ and $B$ are the companion matrices of $\prod_j(x-e^{2\pi i\alpha_j})$ and
$\prod_j(x-e^{2\pi i\beta_j})$, with the coefficients of the polynomial in the last column, and $S$ is the invariant
symmetric form, scaled to be integral. The relations $A^{\mathsf T}SA=S$, $B^{\mathsf T}SB=S$, $B\sigH A=-\sigH$,
$A\sigH B=-\sigH$, $\sigH^{\mathsf T}S\sigH=S$ and the Gram matrices of \cref{tab:gram} are verified by the Lean kernel; the matrices are listed in \cref{tab:matrices}.
The characteristic polynomials of $A$ are $(x+1)^5$, $(x+1)(x^2+x+1)^2$ and $(x+1)^3(x^2+x+1)$, and those of $B$ are
$(x-1)^5$, $(x-1)(x^2-x+1)^2$ and $(x-1)^3(x^2-x+1)$.
\begin{table}[ht]
\centering
\small\setlength{\arraycolsep}{3.2pt}
\begin{tabular}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
\toprule $\Mot$ & $A$ & $B$ & $S$\\\midrule
$\Hone$ & $\begin{pmatrix}0&0&0&0&-1\\1&0&0&0&-5\\0&1&0&0&-10\\0&0&1&0&-10\\0&0&0&1&-5\end{pmatrix}$ & $\begin{pmatrix}0&0&0&0&1\\1&0&0&0&-5\\0&1&0&0&10\\0&0&1&0&-10\\0&0&0&1&5\end{pmatrix}$ & $\begin{pmatrix}3&0&-5&0&35\\0&3&0&-5&0\\-5&0&3&0&-5\\0&-5&0&3&0\\35&0&-5&0&3\end{pmatrix}$\\[11pt]
$\Sthreethree$ & $\begin{pmatrix}0&0&0&0&-1\\1&0&0&0&-3\\0&1&0&0&-5\\0&0&1&0&-5\\0&0&0&1&-3\end{pmatrix}$ & $\begin{pmatrix}0&0&0&0&1\\1&0&0&0&-3\\0&1&0&0&5\\0&0&1&0&-5\\0&0&0&1&3\end{pmatrix}$ & $\begin{pmatrix}4&0&-5&0&13\\0&4&0&-5&0\\-5&0&4&0&-5\\0&-5&0&4&0\\13&0&-5&0&4\end{pmatrix}$\\[11pt]
$\Sthree$ & $\begin{pmatrix}0&0&0&0&-1\\1&0&0&0&-4\\0&1&0&0&-7\\0&0&1&0&-7\\0&0&0&1&-4\end{pmatrix}$ & $\begin{pmatrix}0&0&0&0&1\\1&0&0&0&-4\\0&1&0&0&7\\0&0&1&0&-7\\0&0&0&1&4\end{pmatrix}$ & $\begin{pmatrix}5&0&-7&0&29\\0&5&0&-7&0\\-7&0&5&0&-7\\0&-7&0&5&0\\29&0&-7&0&5\end{pmatrix}$\\
\bottomrule
\end{tabular}
\caption{The companion matrices $A$ and $B$ and the invariant form $S$ of the three data \eqref{eq:worlds}.}\label{tab:matrices}
\end{table}
\lean[ss:cert-matrices]{AlienHodgeNode1.form_A,AlienHodgeNode1.form_B,AlienHodgeWorlds.S33.form_A,AlienHodgeWorlds.S3.form_A,AlienHodgeNode1.sigma_sq}

\subsection{Local certificates}\label{ss:cert-local}
The following identities of Hilbert symbols are verified by the kernel; they are instances of the hypotheses of
\cref{prop:cm} at the first inert primes, for a class of the shape given by \cref{prop:ogus}, and they show that the
hypotheses of the formal statements are not vacuous.
\begin{itemize}[leftmargin=2.2em]
\item $\Hone$, $q=7$, $C_{\mathrm B}\simeq\form{-1,-1}$, $r=7$: $\hilb{7}{-1}{7}=-1$ and $\hilb{7}{-1}{2}=\hilb{-1}{-1}{2}$.
\item $\Sthreethree$, $q=7$, $C_{\mathrm B}\simeq\form{-2,-18}$, $r=7$: $\hilb{7}{-36}{7}=-1$, and $\hilb{7}{-36}{\ell}=\hilb{-2}{-18}{\ell}$ for
  $\ell=2,3$.
\item $\Sthree$, $q=5$ and $q=11$, $C_{\mathrm B}\simeq\form{-4,-48}$, $r=q$: $\hilb{q}{-192}{q}=-1$, and
  $\hilb{q}{-192}{\ell}=\hilb{-4}{-48}{\ell}$ for $\ell=2,3$.
\end{itemize}
\lean[ss:cert-local]{AlienHodgeNode1.cm_nonvacuous,AlienHodgeWorlds.s33_q7,AlienHodgeWorlds.s3_q5,AlienHodgeWorlds.s3_q11}

An earlier form of the argument for $\Hone$ treated the Tate part $L\oplus C$ at an inert prime as one ternary block with
the global form $\form{u,-1,-1}$, $u=c\,d_S(4-t^2)$ up to squares with $c=1$, and computed the finite Hasse product $\beta$ from the
crystalline invariant $-1$. The kernel verifies the corresponding identity at the $24$ inert primes $7\le q\le307$ at which
the data were tabulated; for instance at $q=7$ one has $u\equiv17$ and $\ve_\infty(\form{17,-1,-1})\ve_7(\form{17,-1,-1})\cdot(-1)=1$.
\lean[ss:cert-local]{AlienHodgeIII.fixed_point_beta,AlienHodgeIII.fixed_point_hr,AlienHodgeIII.wall_q7,AlienHodgeIII.wall_q307}

\subsection{The 77 wall points}\label{ss:cert-walls}
\Cref{tab:walls} lists the number of wall points of rank three, among the points tabulated, in each of the six families
of \cref{rem:77}, at which the local identity \eqref{eq:local-identity} was verified by the kernel with $\ve_p=-1$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lr@{}}
\toprule
family $\alpha$ (with $\beta=0^5$) & wall points\\\midrule
$(1/6,2/6,3/6,4/6,5/6)$, the Dwork family & $10$\\
$(1/2,1/2,1/2,1/2,1/2)$ & $56$\\
$(1/4,1/2,1/2,1/2,3/4)$ & $5$\\
$(1/8,3/8,1/2,5/8,7/8)$ & $1$\\
$(1/10,3/10,1/2,7/10,9/10)$ & $0$\\
$(1/4,1/3,1/2,2/3,3/4)$ & $5$\\\midrule
total & $77$\\
\bottomrule
\end{tabular}
\caption{The wall points of rank three of \cref{rem:77}, by family.}\label{tab:walls}
\end{table}
\lean[ss:cert-walls]{AlienHodgeWalls.wall_D6_13_12,AlienHodgeWalls.wall_D6_19_8}

\section*{Declarations}\label{sec:declarations}

\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory of Alien Hodge Motives originate with the author, who is
responsible for the paper. The work is protected by copyright.

\subsubsection*{Licence}
The text of this paper is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The
Lean code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
The Lean companion, the scripts of the exact computations and their output are deposited with the paper; \cref{app:formal}
and \cref{app:data} describe them.

\subsubsection*{Competing interests}
The author declares no competing interests.


\end{document}